\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Graded spectra and symmetry}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}
\newcommand{\V}{\mathsf{Vect}_K^{\mathrm{fd}}}
\newcommand{\gr}{\mathsf{Gr}^{b}_{\Gamma}}
\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}
\newcommand{\pow}[2]{#1^{\boxtimes #2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\ph}{\Phi_{f,\ell}}
\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Graded spectra and symmetry]{Categorical arithmetic tensor geometry: graded spectra and reconstruction of symmetry}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
Which features of a graded tensor calculus can be recovered from
its state conversions? For vector spaces over any field, graded
by a nonzero abelian group, the abstract ordered semiring of
states on at least four sites determines the number of sites,
the field, the grading group and the diagonal of the crossing up to
isomorphism. We recover the field through configurations of points
on a projective line and the diagonal through three compatible
rectangles. The order and partial operations below sums of at most
six units suffice. These data classify the graded models up to
additive symmetric monoidal equivalence.

With array coordinates retained, four-site comparisons of local
dimension at most four determine the crossing itself. A test for a
proposed scalar has exact neutral diagonal cost one or two, also over
Hom-finite rigid bases. For torsion gradings, exact catalytic
comparisons of labelled arrays already determine the crossing at
three sites. We also compute relative costs for twisted multiplication
tensors and sharp changes of ordered cut ranks under changes of symmetry.

For arbitrary abelian gradings in an additive symmetric monoidal
category, projection to homogeneous blocks recovers a spectral
character from its degree-zero restriction and a real weight. We
derive growth rates at prescribed mean degrees, study detection
by subtori and exhibit comparisons lost under every proper split
subtorus. For finite lists of graded vector-space states, a single
returned auxiliary works for all feasible multiplicities at finite
neutral cost. The minimum support size is eventually periodic along
each integral affine ray.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup
\section{Introduction}\label{s:intro}
A wire in tensor calculus carries a vector space. A wire in a graded
calculus also carries a degree, and crossing two wires can change a sign.
When the ends are assigned to distinct sites, a further question arises.
Which numerical costs survive both the crossing rules and the requirement
that every allowed operation be local to a site?

Penrose's abstract tensor systems \cite{Penrose}, the graphical calculus of
Joyal and Street \cite{JS} and the account of symmetric and compact closed
diagrams by Selinger \cite[\S\S3--4]{Selinger} supply the language for this
question. State conversion in a monoidal category is a standard construction
in resource theory \cite[\S\S3--4]{CFS}. We impose a separate map at each
site and a simultaneous block sum. These operations lead to Strassen's
spectrum \cite[\S3]{Strassen}, as developed for tensors in
\cite[\S1.2]{CVZ}. A contraction between two different sites requires a
resource or a change of placement. Graphical coherence alone does not assign
a cost to that change.

A degree-preserving map can mix many words of the same total degree in a large power. Our first question is which constraints survive this mixing. The second asks which costs can change when only the symmetry at a crossing is modified. The answer to the first uses counting of homogeneous blocks. The answer to the second requires keeping the ordering of the wires.

\subsection{Relation to arithmetic tensor geometry}
The simultaneous adelic comparison in arithmetic tensor geometry
\cite{ATG30} relates geometric and local values of integral
tensors with sites placed in the plane. Here the input includes
a category of allowed local maps and a specified symmetry for
interchanging factors. This additional information can change
the answer even when the arrays in a chosen basis agree. For
instance Theorem~\ref{tri26:main} detects the crossing at three
sites. Theorem~\ref{cut24:main} quantifies a loss at a prescribed
cut, and Theorem~\ref{unif30} distinguishes a feasible rate
from the degree support needed to implement a whole family
of returns. The latter theorem allows unbounded neutral cost.
These tests use neither a new adelic height inequality nor
an assumption that every character of ordinary tensors is
known. We use the name categorical arithmetic tensor geometry
for this study of local conversion with the additional data.
For applications admitting a direct proof by a lattice
calculation the categorical formalism may be dispensed with.

\subsection{Potential advantages and limits}
Suppose one wants to compare two states but can record only a
few of their degrees. How much information may one discard?
The answer depends on whether the comparison concerns one power
or the exponential rate for large powers. Theorems~\ref{CP}
and~\ref{pro21:CX} give sharp thresholds for two families of
observations. In particular, exact conversion after every small
projection can coexist with an exponential cost in the original
system. A practical use of these thresholds is to decide which
measurements to retain before computing any individual cost.

A second advantage is that a change of symmetry can be analyzed
separately from the cost in each homogeneous block.
Theorem~\ref{A} isolates the contribution of the grading, and
the finite estimates below control the error in passing to large
powers. In a cohomological realization this separation makes it
possible to track a sign at a crossing or a constraint imposed by
the field of definition. Its force depends on the maps allowed
at the sites. A tensor test can detect a missing symmetry or
bound the size of an auxiliary object. Constructing an algebraic
cycle with a prescribed integral class still requires a geometric
argument.

Theorem~\ref{cut24:main} gives another test of what can be
lost. Fix the labels, all entries and the maps permitted
at one site. For a given crossing rule, retain only which
pairs of states agree on the entire spectrum. This information
at four sites recovers the rule for finite abelian gradings.
For parity, exact return can cost $4^n$ on a pair that all
ordinary-crossing characters identify. The example also
specifies which information the chosen cut retains.

\subsection{Conventions and main results}

Let $K$ be a field, $k\ge2$, and $\cC$ an essentially small additive
$K$-linear symmetric monoidal category with biadditive $K$-bilinear tensor
product and nonzero unit $\one$. A state has the form
$T:\one\to X_1\otimes\cdots\otimes X_k$. We write $T\ord U$ if one
morphism at each site takes $U$ to $T$. The semiring $\Sp_k(\cC)$
uses mutual restriction, direct sum in disjoint blocks at all sites and
sitewise product $\bp$. Write $\Delta_k(\cC)$ for the zero- and
unit-preserving monotone homomorphisms to $\R_{\ge0}$, with pointwise topology.
Thus $T$ and $U$ give the same element exactly when each restricts to
the other. The symbol $\pow Tn$ denotes the $n$-fold sitewise product,
with the symmetry used to bring the $n$ factors of each site together.
The unit state is the canonical identification
$\one\to\one^{\otimes k}$. We write $\V$ for finite-dimensional
vector spaces over $K$ with the ordinary interchange of factors.

Let $\Gamma$ be an abelian group and let $b:\Gamma^2\to K^\times$ be a
bicharacter satisfying $b(g,h)b(h,g)=1$. In $\gr\cC$ objects have finite
degree support, morphisms preserve degree and a crossing contributes
$b(g,h)$ times the original symmetry. Put
\[
 L=\ker\bigl(\Gamma^k\xrightarrow{\ \sum\ }\Gamma\bigr),\qquad
 L^*=\ch_{\rm Ab}(L,\R).
\]
Write $T_a$ for the state in $\cC$ obtained by projecting to the tuple
$a\in L$ and removing its degree labels. Let $E_a$ have the unit at each
site in degree $a_i$ and the unit state. Here $L^*$ has the topology of pointwise convergence. The support of
$T$ consists of the tuples with $T_a\ne0$. An empty nonnegative maximum is zero.

\begin{introtheorem}[Graded spectrum]\label{A}
For every $\cC,K,k,\Gamma,b$ as above, restriction to degree zero and
evaluation on the $E_a$ give a homeomorphism
\[
 \Delta_k(\gr\cC)\ \longrightarrow\ \Delta_k(\cC)\times L^*,
 \qquad F\longmapsto \bigl(F|_{\cC},\,a\mapsto\log F(E_a)\bigr).
\]
At $(f,\ell)$ its inverse is
\[
 \boxed{\displaystyle
 \ph(T)=\lim_{n\to\infty}
 \left(\max_{a\in L}e^{\ell(a)}f\bigl((\pow Tn)_a\bigr)\right)^{1/n}.}
\]
Replacing the maximum by the sum gives the same limit. If $T$ has $r$
nonzero blocks, either expression at level $n$ approximates the limit
within a multiplicative factor $(n+1)^{r/n}$.
\prooflink{s:class}
\end{introtheorem}

Torsion gives no real parameter since every homomorphism to the additive reals kills it. Even then the inverse can depend on the
crossing law. A four-site example in Section~\ref{s:rank} exhibits this
dependence over any field of characteristic different from two.

The parametrization is useful for comparison only if we know what
small auxiliary resource can compensate for a degree mismatch.
A neutral shared label increases multiplicities but never changes
the degree. We therefore include generators of the balanced degree
group in the auxiliary tensor. The comparison below charges a
vanishing fraction of a copy per input.

\begin{introtheorem}[Asymptotic comparison with degrees]\label{B}
Let $\cC=\V$, let $\Gamma$ be finitely generated, and choose a finite
symmetric generating set $D$ of $L$. Put $u=2\one\oplus\bigoplus_{a\in D} E_a$,
where $2\one$ denotes two copies of the unit state. For nonzero graded
states $T,U$, the following conditions are equivalent.
\begin{align*}
 &\ph(T)\le\ph(U)\quad\text{for all }(f,\ell)\in\Delta_k(\V)\times L^*,\\
 &\forall\eps>0\ \exists n_0\ \forall n\ge n_0,\qquad
 \pow Tn\ord \pow u{\lfloor\eps n\rfloor}\bp\pow Un .
\end{align*}
\prooflink{s:comparison}
\end{introtheorem}

Testing every ordinary character is generally difficult. Even
for one familiar character the inverse in Theorem~\ref{A} appears
to require arbitrarily large powers. For a matrix cut the two
orders supplied by the weights turn the limit into a calculation
with prefixes of a single matrix.

For a nontrivial ordered cut $I|J$, let $f$ be its ordinary flattening
rank. Move the $I$ sites before the $J$ sites using the given symmetry
and form the resulting matrix. Express $\ell(a)=\sum_i u_i(a_i)$ with
additive $u_i:\Gamma\to\R$. Sort the homogeneous rows and columns by
decreasing total weights $\alpha_i,\gamma_j$ on the two sides.
Write $r_{ij}$ for the rank of the first $i$ rows and $j$ columns,
with empty prefixes of rank zero.

\begin{introtheorem}[Finite evaluation of a cut]\label{C}
For $\cC=\V$ and arbitrary $\Gamma,b$, with the cut and weights above,
\[
 \ph(T)=\sum_{i,j} e^{\alpha_i+\gamma_j}
   (r_{ij}-r_{i-1,j}-r_{i,j-1}+r_{i-1,j-1}).
\]
Each coefficient in parentheses is zero or one. The expression is
independent of the splitting of $\ell$, the homogeneous bases and the
ordering within ties.
\prooflink{s:rank}
\end{introtheorem}

For large powers there is another distinction between selecting
the most favorable degree and prescribing a degree in advance.

\begin{introtheorem}[An interval at prescribed limiting degree]\label{BH}
In characteristic zero let $B_j=(\pow T{n_j})_{a_j}$ be any
occupied blocks with $n_j\to\infty$ and $\bar a_j/n_j\to q$.
As $f$ ranges over the ordinary spectrum, the limits
$\lim_j f(B_j)^{1/n_j}$ exist and fill the closed interval
with endpoints
$\lim_j Q(B_j)^{1/n_j}$ and $\lim_j\operatorname R(B_j)^{1/n_j}$.
Here $Q$ and $\operatorname R$ are the ordinary subrank and
rank of the individual blocks. Both endpoints are continuous
in $q$ up to the boundary.\prooflink{at13:sec}
\end{introtheorem}

This extends the interval conclusion of Vrana and Zuiddam
\cite[Theorem~1.1]{VZ} to moving blocks. The coefficient estimate
in Theorem~\ref{at13:uniform} works in arbitrary characteristic.
It also applies simultaneously to the local prices under the
stated price axioms. Attainment at an exact threshold calls for
a different argument, since a zero exponential gap does not
imply a finite conversion.

One can even keep the arrays and local maps fixed while changing
the cost exponentially by changing the symmetry of the category.

\begin{introtheorem}[The crossing law]\label{BL}
In characteristic different from two there are states on eight
parity-graded sites that become isomorphic after a common finite
tensor factor for ordinary crossings. All ordinary-crossing graded
characters agree on them. For Koszul crossings the least additional
neutral diagonal size converting $n$ copies in the stated direction
with a finite exact return is $4^n$. For any even $s\ge2$ the
analogous cost on $4s$ sites is $2^{sn}$.\prooflink{sy13:sec}
\end{introtheorem}

\subsection{Relation to earlier work}
The subexponential decomposition method of Vrana and Zuiddam
\cite[Definitions 2.1--2.3 and Theorem 2.4]{VZ} is the closest abstract
precedent for Theorem~\ref{A}. Their Strassen semirings satisfy an
Archimedean comparison property. Here a neutral diagonal of any size
cannot produce a line of nonzero degree. We give a direct argument,
identify all weights on single blocks and allow base characters with a
kernel. Theorem~\ref{B} uses Fritz's comparison theorem
\cite[Theorem 7.15]{Fritz}. The discrete second differences in
Theorem~\ref{C} are the rank profile matrix of Dumas, Pernet and Sultan
\cite[Theorem 3]{DPS}. Our use of this invariant is to evaluate a
regularized character in one matrix computation.

The intrinsic grading version in Theorem~\ref{r18:twist} compares two symmetry laws without adjoining any invertible object. Corollary~\ref{r18:central} treats the parity of a central involution.

Section~\ref{r19:parity} compares crossings in two further situations. A finite group may permute the graded pieces, or the ordinary flip may already fail on a single tensor square.

A common way to simplify a symmetry is to retain fewer independent
degrees at every site. The following test allows every possible
choice of the retained degrees.

\begin{introtheorem}[How many degrees must be retained?]\label{CP}
For $\Gamma=\Z^d$, ordinary symmetry and $k\ge2$, spectral comparison
after all common regradings $\Z^d\to\Z^r$ implies full spectral
comparison uniformly for all base categories and states if and only if
\[
                         r\ge \min(d,k-1).
\]
Below this threshold, for any integer $N\ge2$ there are two fixed
diagonals for which every regrading permits exact conversion at all
sufficiently large powers, while the original conversion requires
exactly $N^n$ neutral copies at length $n$, even with exact return
of an auxiliary state. The starting length can depend on the regrading.
\prooflink{r20:probe}
\end{introtheorem}

For $k=d+1$ we determine the sharp growth of this waiting time.
We also give rational examples for nonsplit tori and hence for
families of elliptic motives with complex multiplication.

The dimension of a subgroup defined over the ground field can carry
more information than the number of retained split degrees suggests.
For a torus $G$ over $K$ of characteristic zero, choose a finite
Galois splitting field with group $D$. Decompose the rational
cocharacter module as $X_*(G)_\Q=\bigoplus_i V_i^{m_i}$ with the $V_i$
pairwise inequivalent irreducible $\Q[D]$-modules and $m_i>0$.
Write $b_i=\dim_\Q V_i$ and
$e_i=b_i/\dim_\Q\operatorname{End}_{\Q[D]}(V_i)$.

\begin{introtheorem}[Two thresholds for rational subtori]\label{pro21:CX}
In $\mathsf{Rep}_K(G)$ at $k\ge2$ sites the least dimension bound
on the family of all $K$-subtori that detects every unassisted
conversion at any fixed positive power is $a=\sum_i b_i$.
The corresponding bound for spectral comparison is
\[
                     b=\sum_i b_i\min\{m_i,(k-1)e_i\}.
\]
For every integer $N\ge2$, a single pair of states has full cost
$N^n$ at length $n$ even with exact return, yet costs one eventually
on each closed $K$-subgroup of dimension less than $b$.
For the family of subtori of dimension less than $a$ one can instead
obtain cost one at every length, including length one.
\prooflink{pro21:sec}
\end{introtheorem}

In particular, a Mumford--Tate torus already requires its full
dimension for spectral comparison at two sites. In the split case
we also determine the minimum number of occupied degrees in a
counterexample to detection.

We can also measure exactly how much of a change in the
crossing law one cut can detect. In this comparison both
models use identical graded bases and degree-preserving
local maps. The two models act on the same arrays.

\begin{introtheorem}[Sharp distortion at an ordered cut]\label{cut24:main}
Let $\Gamma$ be finite abelian and let $b,c$ be two crossing
bicharacters as above over $K$. Set
$\rho=c/b$, $H=\Gamma/\{g:\rho(g,h)=1\text{ for all }h\}$ and
$d=|H|$. For a nontrivial ordered cut mark each site by its
side, let $w$ count the maximal constant runs and put
$r=\lfloor w/2\rfloor-1$. Denote by $R_b$ and $R_c$ the ranks
after grouping the cut with the indicated symmetry.
For degree-zero states in graded vector spaces,
\[
 d^{-r}R_b(T)\le R_c(T)\le d^r R_b(T).
\]
Among nonzero pairs $X,Y$ agreeing on every graded spectral
point for $b$, the largest ratio $R_c(Y)/R_c(X)$ is $d^{2r}$.
There is an attaining pair with exact neutral diagonal costs
$1$ and $d^{2rn}$ for converting $n$ copies of $X$ to $n$
copies of $Y$ with a finite nonzero auxiliary state returned
exactly, under $b$ and $c$ respectively. The same pair works
for all $n\ge1$.
\prooflink{cut24:sec}
\end{introtheorem}

When the grading has elements of infinite order, a degree
shift can leave any prescribed finite set. We can still
optimize a directed comparison. The construction pays for
the shift in the source and returns the auxiliary state
exactly. It also determines the least support needed by
the auxiliary state.

\begin{introtheorem}[Exact return for arbitrary gradings]\label{catg25:main}
Use the notation of Theorem~\ref{cut24:main}, now for any
abelian $\Gamma$. Take the supremum of $R_c(Y)/R_c(X)$
over nonzero states with
$Y\bp_b C\ord X\bp_b C$ for some nonzero $C$.
The same supremum results if we require only
$F(Y)\le F(X)$ at every $b$-spectral point. Its value is
\[
 \begin{cases}
  1 & r=0,\\
  d^{2r} & r>0,\ d<\infty,\\
  +\infty & r>0,\ d=\infty .
 \end{cases}
\]
For finite $d$, a maximizing conversion requires at least
$d^{2r}$ distinct degree tuples in the support of $C$.
This minimum is attained by a pair with exact neutral
diagonal costs $1$ and $d^{2rn}$ in the two models at
every power $n\ge1$.
\prooflink{catg25:sec}
\end{introtheorem}

All bipartite ranks can miss the crossing at three sites.
Multiplication tensors instead detect it through the dimensions of
their simple blocks. The next result gives the sharp site count.

\begin{introtheorem}[Three sites determine the crossing]\label{tri26:main}
For finite-dimensional vector spaces over any field $K$ graded by
a torsion abelian group, knowledge of the directed restrictions with
exact return on fixed three-site arrays determines $b$. Two sites
do not distinguish any pair of crossings. The same three-site
conclusion holds for pointwise spectral comparisons if the matrix
multiplication exponent over $K$ exceeds two.
\prooflink{tri26:sec}
\end{introtheorem}

At three sites the crossing leads to a conversion problem
between simple matrix blocks. Here the source is the product of
a neutral diagonal of size $a$ and the tensor
$\sum_{x,y\in G}\alpha(x,y)e_x\otimes e_y\otimes e_{-x-y}$,
where $G$ is a finite subgroup of $\Gamma$ of order invertible
in $K$, the subscripts are the degrees, and $\alpha$ is a
bicharacter. Its common local rank is $P=a|G|$. Its radical
index $d$ is the index in $G$ of the subgroup of $x$ such that
$b(x,y)\alpha(x,y)/\alpha(y,x)=1$ for every $y\in G$.
Use independent data in the same graded category for the target
with rank $Q$ and radical index $e$. For positive copy counts
$n,t$ we can decide the cost even at the local-rank boundary.

\begin{introtheorem}[Relative costs for twisted multiplication]\label{cost26:main}
Use graded vector spaces over a field $K$ with a fixed crossing.
For the two tensors just defined, the least neutral diagonal
size $h$ for converting $n$ source copies to $t$ target copies
with exact return satisfies
\[
 \lceil B\rceil\le h\le \lfloor B\rfloor+1,\qquad
 B=\frac{Q^t}{P^n}\max\{1,(e^t/d^n)^{\omega_K/2-1}\}.
\]
For $e^t=d^n$ take the lower endpoint. For $e^t<d^n$ take
the upper endpoint. Here $\omega_K$ denotes the square matrix
multiplication exponent.
\prooflink{cost26:sec}
\end{introtheorem}
The last two statements distinguish recovery of a rule from
the cost of a specified conversion. In the second problem
the boundary case involves the exponent of matrix multiplication.

The next statement concerns a different optimization. Charge
the number of occupied degrees of a returned auxiliary and
allow any finite neutral diagonal overhead.
\begin{introtheorem}[A common returned state]\label{unifintro30}
For fixed finite lists of nonzero graded vector-space states,
one auxiliary suffices for every feasible pair of input and
output multiplicity vectors. With $A_i,B_j$ their supports,
the feasible set consists exactly of the nonnegative integral
solutions of
\[
                 \sum_j t_j\conv(\bar B_j)
              \subseteq \sum_i r_i\conv(\bar A_i)
\]
in the real degree space. The minimum auxiliary support has
semilinear level sets and is eventually periodic along every
affine ray of integral requests.\prooflink{r30fi:sec}
\end{introtheorem}

Call a degree tuple of sum zero admissible. Retain the arrays in
physical order with scalar zero and one and neutral degree marked.
\begin{introtheorem}[Bounded reconstruction]\label{probeintro31}
For graded vector spaces over any field and any abelian group,
admissible words and directed comparisons with exact return
on four-site arrays of local dimensions at most four determine
the field, group and crossing up to simultaneous relabelling.
The same holds using spectral dominance. For $g,h\in\Gamma$ and
$t\in K^\times$ the least neutral diagonal size with exact return
in the test of Section~\ref{probe31sec} is
\[
                      1+\mathbf 1_{\{t\ne b(h,g)\}}.
\]
\prooflink{probe31sec}
\end{introtheorem}

There is also a reconstruction problem in which the input has no
arrays, prescribed degrees or scalar labels. The abstract ordered
semiring retains the operations, zero, one and the restriction
order on classes. Its units can serve as references for the
other states. The diagonal function $g\mapsto b(g,g)$ takes
values in the square roots of unity.

\begin{introtheorem}[Reconstruction without labels]\label{absintro32}
For graded vector spaces with nonzero abelian grading group,
when $k\ge4$ the abstract ordered semiring
determines $k$, $K$, $\Gamma$ and $g\mapsto b(g,g)$ up to compatible
field and group isomorphisms. Two such semirings are isomorphic
exactly when the graded models are equivalent as additive
symmetric monoidal categories, allowing transport of scalars.
\prooflink{abs32sec}
\end{introtheorem}
By Corollary~\ref{six32} it suffices to retain states below sums
of at most six multiplicative units, with the induced order and
partial operations. The proof reads site incidence from pairs of units and constructs
projective configurations from the order below their sums. The
diagonal is recovered by three simultaneous comparisons on six
words. The distinction between a specified crossing in coordinates
and its class under coherent changes of coordinates is essential.

\section{Proof strategy and dependencies}\label{s:dep}

Arrows trace the inputs to each conclusion. Dashed frames identify external inputs and dotted frames signal hypotheses.

\tikzset{boxstep/.style={draw,rounded corners=1.8pt,thin,align=center,font=\small,
text width=3.85cm,minimum height=10mm,inner sep=3pt},
main/.style={boxstep,very thick,fill=black!6},ext/.style={boxstep,dashed,draw=citeblue},
cond/.style={boxstep,draw=linkred,densely dotted,thick,fill=linkred!3},
dep/.style={-{Stealth[length=1.9mm]},line width=.55pt}}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.55cm]
\node[boxstep] (sem) at (1,0) {State operations\\Proposition~\ref{p:sem}};
\node[boxstep] (blocks) at (1,-1) {Block inequalities\\Lemma~\ref{l:blocks}};
\node[boxstep] (sq) at (1,-2) {Power bounds\\Lemma~\ref{l:squeeze}};
\node[main] (cla) at (1,-3) {Graded characters\\Theorem~\ref{A}};
\node[ext] (fri) at (0,-2) {Fritz \cite[Thm.~7.15]{Fritz}\\comparison};
\node[boxstep] (u) at (0,-3) {Auxiliary tensor\\Lemma~\ref{l:power}};
\node[boxstep] (piv) at (2,-3) {Pivots \cite{DPS}\\Lemma~\ref{l:pivot}};
\node[main] (B) at (0,-4.2) {Asymptotic order\\Theorem~\ref{B}};
\node[boxstep] (f) at (1,-4.2) {Flags and sites\\Props.~\mbox{3.1~\cite{companion3}}, \mbox{3.2~\cite{companion3}}};
\node[main] (C) at (2,-4.2) {Weighted cuts\\Theorem~\ref{C}};
\foreach \a/\b in {sem/blocks,blocks/sq,sq/cla,cla/B,cla/f,cla/C,u/B,piv/C}
 \draw[dep] (\a)--(\b);
\draw[dep] (fri.west)--++(-.085,0)|-(B.west);
\draw[dep] (blocks.west)--++(-.08,0)|-(u.east);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

The following arrows separate the qualitative criterion from the
waiting time and the descent argument.
\begin{center}
\begin{tikzpicture}[x=4.6cm,y=1.55cm]
\node[boxstep] (A) at (0,0) {Graded characters\\Theorem~\ref{A}};
\node[boxstep] (C) at (1,0) {Density criterion\\Theorem~\ref{r20:criterion}};
\node[main] (R) at (2,0) {Common rank\\Theorem~\ref{CP}};
\node[boxstep] (W) at (1,-1) {Waiting time\\Theorem~\ref{r20:wait}};
\node[boxstep] (D) at (1,-2) {Descent for tori\\Theorem~\ref{r20:torus}};
\node[ext] (I) at (0,-2) {Elliptic factors\\Imai \cite{imai20}};
\node[main] (M) at (2,-2) {Hodge degrees\\Corollary~\ref{r20:cm}};
\foreach \a/\b in {A/C,C/R,C/W,W/D,D/M}\draw[dep] (\a)--(\b);
\draw[dep] (I.south)--++(0,-.28)-|(M.south);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}[a/.style={draw,rounded corners,align=center,inner sep=4pt,text width=38mm,font=\small,minimum height=9mm}]
\node[a] (x0) at (0,-0.0) {Matching \ref{pro21:match}};
\node[a] (y0) at (5,-0.0) {Support \ref{pro21:support}};
\node[a,thick,fill=black!4] (z0) at (10,-0.0) {Minimum size};
\draw[-{Stealth}] (x0)--(y0);\draw[-{Stealth}] (y0)--(z0);
\node[a] (x1) at (0,-1.35) {Galois span \ref{pro21:span}};
\node[a] (y1) at (5,-1.35) {Descent \ref{pro21:desc}};
\node[a,thick,fill=black!4] (z1) at (10,-1.35) {\ref{pro21:CX} and \ref{pro21:MT}};
\draw[-{Stealth}] (x1)--(y1);\draw[-{Stealth}] (y1)--(z1);
\end{tikzpicture}
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Support condition\\\ref{r30fi:support}};
\node[stepbox] (N01) at (5,-0.0){Request cone\\\ref{unif30}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Uniform return\\\ref{unifintro30}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{States and asymptotic comparison}}
{\centering\small\scshape States and asymptotic comparison\par}\nopagebreak
For bounded reconstruction the role of fixed coordinates
is explained in Proposition~\ref{gauge31}.
\begin{center}
\begin{tikzpicture}[x=4.7cm,y=1.4cm]
\node[boxstep] (a) at (0,0) {Shuffle \eqref{eq:shuffle}\\and cut rank};
\node[boxstep] (b) at (1,0) {Scalar test\\Theorem~\ref{probe31}};
\node[main] (c) at (2,0) {Reconstruction\\Theorem~\ref{alphabet31}};
\draw[dep] (a)--(b);\draw[dep] (b)--(c);
\end{tikzpicture}
\end{center}

\section{States, diagrams and notation}\label{s:state}
To read a diagram as a comparison, one must specify which outputs
can be acted on jointly. A change of basis on either end of a wire
is local. Joining the ends by evaluation requires access to both
legs at one site. We therefore keep track of the site assignments
throughout a diagram.

We use an ordered list of sites. The order fixes the convention for
writing a state. Associativity and unit isomorphisms are suppressed.
A diagram denotes a composite of identities, tensors, symmetries and the
displayed morphisms. Where duals are used we explicitly require rigidity.
In particular, a box with an input $X$ may be named by a state with a
dual output $X^\vee$ using coevaluation. Evaluation returns the original
box by the triangle identity. This is the only bending of wires we need.

There are two ways to put states together. In a direct sum every
site can read the same summand label. In a product every site receives
one output from each factor. The distinction determines which maps
are available after the operation. It also explains why the symmetry
of the category enters the definition of the product.

\begin{prop}[State semiring and realization]\label{p:sem}
Under the categorical assumptions of Theorem~\ref{A}, $\Sp_k(\cC)$ is
a commutative ordered semiring. An additive strong symmetric monoidal
functor $R:\cC\to\cD$ induces a monotone semiring map and hence a
continuous pullback $\Delta_k(\cD)\to\Delta_k(\cC)$. Monoidally
isomorphic functors give the same maps.
\end{prop}
\begin{proof}
For $T$ on $(X_i)$ and $U$ on $(Y_i)$, with biproduct inclusions $j_i,l_i$,
define
\[
 T\oplus U=(\otimes_i j_i)T+(\otimes_i l_i)U,\qquad
 T\bp U=\tau(T\otimes U),
\]
where $\tau$ interleaves the two lists of outputs. For restrictions use
block diagonal maps on sums and tensor products of local maps on products.
Naturality gives the two claimed monotonicities. Thus both operations
descend to mutual restriction, which makes the preorder antisymmetric.
Associating sums, permuting the two summands and removing a zero object
use the biproduct isomorphisms at each site. All zero states are mutually
restrictable by zero maps. For products, either association interleaves
three rows of outputs in the same order. The symmetric monoidal identities
identify these permutations. Swapping the two outputs at every site
interchanges the two rows by naturality at the unit. The unit state is
the canonical $\one\to\one^{\otimes k}$. Finally
$(X_i\oplus Y_i)\otimes Z_i\simeq (X_i\otimes Z_i)\oplus(Y_i\otimes Z_i)$
carries the two included terms to the two included products, proving
distributivity. A strong symmetric monoidal functor preserves the
interleaving and the unit, and additivity preserves the inclusions and
sums. A monoidal natural isomorphism gives local isomorphisms on every
output and respects the unit state. Pullback evaluates a character at a
fixed image on each coordinate, hence is continuous.
\end{proof}

For a graded object $X$ the component of $X\otimes Y$ in degree $g$
is $\bigoplus_{h+j=g}X_h\otimes Y_j$. Multiplicativity of $b$ in
each variable gives the two hexagon identities on homogeneous
components, and $b(g,h)b(h,g)=1$ gives involutivity. These identities
extend by the finite biproduct decomposition. The unit lies in degree
zero. We use $\iota$ for the inclusion of objects concentrated there.
For a fixed choice of degrees on two states, interleaving has multiplier
\begin{equation}\label{eq:shuffle}
 \eta(a,c)=\prod_{i>j} b(a_i,c_j).
\end{equation}
Indeed the second leg at $j$ moves left across precisely the first legs
at $i>j$. Any nonzero scalar multiplier on a whole state is removable
by an invertible scalar at the first site.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,thick,font=\small]
\foreach \x/\lab in {0/a_1,1.2/a_2,2.4/c_1,3.6/c_2}
 {\node at (\x,-.32){$\lab$};}
\draw[->] (0,0)--(0,1.45);
\draw[->] (3.6,0)--(3.6,1.45);
\draw[->] (1.2,0)--(2.4,1.45);
\draw[->,preaction={draw=white,line width=4pt}] (2.4,0)--(1.2,1.45);
\foreach \x/\lab in {0/a_1,1.2/c_1,2.4/a_2,3.6/c_2}
 {\node at (\x,1.75){$\lab$};}
\draw[rounded corners=2pt,thin,draw=citeblue] (-.34,1.53) rectangle (1.54,2);
\draw[rounded corners=2pt,thin,draw=citeblue] (2.06,1.53) rectangle (3.94,2);
\node at (1.8,-.87){$b(a_2,c_1)$};
\begin{scope}[xshift=6.5cm]
\draw[rounded corners,fill=black!4] (-.45,.05) rectangle (4.65,.65);
\node at (2.1,.35){$(T\bp U)_{a+c}$};
\foreach \x/\z in {0.7/1,3.5/2}{
\draw (\x,.65)--(\x,1.07);
\node[draw,fill=white,minimum width=2.1cm] at (\x,1.3){$\pi_{a_\z,c_\z}$};
\draw[->] (\x,1.55)--(\x,2.02);}
\node at (2.1,-.49){$\eta(a,c)\,(T_a\bp U_c)$};
\end{scope}
\end{tikzpicture}

{\small Interleaving two sites and projecting the two degree pairs.
The crossing denotes the symmetry, with no choice of overcrossing.}
\end{center}

On a rigid category the evaluation between two legs at the same site is a
local map. For comparison, in vector spaces a pair of scalar outputs from
distinct sites has matrix $(u_i v_j)$ of rank at most one. Evaluation on a
space of dimension $m>1$ has matrix $I_m$ of rank $m$. This explains why
one cannot make every contraction free while retaining the restriction
semiring.

\begin{center}
\small
\begin{tabular}{@{}p{.23\linewidth}p{.69\linewidth}@{}}
\toprule
Symbol&Convention\\\midrule
$T_a,\ E_a$&Ordinary homogeneous block and graded unit line at $a$.\\
$T\bp U,\ \pow Tn$&Grouped product and its $n$th power, with all crossings.\\
$L,\ L^*$&Balanced degree tuples and their additive real characters.\\
$M,Z$&Maximum and sum of the weighted values of the blocks.\\
$H,P_v$&Ordinary geometric and finite-place logarithmic values.\\
$h_\Pi,\Pi_\beta$&Fixed-mean profile and tilted logarithmic value.\\
$W,w$&Mean width of a placement and a positive logarithmic scale.\\
\bottomrule
\end{tabular}
\end{center}

\section{Classification by homogeneous blocks}\label{s:class}
A degree tuple can be read by making a projection at each site.
Reading one tuple at a time gives a lower bound for the value of a
state. An upper bound comes from supplying the tuple as a shared
label and then erasing it locally. The crucial observation is that the
cost of this extra information becomes negligible per copy
in a large tensor power.

Fix $f\in\Delta_k(\cC)$ and $\ell\in L^*$. Write
\[
 w_a(T)=e^{\ell(a)}f(T_a),\qquad M(T)=\max_a w_a(T),\qquad
 Z(T)=\sum_a w_a(T).
\]
Only the finitely many nonzero blocks contribute. Projection commutes
with every degree-preserving local map, so each of these quantities
is monotone.

\begin{lem}[Projection and assembly]\label{l:blocks}
For graded states $T,U$,
\begin{align*}
 M(T\bp U)&\ge M(T)M(U),&
 Z(T\bp U)&\le Z(T)Z(U),\\
 Z(T\oplus U)&=Z(T)+Z(U).&&
\end{align*}
Every graded character $F$ restricting to $f$ with $F(E_a)=e^{\ell(a)}$
satisfies $M(T)\le F(T)\le Z(T)$.
\end{lem}
\begin{proof}
Project the degree $a_i+c_i$ component at each site of a product
onto its $(a_i,c_i)$ summand. The result is
$\eta(a,c)T_a\bp U_c$ by \eqref{eq:shuffle}. Conversely, for each
$d$ take the external direct sum of these products over $a+c=d$.
Map each summand into the component with the corresponding local pair,
placing $\eta(a,c)$ at the first site. These maps are defined on
disjoint source summands even if the target pairs repeat. Their result
is the whole $d$-block. Thus for $a+c=d$,
\[
 w_a(T)w_c(U)\le w_d(T\bp U)
 \le\sum_{a'+c'=d}w_{a'}(T)w_{c'}(U).
\]
The first inequality uses the inverse scalar map. Maximizing on the left
and summing on the right gives the product inequalities. Taking a
$d$-block of $T\oplus U$ gives the ordinary direct sum of the two
$d$-blocks, proving the sum identity.

In the graded semiring the pure state $E_a\bp\iota(T_a)$ is a
restriction of $T$ by projection. The direct sum of all such pure
states admits a restriction to $T$ by the local inclusions on each
summand. Evaluating $F$ gives the last assertions.
\end{proof}

Several pairs of blocks can have the same total degree. The preceding
lemma allows them to contribute anywhere between the largest
individual value and the sum of their values. In a power of $T$ there
may be exponentially many words giving one degree. We need to count
only the different \emph{total degrees} when comparing $M$ with $Z$.

\begin{lem}[Uniform approximation]\label{l:squeeze}
For $r=|\supp T|$ and $n\ge1$ put $M_n=M(\pow Tn)$ and
$Z_n=Z(\pow Tn)$. The common limit $F_*(T)$ of their $n$th roots
satisfies
\begin{equation}\label{eq:squeeze}
 M_n\le F_*(T)^n\le Z_n\le (n+1)^r M_n .
\end{equation}
In particular $F_*$ is multiplicative and monotone.
\end{lem}
\begin{proof}
Every degree of a power is a sum of $n$ members of $\supp T$.
Recording their multiplicities gives at most $(n+1)^r$ possibilities,
including possible coincidences in $\Gamma$. This proves the last
inequality. If $M_1=0$, then $Z_1=0$ and submultiplicativity makes all
terms zero. Otherwise $0<M_1^n\le M_n\le Z_n\le Z_1^n$.
For fixed $s\ge1$, write $n=js+t$ with $0\le t<s$ and take
$M_0=Z_0=1$. We have $M_n\ge M_s^j M_t$ and $Z_n\le Z_s^j Z_t$.
Taking roots and then optimizing in $s$ proves that the first limit
is $\sup_s M_s^{1/s}$ and the second is $\inf_s Z_s^{1/s}$.
Their ratio tends to one by the polynomial bound. This proves
\eqref{eq:squeeze}. Monotonicity passes to limits. The $n$th power
of a product is locally isomorphic to the product of the two powers.
Applying both product inequalities of Lemma~\ref{l:blocks} to these
powers and taking roots proves multiplicativity.
\end{proof}

The bounds now determine the value of a putative character from its
values on ordinary tensors and on lines. To obtain a classification we
still have to show that the limit respects addition. Taking a power
of a direct sum reduces this question to the same count of total
degrees, this time for a pair of supports.

\begin{proof}[Proof of Theorem~\ref{A}]
The classes satisfy $E_a\bp E_c=E_{a+c}$ since the scalar in
\eqref{eq:shuffle} is invertible. In particular $F(E_a)F(E_{-a})=1$,
so every character gives a unique additive $\ell$. Its restriction to
$\iota$ gives $f$. Applying the last bounds of Lemma~\ref{l:blocks}
to every power proves uniqueness.

For existence, $F_*$ has the required pure-block values since
$Z=M$ on a single block and on each of its powers. In particular it
preserves zero and one. It remains to prove additivity. Distributivity
and additivity of $Z$ give
\[
 Z\bigl((T\oplus U)^{\bp n}\bigr)
 =\sum_{j=0}^n\binom nj Z(\pow Tj\bp\pow U{n-j}).
\]
With $r=|\supp T|+|\supp U|$, each product on the right has at most
$(n+1)^r$ degrees. By \eqref{eq:squeeze} at level one, sharpened to
the actual number of degrees in the last inequality, its $Z$ lies
between $F_*(T)^jF_*(U)^{n-j}$ and $(n+1)^r$ times that number.
A zeroth power is the unit even when a value vanishes. The binomial
formula now bounds the displayed sum between
$(F_*(T)+F_*(U))^n$ and $(n+1)^r$ times this power. Taking roots proves
additivity. Thus $F_*=\ph$.

The forward map is continuous by coordinate evaluation and positivity
on the $E_a$. At fixed $T$ the inverse coordinate is both a supremum
and an infimum of continuous functions by the proof of
Lemma~\ref{l:squeeze}. It is therefore continuous, including at zero
values. This proves Theorem~\ref{A}.
\end{proof}

For $b=1$ and $\ell=0$ the answer is the pullback along forgetting the
grading. This follows from uniqueness because forgetting is then strong
symmetric monoidal. For general $b$ formula \eqref{eq:shuffle} must be
used at every multiplication. The proof does not require a fiber functor,
semisimplicity, or that a nonzero base state have a positive value.

\section{Conversion and the role of the auxiliary tensor}\label{s:comparison}
Theorem~\ref{A} determines the numerical tests for conversion. Their
operational meaning depends on which extra states may accompany a
conversion. In particular, an arbitrarily large diagonal of degree
zero supplies many labels but cannot change the degree at any site.
The generators in $u$ allow such changes in both directions. We
explain why a vanishing rate of these resources suffices in
Theorem~\ref{B}.

In this section $\cC=\V$. Write $mE_a$ for $m$ copies of a pure
line. Choosing a nonzero coordinate and rescaling it gives
$E_a\ord E_a\bp\iota(T_a)$ whenever $T_a\ne0$. Conversely an
ordinary rank decomposition of $T_a$ with $R_a$ terms produces this
state from $R_aE_a$. Thus
\begin{equation}\label{eq:linebounds}
 E_a\ord T\quad(a\in\supp T),\qquad
 T\ord\bigoplus_{a\in\supp T}R_aE_a .
\end{equation}
These two elementary comparisons determine the extra tests that arise
in the non-Archimedean order.

\begin{lem}[Power universality and tropical tests]\label{l:power}
The element $u$ of Theorem~\ref{B} is power universal. Every monotone
unital homomorphism to the tropical semiring
$(\R_{\ge0},\max,\cdot)$ preserving zero has, on nonzero tensors, the form
\[
 \psi(T)=\max_{a\in\supp T} e^{\ell(a)},\qquad \ell\in L^* .
\]
\end{lem}
\begin{proof}
Write $a$ as a word of length $j$ in $D$. Selecting the indicated line
in each factor gives $E_a\ord \pow uj$. Since $u$ contains a neutral
unit, one can pad every word to a common length $J$.
The neutral summands of $\pow um$ include $2^m$ copies of the unit.
For $2^m\ge\sum_a R_a$, \eqref{eq:linebounds} gives
$T\ord \pow u{J+m}$. Choosing any supported $a$ and using a word for
$-a$ also gives $\one\ord T\bp\pow us$ for some $s$. Increasing
both exponents to their maximum proves the power universality test
of \cite[Lemma 3.29]{Fritz}, since $\one\succ0$.

The line classes are invertible and every positive integer maps to one
under a tropical character. Both sides of \eqref{eq:linebounds} therefore
force the formula. Conversely, supports are united under direct sum
and added under product. In the latter assertion every pair of nonzero
blocks survives by the pair projection of Lemma~\ref{l:blocks} and
nonvanishing of tensor products over a field. Local maps can only
shrink support. These facts verify all tropical axioms.
\end{proof}

The tropical characters record the largest potential on the support.
The real characters also see the structure of the individual blocks.
Scaling the potential lets the former information be isolated within
the latter. This supplies the tropical comparisons required by the
semiring comparison theorem.

\begin{proof}[Proof of Theorem~\ref{B}]
The semiring of Proposition~\ref{p:sem} has $1\ge0$. It has no nonzero
element below zero, and a product of nonzero states is nonzero. Fix one
ordinary character $f$, for instance a flattening rank. For $t>0$,
\eqref{eq:linebounds} gives
\[
 e^{t\max_{a\in\supp T}\ell(a)}
 \le\Phi_{f,t\ell}(T)\le
 e^{t\max_{a\in\supp T}\ell(a)}\sum_a R_a .
\]
Taking $t$th roots and letting $t$ increase shows that the real
comparisons include every tropical test of Lemma~\ref{l:power}.
All real characters are covered by Theorem~\ref{A}. Fritz's
\cite[Theorem 7.15(a),(b)]{Fritz} applies to the nonzero pair $T,U$
with the power universal $u$ just verified, yielding the asserted
restrictions. Conversely, evaluate each restriction at $\ph$ and
take $n$th roots. The resulting factor $\ph(u)^{\lfloor\eps n\rfloor/n}$
tends to $\ph(u)^\eps$. Sending $\eps$ to zero proves the real
comparisons and finishes Theorem~\ref{B}.
\end{proof}

For example let $\Gamma=\Z/2$ and $a=(1,1,0,\ldots,0)$. All real
characters take the value one on $E_a$, yet for odd $n$ no number of
neutral diagonals can produce $\pow{E_a}n$. The auxiliary tensor in
Theorem~\ref{B} really changes the conversion question. Section~\mbox{4~\cite{companion3}}
treats a conversion rate that requires no such assistance.

\section{Weighted cuts and crossings}\label{s:rank}
For the rank across a cut, the limit of Theorem~\ref{A} admits a
finite evaluation. The weights of the two sides can be varied
separately. As a threshold is lowered, a new set of rows or columns
enters the calculation through the increase in prefix rank. This
turns a problem about all powers of the tensor into a calculation
on one matrix with two ordered sets of indices.

Every $\ell\in L^*$ admits the splitting used in Theorem~\ref{C}.
Set $u_k=0$ and $u_i(g)=\ell(0,\ldots,g,\ldots,-g)$ for $i<k$,
with $-g$ at site $k$. Adding these tuples recovers $a$ because it
is balanced. Any two choices differ by adding one common homomorphism,
as seen on tuples supported at two sites.

The integral below assigns a rectangle in the positive quadrant to
each pivot. Its area is the product of the two exponential weights.
A useful feature of the threshold formulation is that rows of equal
weight always enter together. This will allow us to work with
homogeneous bases chosen independently on the two sides of the cut.

\begin{lem}[Threshold ranks]\label{l:pivot}
Let $M$ be an arbitrary matrix with real weights $\alpha_i,\gamma_j$
in nonincreasing order on its rows and columns. Put
\[
 R_M(x,y)=\rk M_{\{i:e^{\alpha_i}\ge x\},\{j:e^{\gamma_j}\ge y\}},
 \qquad J(M)=\int_0^\infty\!\int_0^\infty R_M(x,y)\,dx\,dy .
\]
Then $J(M)$ equals the weighted prefix formula of Theorem~\ref{C}.
For Kronecker products with weights added on each side,
$J(M\otimes N)=J(M)J(N)$.
\end{lem}
\begin{proof}
Scale rows and columns by nonzero factors and add earlier rows to later
rows or earlier columns to later columns. All prefix ranks are preserved
since each prefix sees invertible transformations on its own indices.
In the first nonzero row take the leftmost nonzero entry, scale it to
one and clear its column below and its row to the right. Rows above
are zero. Removing that row and column leaves the same problem in
the induced orders. Operations on the remaining indices preserve the
unit pivot and its zero row and column off the pivot. Induction gives a
partial permutation matrix. Its number of ones in each prefix is $r_{ij}$,
so its entries are precisely the mixed differences of the $r_{ij}$.
This recovers the rank profile matrix \cite[Theorem 3]{DPS}. Integrating
a pivot's indicator over its rectangle gives $e^{\alpha_i+\gamma_j}$.
The integral is a finite sum over bounded rectangles, and empty matrices
give zero.

On a product, each transformation in one factor adds a row of at least
as much total weight to a row of at most that weight, or acts by a
scaling. Each threshold sees an invertible transformation even if
there are ties. Column operations have the same property. Reduce each
factor separately. The product of two partial permutation matrices
in the Kronecker sense has one pivot for each pair of pivots, with
the product of their weights. Summing proves multiplicativity.
\end{proof}

The matrix argument applies once we check that the categorical
interleaving gives the same threshold ranks as the Kronecker
product. In the presence of signs, the relevant crossing is between
two groups of legs. Balance converts its multiplier into a rescaling
on one side of the matrix.

\begin{proof}[Proof of Theorem~\ref{C}]
Call the cut matrix after the signed permutation $M_T$. Under
degree-preserving maps the output at each threshold factors through the
input at that threshold, since each row and column transformation preserves
the entire tuple of degrees on its side. Hence $J(M_T)$ is monotone.
For $T\oplus U$ the two pure summands occupy disjoint row and column
spaces, and mixed spaces contribute zero. Every threshold rank adds.

For the product, first form the two cut matrices separately. Bringing
the left side of $U$ past the right side of $T$ contributes
\[
 b\left(\sum_{i\in J} a_i,\sum_{i\in I} c_i\right)
   =b\left(-\sum_{i\in I}a_i,\sum_{i\in I}c_i\right)
\]
on a nonzero pair of entries of degrees $a,c$. The right side depends
only on the product row. Reordering within the two sides further
permutes and rescales rows and columns with their weights. These
operations preserve threshold ranks. Thus Lemma~\ref{l:pivot} gives
multiplicativity even in the signed case. The zero matrix gives zero
and the unit gives one. In degree zero the value is ordinary rank and
on $E_a$ it is $e^{\ell(a)}$. Uniqueness in Theorem~\ref{A} proves the
identity and its stated independence, completing Theorem~\ref{C}.
\end{proof}

The next examples isolate the two roles of the grading. In the first
the real potential vanishes, yet the order of the wires still affects
the calculation. In the second the symmetry is ordinary and the
potential distinguishes contributions of different degrees.

\begin{ex}[Two crossing wires]\label{ex:sign}
Let $\Gamma=\Z/2$, $b(g,h)=(-1)^{gh}$ and $\operatorname{char}K\ne2$.
Give $e_i$ degree $i$, using even unit lines at unused sites. Put
\[
 X=\sum_{a=0}^1|a,0,a,0\rangle,\qquad
 Y=\sum_{c=0}^1|0,c,0,c\rangle .
\]
At the cut $13|24$ each unsigned rank is one. In site order the
product has coefficients $(-1)^{ac}$ at $(a,c,a,c)$. Ignoring the
symmetry when flattening gives the nonzero submatrix
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ of
determinant $-2$. The signed permutation to cut order contributes
another $(-1)^{ac}$ and gives the all-ones matrix of rank one. Thus
plain forgetting fails multiplicativity, even though $L^*=0$.
In characteristic two this particular obstruction vanishes.
\end{ex}

One can also see the approximation in Lemma~\ref{l:squeeze} at
finite power. For the following support, a disjointness constraint
makes the largest weighted block explicitly computable.

\begin{ex}[A degree constraint at four sites]\label{ex:four}
With $\Gamma=\Z$ and $b=1$, use words of degrees $(i,-i,j,-j)$
with $i,j\in\{0,1\}$ and coefficient one except at $(1,1)$, where
it is zero. Give the first and third sites weights $g\log2$ and the
others weight zero. For the cut $12|34$ the matrix on the supported
rows and columns in decreasing order is
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$.
Its two pivots each contribute two. One can also compute the
maximum in Theorem~\ref{A} for every $n$.
Remove the zero rows and columns for which the paired words are not
opposite in every position. The $(i,j)$-count block is then the
incidence matrix of disjoint subsets
of sizes $i,j$ in an $n$-element set. A nonzero entry requires $i+j\le n$,
and rank is at most $\min\{\binom ni,\binom nj\}\le\binom n{\lfloor n/2\rfloor}$.
Equality in both bounds is attained for complementary sizes
$\lfloor n/2\rfloor,\lceil n/2\rceil$, where the matrix is a permutation.
Consequently
\[
 M_n=2^n\binom n{\lfloor n/2\rfloor},\qquad
 4^n/(n+1)\le M_n\le4^n .
\]
The lower bound uses that the largest binomial coefficient is at least
the average. This verifies the value four over every field.
Over $\Q$ the full rank formula for $i+j\le n$ follows by complementing
one set and applying Gottlieb's inclusion-matrix theorem
\cite{Gottlieb}, transposing first if necessary. It is used for the
additional check of $Z_n$ in Section~\ref{s:code}. When $n=3$ and
$i=j=1$ the matrix of ones minus the identity loses rank modulo two.
\end{ex}

\section{Realizations and finite symmetries}\label{s:real}
The comparison of lattices in Section~\mbox{5.1~\cite{companion3}} starts with a
given isomorphism of realized tensors. There is an earlier question.
Which characters of the source category are obtained by evaluating
its tensors after realization? For a finite group one can often
answer this question by adjoining a shared label. We then spell out
what a comparison isomorphism gives even when the characters of
the source are unknown.

\begin{prop}[Finite group actions]\label{p:finite}
Let $G$ be a finite group with $|G|$ invertible in $K$. For the category
of finite-dimensional $K$-representations, forgetting the action
induces a homeomorphism
\[
 \Delta_k(\V)\xrightarrow{\ \sim\ }
 \Delta_k(\mathsf{Rep}_K(G)).
\]
If $T,U$ are invariant states and $F$ forgets the action, then
$F(T)\ord F(U)$ implies $C_G\bp T\ord C_G\bp U$ equivariantly,
where $C_G=\sum_{g\in G}e_g^{\otimes k}$ on left regular legs.
\end{prop}
\begin{proof}
Let $i$ equip a space with the trivial action. On each leg the map
\[
 K[G]\otimes X\longrightarrow K[G]\otimes iF(X),\qquad
 e_g\otimes x\longmapsto e_g\otimes g^{-1}x
\]
is equivariant, since $(hg)^{-1}hx=g^{-1}x$, and has inverse given
by $g$ on the second factor. This is the algebraic change of variables
in Fell absorption, cf.\ \cite[Lemma 1.1.6]{Peterson}. All legs in
a summand of $C_G$ have the same $g$, so invariance of $T$ gives
$C_G\bp T\simeq C_G\bp iF(T)$. Applying the trivial-action functor to
the ordinary local maps, tensoring them with the identity on each regular
leg and conjugating by these isomorphisms lifts the restriction. Apply the augmentation $e_g\mapsto1$ on each regular leg.
The output on $C_G$ is $|G|$, so rescaling one leg gives
$\one\ord C_G$. Every real character $\varphi$ has
$\varphi(C_G)\ge1$. Evaluating the displayed isomorphism therefore
allows cancellation in the positive reals and yields
$\varphi(T)=\varphi(iF(T))$. Thus pullback by $i$ is inverse to
pullback by $F$, and both are continuous by Proposition~\ref{p:sem}.
We have used cancellation only after evaluation. No converse to the
lifting implication in the raw order is needed.
\end{proof}

For $G\ne1$, a neutral diagonal in trivial representations cannot
produce $C_G$. Equivariance places its entire output in the tensor of
the fixed subspaces, each a single line in $K[G]$. The regular diagonal
has ordinary cut rank $|G|>1$. In particular equality of the spectra
does not identify the exact preorders. The argument also applies one
tensor at a time to representations with finite image in characteristic
zero, using the regular representation of the finite quotient through
which its finitely many legs factor.

\subsection{A modular exception}
The change of variables in the proof of Proposition~\ref{p:finite}
works in every characteristic. The use of the augmentation is more
delicate. When $|G|=0$ in $K$ the augmented state vanishes, and
cancelling $C_G$ after evaluation would require another reason for
its value to be positive. The following character shows that this
positivity can fail.

In characteristic two let $G=\langle s\rangle$ have order two and put
$N=s-1$. Since $N^2=0$, the assignment
$X\mapsto B(X)=\ker N/\operatorname{im}N$ is an additive functor.
This is degree-zero Tate cohomology since $1+s=s-1$ in
characteristic two. For its relation to semisimplification and
$\mathsf{Ver}_2=\mathsf{Vec}$ see \cite[Example 2.7(2) and the discussion
following Corollary 4.9]{EO}. We include the elementary argument.
Invariant representatives define the natural map
$B(X)\otimes B(Y)\to B(X\otimes Y)$. It is well-defined because
$Nx\otimes y=N(x\otimes y)$ if $y$ is invariant, and likewise for
the other factor. A basis of $\operatorname{im}N$ with chosen lifts,
completed in $\ker N$, decomposes $X$ into trivial lines and two-dimensional
regular modules. A regular factor tensored with any module is a sum of
regular modules by the leg isomorphism of Proposition~\ref{p:finite},
which itself used no division. The functor kills each regular module
and is the identity on trivial ones, proving that the natural map is an
isomorphism. The associativity, symmetry and unit conditions hold on
invariant representatives. Pulling back ordinary cut rank by $B$
gives a character taking value zero on $C_G$, whereas the forgetful
character takes value two. Thus the characteristic assumption cannot
simply be deleted.

\subsection{What comparison of realizations proves}
A comparison isomorphism gives a statement about the value of each
diagram once an appropriate target character has been chosen. This
requires no classification of the characters of the source. It is
therefore useful even when the source has many inequivalent
realizations or when only a small tensor subcategory is understood.

Let $\cD$ be an additive rigid symmetric tensor category with two
additive strong symmetric monoidal realizations $R_1,R_2$ in graded
vector spaces. Suppose that, after specified field extensions to one
field $\Omega$ with matching bicharacters, the realizations on the
tensor subcategory under consideration are monoidally isomorphic.
For any diagram $D$ representing a state, naturality gives
\[
 (\eta_{X_1}\otimes\cdots\otimes\eta_{X_k})R_1(D)=R_2(D)
\]
after identifying the units and extending scalars. Thus all characters
over $\Omega$ give equal values by Proposition~\ref{p:sem}. For the
weighted cuts of Theorem~\ref{C} the conclusion holds already for their
numerical evaluations over the original fields, because ranks of
prefixes are detected by nonzero minors and field extensions preserve
these. We do not identify arbitrary characters over two fields by this
argument.

As a simple realization invariant, let $X=\bigoplus_g X_g$ be
finite-dimensional. Its coevaluation has two-site value before taking
logarithms
\[
 \sum_g(\dim X_g)\exp(u(g))
\]
when the $X$ end has potential $u$ and the dual end has potential zero.
This follows from \mbox{(3.1)~\cite{companion3}} at unit distance. For a split
bigrading with multiplicities $h^{p,q}$ it gives the evaluation
$\sum h^{p,q}e^{sp+tq}$ for $u(p,q)=sp+tq$.
To recover the multiplicities from this function for all $s,t$,
multiply the associated Laurent polynomial by a monomial and use that
a polynomial vanishing on the positive quadrant is identically zero,
first in one variable and then in the other. This recovers the graded
dimensions and carries no assertion about algebraic cycles.

\section{Strassen duality at every occupied degree}\label{at13:sec}
A highest weighted coefficient and a prescribed coefficient answer
different conversion questions. The former can choose its degree
again at each length, and a given weight may expose an entire face.
We prove a uniform theorem for the latter. Both the input and the
output can be prescribed independently, at degrees which need not
lie on rational rays. A strict spectral margin will suffice for an
exact conversion at every sufficiently large occupied length.

Our starting points are Strassen's duality \cite[Theorem~3.8]{Strassen},
the interval theorem of Vrana and Zuiddam \cite[Theorem~1.1]{VZ}
and the coefficient maximum of OpenAI \cite[Proposition~2.5]{ATG30}.
In the common setting of ordinary symmetry and free degrees, mark
each homogeneous component by a distinct monomial with exponent its
degree in lattice coordinates, translating the exponents to be
nonnegative. The coefficient at the corresponding total exponent in
a power is the homogeneous block, extended by zero outside its
component spaces. Indeed every ordered word occupies its own
coordinate positions. Unused coordinates can be removed or restored
by local projections and inclusions. Thus in this setting the Gauss
maximum has exactly the prescribed interpretation, with the sign
of the weight reversed and the translation accounted for. We do
not need or assert a coefficientwise estimate for arbitrary
polynomials in which distinct words can cancel in one coordinate.

\subsection{A simultaneous finite-length estimate}
Write $A=\supp T$, $r=|A|$ and
$B_{n,a}=(\pow Tn)_a$ for a nonzero graded tensor $T$. Use any
abelian grading and crossing as in Theorem~\ref{A}. In this section
a block is considered only when it is nonzero. Its mean is
$q_a=\bar a/n\in Q_T$. Use the logarithmic rules of
Section~\mbox{4~\cite{companion3}}, including the unit condition on shuffles
at a finite place. Put
\[
 \beta_\Pi=w\log\sum_{c\in A}e^{\Pi(T_c)/w}-\min_{c\in A}\Pi(T_c).
\]
This bounds the range of all normalized block prices including
the profile, by Proposition~\mbox{4.1~\cite{companion3}}.

\begin{thm}[All coefficients at once]\label{at13:uniform}
There is a computable positive integer $K_A$ depending only on the
finite degree data such that for all $n,a$ as above,
\begin{equation}\label{at13:error}
 0\le n h_\Pi(q_a)-\Pi(B_{n,a})
 \le K_A\beta_\Pi+
 2K_Awr(1+\lfloor\log_2 n\rfloor)\log(n+1).
\end{equation}
In particular the estimate holds for all ordinary spectral points
$\Pi=\log f$, $w=1$, with a common constant, and simultaneously
for all local prices in Hypothesis~\mbox{5.1~\cite{companion3}} for a fixed
tensor and placement.
\end{thm}
\begin{proof}
We first record an integer proximity bound. Write the group generated
by $A$ as $\Z^u$ plus cyclic groups of orders $t_j$. Whenever $a$
is occupied and $y\in\R_{\ge0}^A$ satisfies
$\sum y_c=n$, $\sum y_c\bar c=\bar a$, there is an integral
$z\ge0$ of length $n$ and total degree $a$ in the actual group
with $\|z-y\|_\infty\le L$, for a fixed integer $L\ge1$.
To see this, in the free coordinates put the equality constraints
on the count vector and in the torsion coordinates put
$\sum_c c_j z_c-t_j v_j=a_j$, using fixed integer representatives
and unrestricted auxiliary variables $v_j$. In the real relaxation
$y$ extends to a point by solving for the $v_j$. The augmented
polytope is bounded and has an integer point by occupancy. Apply
the proximity theorem of Cook, Gerards, Schrijver and Tardos
\cite[Theorem~1(i)]{hn11:CGST} with zero objective as in the
proof of Theorem~\mbox{5.3~\cite{companion5}}. One can take the number of
variables times the largest absolute square subdeterminant of
the fixed inequality matrix, increasing to at least one.
Only the right side depends on $n,a$.

Put $K_A=2r(L+1)$. For $n\ge K_A$ set $d=\lfloor n/K_A\rfloor$.
Use the level-$d$ upper concave envelope $g_d$ in the proof of
Proposition~\mbox{4.1~\cite{companion3}}. At $q_a$ an optimal convex combination
uses at most $r$ blocks $B_{d,b_i}$. Indeed a vertex of the weight
polytope has at most $1+\dim Q_T\le r$ nonzero coordinates.
In terms of real numbers of copies $s_i$ this says
\[
 d\sum_i s_i=n,\qquad
 \sum_i s_i\bar b_i=\bar a,\qquad
 \sum_i s_i\Pi(B_{d,b_i})=n g_d(q_a)
 \ge n h_\Pi(q_a)-\frac{n}{d}wr\log(d+1).
\]
Here $n/d\le2K_A$, so this costs at most a logarithmic error at each step.

For each $b_i$ choose counts $y_i$ of one representing word of
length $d$. Apply proximity to $y=\sum_i s_i y_i$, and retain
$k_i=\max(0,\lfloor s_i\rfloor-L)$ copies of each block. The
vector $z-\sum_i k_i y_i$ is nonnegative. Indeed in any coordinate
used by a retained word, at least $L$ units were left before the
proximity correction. At the other coordinates use $z\ge0$.
Thus the residual degree $b=a-\sum_i k_i b_i$ is occupied at
length
\[
 l=n-d\sum_i k_i\le dr(L+1)\le n/2.
\]
If $l>0$ then $d(s_i-k_i)/l$ give convex weights with mean
$\bar b/l$ on the chosen level-$d$ means. By concavity,
$l h_\Pi(\bar b/l)\ge\sum_i(s_i-k_i)\Pi(B_{d,b_i})$.
On the other hand, ordered-group projection gives
$\Pi(B_{n,a})\ge\sum_i k_i\Pi(B_{d,b_i})+\Pi(B_{l,b})$.
Both residual contributions are read as zero for $l=0$.
The unnormalized deficit at $n$ is therefore bounded by that
at $l$ plus $2K_Awr\log(n+1)$. Iterate down to length below
$K_A$, where the bound $K_A\beta_\Pi$ suffices. Nonnegativity is
immediate from the definition of the profile.

For ordinary $\log f$, the values on the finitely many letters
lie between zero and their logarithmic ranks. Under the local
hypotheses, extraction of an entry of maximum absolute value and
\mbox{(5.3)~\cite{companion3}} give
\[
 \lambda\log m_v(T_c)\le P_v(T_c)
             \le H(T_c)+\lambda\log m_v(T_c).
\]
The left inequality uses that a nonzero scalar on unit spaces
has price $\lambda\log|\cdot|_v$. The finitely many nonzero
letter norms are one outside finitely many places and positive
at all remaining places. Hence $\beta_\Pi$ is uniformly bounded
for these prices too.
\end{proof}

This is a complement to the sharper error for the tilted maximum
in \cite[Proposition~2.5]{ATG30}. The point is that the same occupied
block works for all the prices. In particular for varying finite
sets of rational primes $\mathcal P_n$ of size $o(n/\log^2(n+1))$
one can replace
\[
 \sum_{p\in\mathcal P_n}\sum_{v\mid p}n_v
     \mathbb E_v\frac{H(B_{n,a})-P_v(B_{n,a})}{n}
\quad\text{by}\quad
 \sum_{p\in\mathcal P_n}\sum_{v\mid p}n_v
     \mathbb E_v\big(h_H(q_a)-h_{P_v}(q_a)\big)
\]
with error $o(1)$ uniformly in $a$. Apply \eqref{at13:error} to
both terms and use $\sum_{v\mid p}n_v=1$. This says nothing
about the total contribution from the complementary primes.

\subsection{A moving-degree comparison for actual restrictions}
Write $\Delta=\Delta_k(\V)$ and $h_T(f,q)=h_{\log f}(q)$ for
ordinary $f\in\Delta$. For nonzero ordinary tensors $B,C$ put
\[
 M(B,C)=\min\{m\ge1:B\ord D_k(m)\bp C\},
\]
using ordinary local linear maps. Let $M_{\rm cat}$ allow a
nonzero finite ordinary tensor returned exactly. When two blocks
have the same degree tuple these ordinary maps are also precisely
the graded maps on the two homogeneous blocks. For unequal tuples
the comparison below is after removing the two external labels.

\begin{thm}[Uniform comparison at moving degrees]\label{at13:main}
Fix $T,U$ over any field in this graded setting. Let
$B=B_{n,a}$ and $C=(\pow Un)_b$ be any occupied blocks and set
$q=\bar a/n$, $p=\bar b/n$. Then $h_T$ and $h_U$ are jointly
continuous in the ordinary point and mean, and
\begin{align}
 n^{-1}\log M(B,C)&=\max(0,D(q,p))+o(1),\label{at13:cost}\\
 D(q,p)&=\max_{f\in\Delta}\big(h_T(f,q)-h_U(f,p)\big).\nonumber
\end{align}
The error is uniform in both degrees and the same estimate holds
for $M_{\rm cat}$. For every $\delta>0$ all sufficiently large
$n$ and all these pairs with $D(q,p)\le-\delta$ admit the exact
restriction $B\ord C$ without assistance. Moreover for ordinary
rank and subrank, uniformly in all occupied $a$,
\begin{equation}\label{at13:extrema}
 \frac{\log\operatorname R(B)}n=\max_f h_T(f,q)+o(1),\qquad
 \frac{\log Q(B)}n=\min_f h_T(f,q)+o(1).
\end{equation}
\end{thm}

We give the proof because taking ordinary asymptotic ranks of a
different block at each length does not by itself give the
ordinary rank on the diagonal sequence of lengths.

\begin{lem}\label{at13:products}
For products $Z$ of $m$ members of a fixed finite list of
nonzero ordinary tensors,
$\log Q(Z)=\min_f\log f(Z)+o(m)$ uniformly in the choices.
For two products $W,Z$ of the same length from such lists,
\[
 \log M(W,Z)=
 \max\{0,\max_f(\log f(W)-\log f(Z))\}+o(m)
\]
uniformly.
\end{lem}
\begin{proof}
The last assertion is Theorem~\mbox{12.1~\cite{companion5}} applied to
the finite list of all pairs with trivial grading and unit
catalyst. For the first assertion the upper bound is monotonicity.
Given a sequence of lengths tending to infinity, pass to a
subsequence on which the proportions of the letters $Z_i$ tend
to $\alpha_i$. For arbitrary $\epsilon>0$ choose rational numbers
$u_i/l$ strictly below each positive $\alpha_i$ and nonnegative,
taking zero at zero coordinates, with total shortfall at most
$\epsilon$. There are enough letters to project to
$\lfloor m/l\rfloor$ copies of the fixed tensor
$\bp_i\pow{Z_i}{u_i}$, extracting a scalar from each unused
letter. Ordinary subrank duality
\cite[Proposition~1.6]{CVZ} gives a lower bound for the liminf
of the normalized log subrank of
$\min_f\sum_i (u_i/l)\log f(Z_i)$. All logarithms are bounded
between zero and the maximum log rank of a letter, so the
shortfall in the claimed limit is at most $\epsilon$ times that
bound. Let $\epsilon$ tend to zero. A sequence violating
uniformity would still violate it on such a subsequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{at13:main}]
The envelope $g_d(f,q)$ for $\Pi=\log f$ is continuous in $q$,
being a finite polyhedral concave roof on its polytope. More
explicitly its hypograph consists of the convex hull of the
finite lifted points plus the downward ray. In the affine hull
its finitely many defining inequalities are domain inequalities
and upper bounds by affine functions. In $f$ it varies uniformly
in $q$ by at most the largest change of a normalized block log
price at length $d$, a continuous finite test. Hence it is jointly
continuous. Proposition~\mbox{4.1~\cite{companion3}} gives uniform convergence
to $h_T$ with error $r\log(d+1)/d$. In particular the variation in
$q$ tends uniformly to zero with the distance in $q$, by first
fixing $d$ and bounding the slopes of its finitely many possible
upper facets using bounded heights and fixed horizontal
coordinates. The same argument applies to $U$.

We record a product that can be extracted from any source block
$C$. Fix $d\ge1$ and write $n=md+t$ with $0\le t<d$.
Take a word representing $b$. Set aside $t$ letters. Distribute
the remaining letters, sorted by their degree tuple, cyclically
into $m$ groups. Every group has size $d$, and its count of
each letter differs by at most one from the corresponding
remaining count divided by $m$. Denote the group sums by $b_i$
and the residual sum by $b_0$. Projecting the successive groups
of the original block at every site gives
\[
 Z=(\pow Ut)_{b_0}\bp\mathop{\boxtimes}_{i=1}^m(\pow Ud)_{b_i}
 \ord C ,
\]
interpreting a zero length as a unit. The chosen order is allowed
since every word of the prescribed sum occurs. Crossings between
groups give just an invertible scalar determined by their sums.
The means $\bar b_i/d$ differ from $p$ by $O_U(1/d+d/n)$.
By \eqref{at13:error}, uniform continuity and boundedness,
there exist $\eta_d\to0$ such that for all sufficiently large
$n$ at fixed $d$, independently of $b$ and $f$,
\begin{equation}\label{at13:extract}
 \log f(Z)\ge n(h_U(f,p)-\eta_d).
\end{equation}
For instance take $n\ge d^2$ and add to the length-$d$ normalized
error a uniform modulus at $O_U(1/d)$ and $1/d$ times a uniform
height bound for the residual loss.
Applying the subrank part of Lemma~\ref{at13:products} to $Z$
and then increasing $d$ proves the subrank lower bound for $C$.
The matching upper bound follows from
$n^{-1}\log f(C)\le h_U(f,p)$. This works for either tensor.

In the target use the same lengths but expand at all possible
group totals. There are at most
$J=(d+1)^{r(m+1)}$ ordered choices, with $r=|\supp T|$.
For each choice the ordinary product $W$ of its blocks satisfies
$W\ord B$ by projection. Conversely the sum of these products,
included in their local coordinate spaces and rescaled by the
shuffle scalars, gives $B$. Thus one can use neutral labels for
the sum of the individual costs and fold. In each term,
\[
 \log f(W)-\log f(Z)
 \le n\big(h_T(f,q)-h_U(f,p)+\eta_d\big).
\]
The product comparison lemma, with the finite lists of all blocks
of lengths at most $d$, bounds the logarithm of the total cost by
\[
 \log J+n\max(0,D(q,p)+\eta_d)+o_d(n),
\]
where the last error divided by $n$ tends to zero at fixed $d$.
Take $n$ large and then $d$ large. The matching lower bound,
even with arbitrary catalysts, follows by cancelling each positive
character value on the auxiliary factor and using
\eqref{at13:error} on the target. A unit source gives the
rank assertion.

Finally assume $D(q,p)\le-\delta$. Choose $L\ge1$ bounding
$\log\operatorname R(U)$ with $U$ here replaced, if necessary,
by the direct sum of its ordinary degree blocks. This bounds all
normalized log block values of $U$. Fix
$\theta=\min(1/2,\delta/(4L))$. Choose $d$ large enough that
$\eta_d\le\delta/4$ and $r\log(d+1)/d<\theta\delta/4$.
Separate from $Z$ a product $Z''$ consisting of the integer part
of the fraction $\theta$ of the multiplicity of each block type.
Write $Z=Z'\bp Z''$ up to permutation. Uniformly in $f$,
\[
 \theta\log f(Z)-O_d(1)\le\log f(Z'')
       \le\theta n L.
\]
Every $h_T(f,q)$ is nonnegative. Thus by \eqref{at13:extract},
$\log f(Z)\ge3n\delta/4$ and
$\log f(Z')-\log f(W)\ge n\delta/2$ for every target product.
Padding with units in Lemma~\ref{at13:products} gives
$\log M(W,Z')=o_d(n)$ uniformly and
$\log Q(Z'')\ge3n\theta\delta/4-o_d(n)$.
Consequently for all sufficiently large $n$ the latter subrank
pays for all $J$ products and their individual multiplicities.
Extract the diagonal from $Z''$, apply the selected maps to
$Z'$ on its separate copies, and fold at every site. This gives
$B\ord C$ as asserted.
\end{proof}

\subsection{The closed interval with prescribed limiting charge}
Strassen's question on the interval of values at a complex tensor
was answered by Vrana and Zuiddam \cite[Theorem~1.1]{VZ}. A related
precedent for imposing a composition is Vrana's probabilistic
refinement for graph spectra \cite[Proposition~3.4]{at13:Vrana}.
The following extension concerns ordinary rank and subrank of
the actual projected powers, and keeps the \emph{same} character
along the whole sequence.

\begin{cor}[The interval at every mean]\label{at13:interval}
Let the field have characteristic zero, let $q\in Q_T$, and take
any sequence $n_j\to\infty$ of lengths and occupied degrees $a_j$
with $\bar a_j/n_j\to q$. Write $B_j=B_{n_j,a_j}$. Then
\[
 \left\{\lim_{j\to\infty} f(B_j)^{1/n_j}:f\in\Delta\right\}
 =
 \left[\lim_{j\to\infty} Q(B_j)^{1/n_j},\
       \lim_{j\to\infty}\operatorname R(B_j)^{1/n_j}\right].
\]
All the limits exist, the left side is the image of
$f\mapsto\exp h_T(f,q)$, and both endpoints depend continuously
on $q$ on the whole polytope. Every mean admits such sequences.
\end{cor}
\begin{proof}
Rounding frequencies in a convex expression of $q$ gives
representing words and hence occupied degrees. Uniform convergence
of normalized log prices to $h_T(f,q)$ follows from
\eqref{at13:error} and uniform continuity in the mean. Formula
\eqref{at13:extrema} gives the two endpoints, with continuity
by the same uniformity. The ordinary spectrum is compact by the
argument of Corollary~\mbox{4.2~\cite{companion3}} and connected by
Proposition~\mbox{18.7~\cite{companion2}} based on \cite{VZ}. Its continuous
image contains every intermediate value.
\end{proof}

For trivial grading and $K=\C$ this recovers the interval conclusion
in \cite[Theorem~1.1]{VZ}. The topological input remains their
theorem. What has to be proved here is that \emph{every} occupied
sequence tracks the same continuous function of one ordinary
character, and that the one-shot endpoints have these limits even
as the block varies. Taking an interval for each $B_j$ separately
would allow the character to change with $j$. It would also give
the asymptotic rank of each fixed $B_j$ in place of its ordinary
rank.

\subsection{Closing the comparison intervals by face tensors}
The unrestricted potential space in Theorem~\ref{A} is in general
noncompact. Even for a single comparison, strict inequalities
pointwise in the potential need not give a uniform margin. There is
a finite list of face comparisons detecting this difficulty. Its
geometric precursor is the facial description of limits of finite
exponential families, see Csisz\'ar and Mat\'u\v{s}
\cite{at13:CM} and Malag\`o and Pistone \cite[Theorem~1]{at13:MP}.
We give the finite argument to track the tensor values as well.

For two nonzero graded tensors $T,U$ on the same sites use the real
degree space generated by their combined supports and let
$P=\conv(Q_T\cup Q_U)$. For a nonempty face $F$ of $P$, including
$P$ itself, let $T_F$ be the tensor keeping just the blocks whose
degree maps into $F$, and likewise for $U_F$. Either tensor may
be zero but their sum of prices is positive. Put
\[
 J_f(T,U;\ell)=
       \frac{\ph(T)}{\ph(T)+\ph(U)}.
\]
This bounded normalization records the full comparison ratio,
including zero and infinity at the boundary.

\begin{thm}[Every missing endpoint is a face value]\label{at13:face}
Over any field the closure of the set of $J_f(T,U;\ell)$,
as $f,\ell$ vary, is exactly
\[
 \bigcup_{\varnothing\ne F\ \mathrm{face\ of}\ P}
       \big\{J_f(T_F,U_F;\ell):f\in\Delta,\ \ell\in L^*\big\}.
\]
The same statement holds with $f$ fixed. In characteristic zero
the full set before closure is an interval, and every missing
endpoint is attained on a proper face. The following are equivalent
over every field.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $\sup_{f,\ell}\ph(T)/\ph(U)<1$.
 \item $\ph(T_F)<\ph(U_F)$ for every nonempty face, every
 ordinary character and every potential.
\end{enumerate}
Under these conditions a finite nonzero returned catalyst permits
the exact restriction from $U$ to $T$.
\end{thm}
\begin{proof}
We first justify the estimates, for $X=T,U$,
\[
 \ph(X_F)\le\ph(X)\le
 \ph(X_F)+\sum_{\bar a\notin F}e^{\ell(a)}f(X_a),
\]
summing only over occupied tuples. For the lower bound expose
$F$ by a real linear form attaining its maximum $h$ on $P$.
A block of a power of $X_F$ can only have total weight $nh$,
and every word of $X$ of that weight is already a word of
$X_F$. Thus the nonzero blocks at that weight coincide.
Apply the power formula of Theorem~\ref{A}. The upper bound
uses a direct sum of $X_F$ and the discarded blocks with their
degrees restored, followed by the local fold. In particular the
lower bound does not assume that deleting a face complement is
itself a local map.

For each face, add a large positive multiple of its exposing form
to a fixed potential. Divide the two prices by the exponential of
that multiple times $h$. The part on the face is unchanged after
normalization, by the power formula. The discarded terms tend to
zero by the displayed bounds. This proves that all proposed values
are limits.

Conversely take a converging sequence of comparison values with
parameters $f_j,\ell_j$. Pass to a subsequence on which we
can assume that a fixed real support point $z$ maximizes each
$\ell_j$ and that every difference $\ell_j(x-z)$ for a real
support point $x$ converges in $[-\infty,0]$. Then take a subnet on which the ordinary characters converge, using compactness. Let $E$ be the points with finite
limit, and put $V_0=\operatorname{span}\{x-z:x\in E\}$. The
restrictions to $V_0$ converge since they converge on a basis.
Extend these restrictions by zero on a fixed complement. The
differences between $\ell_j$ and the extensions vanish on $V_0$
and are strictly negative on all remaining $x-z$ for large $j$.
Any one such difference exposes a face $F$ with $E$ exactly the
support points on $F$. Let $\ell$ extend the limiting restriction
by the same complement. The normalized prices
$e^{-\ell_j(z)}\Phi_{f_j,\ell_j}(X_F)$ converge to
$e^{-\ell(z)}\ph(X_F)$ by Theorem~\ref{A}, since only the
restrictions on $V_0$ matter after normalization. The discarded
terms tend to zero, using the uniform ordinary rank bounds.
At least one limiting price is positive. Taking the quotient
proves the assertion, also for fixed $f$.

For characteristic zero use the connectedness of the
ordinary spectrum used in Corollary~\ref{at13:interval}
and the connected potential space. Finally, the compact closure
lies strictly below $1/2$ exactly when every face value is
strictly below $1/2$. This is precisely the uniform ratio gap.
Apply Corollary~\mbox{12.3~\cite{companion5}} to obtain the catalytic conversion.
\end{proof}

In the example $p=2x$, $q=1+x^2+y$ following
Theorem~\mbox{12.6~\cite{companion5}}, each finite comparison gives
$J<1/2$. On the bottom face with $x=1$ the value is $1/2$.
Here the diagonal rounding rule excludes the exact return at
multiplicity one. The face criterion just proved detects the
absence of a strict margin for arbitrary tensors. It does not
exclude exact conversions at equality in general.

\section{Which observations can determine a conversion rate?}\label{sy13:sec}

Forgetting a constraint gives a valid way to disprove a conversion
if it already fails in the larger class of maps. The converse can
fail even when we know much more than a few spectral inequalities.
We compare the \emph{entire isomorphism classes} in several
categories obtained by forgetting part of the structure. Each
category permits its own isomorphism. We do not supply compatible
identifications between different observations. In particular an
observer given the original joint action in a common basis has more
information than the observer in the theorems below.

Write $\rho(X,Y)$ for the supremum of $m/n$ over exact restrictions
from $n$ inputs $X$ to $m$ outputs $Y$, with $m,n>0$. The
unassisted rates below are achieved at finite powers. The same upper
bounds hold when one may consume any finite diagonal of tensor units
and return any nonzero finite catalyst in the specified category.
An additive test used repeatedly is the largest occupied weight in
a fixed family of local weight decompositions preserved by the maps.
Weights add under products, since the tensor product of the top
components is nonzero. Such a test cancels the catalyst and assigns
zero to the diagonal of units.

\subsection{Independent factors in an elliptic realization}
In Theorem~\mbox{B~\cite{companion5}} a CM label and independent spin frames
enter the same test. Here one may even retain all but one of
arbitrarily many independent groups. The omission of any one
of them makes the states isomorphic.

\begin{thm}[Loss of one factor]\label{sy13:main}
Let $r\ge1$ be odd. In the rational elliptic category of
Section~\mbox{7~\cite{companion5}} with $r$ independent non-CM curves and
one CM curve, there are four-site states $X,Y$ on identical local
objects such that
\[
 \rho(X,Y)=\rho(Y,X)=\frac{4r-1}{4r+1}.
\]
In the realization on the covering group, restriction to every
proper subproduct of the $r$ factors $\mathrm{SL}_2$ and the CM
torus makes $X,Y$ locally isomorphic. The same is true in the
full category after grouping any two sites. For the subproduct
tests, including the underlying vector spaces, there are common
rational bases in which the respective isomorphisms are signed
permutations. In particular those isomorphisms preserve the
corresponding integral lattices and orthonormal metrics simultaneously.
\end{thm}
\begin{proof}
Retain $D=\Q(\sqrt{-3})$, $Q_\pm$ and $Z_{i,\pm}$ of
Section~\mbox{7~\cite{companion5}}. At each of the four sites add a
multiplicity space $R'_i$ with trivial action, identified over
$\Q$ as a vector space with the realization of $R_i$. Write
$Z'_{i,\pm}$ for the same coefficient arrays on these copies.
All tensors on these trivial objects are permitted in the
realization, with the indicated coefficient field. Put
\[
 B_i(s)=Z_{i,s}\bp Z'_{i,-s},\qquad
 \pi(\tau)=\prod_{i=1}^r\tau_i,\qquad \tau\in\{+1,-1\}^r .
\]
At every site also use a trivial flag space with basis $e_\tau$
over $D$, descending by coefficient conjugation
$e_\tau\mapsto e_{-\tau}$. Its rational form has a basis consisting
of $e_\tau+e_{-\tau}$ and $\sqrt{-3}(e_\tau-e_{-\tau})$ for one
representative of each opposite pair. For $\epsilon=\pm1$ take
\[
 X_\epsilon=\sum_\tau e_\tau^{\otimes4}\bp Q_{\epsilon\pi(\tau)}
                       \bp\mathop{\boxtimes}_{i=1}^r B_i(\tau_i).
\]
Set $X=X_{-1}$ and $Y=X_{+1}$. Since $r$ is odd, conjugation
interchanges the terms at $\tau$ and $-\tau$, proving rationality.
All factors are even in the motivic realization. The common
scalar acts trivially.

Omit the CM torus. Swap its two conjugate basis lines on $N_D$
and apply the dual swap on $N_D^\vee$. The basis vectors can be
taken conjugate, since each lies on a line exchanged with the
other by conjugation. This swap has rational matrix
$\operatorname{diag}(1,-1)$ in the sum and scaled difference
basis used above, and it exchanges $Q_+$ and $Q_-$. If instead
the $i$th spin group is omitted, interchange the factors $R_i$
and $R'_i$ using their identified bases, and flip the $i$th bit
of every flag. This sends the term of $X$ at $\tau$ to the term
of $Y$ at the flipped word, since the label on $Q$ is then
unchanged. The flip commutes with coefficient conjugation and
permutes the rational sum and difference basis up to signs.
Using product bases throughout gives the simultaneous isometry
assertion. This choice of metrics concerns the ordinary realization,
with no requirement of a prescribed polarization or integral model
of the curves.

For a grouping of two sites, flip the first flag bit and use the
two-site isomorphisms of Section~\mbox{4~\cite{companion5}} on the grouped
pair to interchange $Z_{1,+}$ and $Z_{1,-}$ in the required
direction. Apply the same matrices to the trivial copies with the
opposite choice of sign. The block maps can be chosen conjugate
on opposite flags and are isomorphisms. They give the desired
grouped isomorphism with no change to $Q$.

For the upper bound use the conjugate of the four frames in
Theorem~\mbox{7.1~\cite{companion5}}, independently in every spin group, giving
largest total weights $8,4$ on $Z_{i,+},Z_{i,-}$ respectively.
The trivial copies contribute zero. At the first site add the CM
weight, giving $2s$ on $Q_s$. Independent flags prevent cancellation.
For $X_\epsilon$ the maximum is therefore
\[
 \max_{\tau}\big(8r-4\#\{i:\tau_i=-1\}+2\epsilon\pi(\tau)\big).
\]
It is $8r+2$ on $Y$ and $8r-2$ on $X$. Negating just the CM
weight reverses the two answers. Equivariance preserves these
weight spaces, so the upper bound follows in both directions.

For attainment take any positive even $t$ and let
$n=(4r+1)t$, $m=(4r-1)t$. For each word of $m$ output flags form
an input word of $n$ flags as follows. Partition the first $m$
positions in advance into $r$ sets of sizes $4t$ for $i<r$ and
$3t$ for $i=r$. In set $i$ flip just bit $i$ of each output flag.
In the $2t$ appended positions assign bit $i<r$ the majority sign
among the original output bits in set $i$, breaking a tie by
the first such bit. Assign bit $r$ its first sign from set $r$
in the first $t$ appended positions and the opposite sign in the
last $t$. This assignment is injective by the prescribed first
$m$ flips and commutes with opposite flags. The first $m$ CM
labels agree between source and target, and the appended ones
are balanced. Hence the sign lines have equal total CM weight
at every site, in either direction of conversion.

For bit $i$ write $d$ for the input count of plus signs less
the output count of plus signs. If the assigned set has size $L$
and $p$ of its original bits were positive, the flips contribute
$L-2p$. When $i<r$ the appended contribution is $2t$ for a
positive majority and zero for a negative one, with either value
permitted at a tie. For $i=r$ it is $t$. Thus in all cases
\[
 d\in2\Z,\qquad -2t\le d\le4t .
\]
The minus count difference is $2t-d$. The two sufficient
quantities $u,v$ in the construction of Theorem~\mbox{7.1~\cite{companion5}}
are $2t+d$ and $4t-d$, both even and nonnegative. The same two
quantities occur in reverse order for the trivial copy. That
construction consequently supplies all required factor maps,
using their underlying linear maps on the trivial copies. Choose
conjugate maps on opposite flag words. On each selected input
word take the product of the maps, the CM line identifications and
the relabeling to the output flags. Kill all unselected input
words. Each site sees the entire flag word, so these prescriptions
are local. Each target term appears once. Rational descent as in
Theorem~\mbox{7.1~\cite{companion5}} finishes the proof.
\end{proof}

Thus the comparisons $X\to X$ and $X\to Y$ have identical data
under every stated omission, even with access to all isomorphism
invariants of the restricted objects. Their exact rates differ.
The former is one by the same positive maximum-weight test. In
particular no rule factoring through this list of separate classes
can recover the rate. This conclusion includes any spectral or
adelic prices invariant under the exhibited isometries. It does
not apply to an observer allowed to keep the different symmetries
in a common frame and form new joint weights.

\subsection{Arbitrarily large losses under a finite family of projections}
For free gradings a related assertion can be made with arbitrarily
small positive rate. Let $\Gamma$ be finite-rank free abelian,
$k\ge2$ and $L=\ker(\Gamma^k\to\Gamma)$ as in Theorem~\ref{A}.
Use ordinary crossing. A list $A$ of elements of $L$ gives a
graded diagonal with one separate shared label for each occurrence.
For an additive map $p$ on $L$ an observation records the entire
multiset of projected labels, including multiplicities. This
determines the diagonal after any genuine coarsening of site
degrees or grouping inducing $p$.

\begin{thm}[Prescribed projections]\label{sy13:proj}
Fix any nonempty finite list of homomorphisms
$p_i:L\to L_i$ with nonzero kernels. For every rational
$0<\delta\le1/3$ and every field there are nonzero graded
diagonals $U,T$ with identical observations for every $p_i$,
but $\rho(U,T)=\delta$. The number of diagonal letters can be
fixed independently of $\delta$. Every stated upper bound
survives arbitrary neutral diagonal assistance and exact
return of a finite graded catalyst.
\end{thm}
\begin{proof}
Repeat observations if necessary so their number $s$ is at least
three. Choose a nonzero vector of each kernel and a rational
linear form $\ell$ nonzero on all chosen vectors, possible by
avoiding finitely many proper hyperplanes. Changing signs and
taking positive integral multiples gives vectors $v_i\in\ker p_i$
with common $\ell(v_i)=B>0$. Choose an integer $a>0$ clearing
the denominator of $\delta$ and set $b=a-s(1-\delta)a<a$.
To each subset $F\subseteq\{1,\ldots,s\}$ assign the label
\[
 w(F)=\sum_{i=1}^s (a+(b-a){\bf1}_{i\in F})v_i .
\]
Use all odd subsets in $U$ and all even subsets in $T$, retaining
separate letters even if labels coincide. Toggling $i$ preserves
$p_i(w(F))$ and exchanges the two lists. The common number of
letters is $2^{s-1}$. The largest $\ell$-values in the two
lists are $Bsa\delta$ and $Bsa$ respectively. Taking the largest
occupied degree with this linear form proves the upper bound.

Take $n$ divisible by $s$ and by the denominator of $\delta$,
and put $m=n\delta$. Given any word of $m$ even subsets, start
an input word of length $n$ with the singleton sets
$\{1\},\ldots,\{s\}$ in cyclic order. Assign three successive
positions to each output letter in order, which is possible
since $3m\le n$. Within each triple the three singleton indices
are different. Partition the even subset of the output into
pairs in increasing order and add each pair to the first member
of the triple whose singleton avoids that pair. Such a member
exists, and all the added pairs are disjoint. Each input letter
has remained odd. Removing the known singletons and taking the
union in a triple recovers the original output letter, so the
assignment is injective.

If $c_i$ output letters contain $i$, the corresponding input
count is $n/s+c_i$. The coefficient of $v_i$ in the displayed
expression for the sum of the input labels is
\[
 na+(b-a)(n/s+c_i)=ma+(b-a)c_i,
\]
exactly the output coefficient. This identity needs no
independence of the $v_i$. Matching each selected input word
to its unique output word and annihilating unused words gives
the restriction with no assistance.
\end{proof}

In particular one can impose all proper groupings into at least
two sites at once, together with every deletion of a coordinate
of the grading, whenever $\Gamma$ has positive rank. Indeed a
grouping which merges two sites kills opposite nonzero degrees
on those sites. When $k\ge3$ one can also impose the individual
site projections, so that the local graded objects agree. The
result allows any prescribed finite collection of rational scalar
projections if $\operatorname{rank}L\ge2$. For actual groupings or
coarsenings the matching bijections are permutations of shared
basis labels and hence simultaneous integral isometries in the
standard bases over $\Q$. As before, $U\to U$ has rate one,
whereas $U\to T$ has the same observed data and can have any
of the indicated rates.

There is a precise limitation. The separating potential $\ell$
is itself a free-degree test. Its largest weight is recovered
from the limit of $t^{-1}\log\sum_F\exp(t\ell(w(F)))$ as
$t\to\infty$, by bounding the sum between its largest term
and the number of terms times that term. This is already available
in the monomial setting of \cite[Proposition~2.5]{ATG30}. In fact,
for two finite lists a rational form can be chosen injective on
the union of their distinct labels by avoiding finitely many more
hyperplanes. Equality of the multiset under every rational form
would therefore imply equality of the lists up to order.
Theorem~\ref{sy13:proj} concerns a family fixed before the inputs
are chosen. Neither theorem asserts impossibility of proving the
underlying rate by other methods.

\begin{cor}[All rational rates]\label{sy13:all}
If the common number of letters may depend on $\delta$, the
conclusion of Theorem~\ref{sy13:proj} holds for every rational
$0<\delta<1$.
\end{cor}
\begin{proof}
Repeat observations to arrange $s(1-\delta)\ge2$ and use the same
lists with each letter repeated $E$ times on both sides, where $E$
is a positive integer satisfying
$E^{1-\delta}\ge 2^{(s-1)\delta}$. This does not affect the upper
bound or agreement after projection. For $n,m$ as before it
suffices to find any input word of the required degree for each
output word on the original alphabets, since $E^n\ge (2^{s-1}E)^m$.
Indeed even if every output word uses the same underlying input
word, the distinct additional input labels suffice to separate
all output words.

For output column counts $c_i$ we need an $n$-row binary table with
odd rows and column sums $d_i=n/s+c_i$. These integers satisfy
$n/s\le d_i\le n-n/s$ and $\sum_i d_i\equiv n\pmod2$.
Among the binary tables with these column sums choose one minimizing
the number of even rows. This number is even by the congruence.
If positive, all even rows must equal a common row $u$, since
exchanging a differing bit between two even rows would make both
odd. Any odd row differing from $u$ at three or more places would
allow a similar one-bit exchange with an even row. The number of
even rows would stay fixed, but the new even row would differ from
the untouched even row $u$, again impossible by minimality.
Thus every odd row has distance one from $u$. The sum of distances
from $u$ over all rows would be strictly smaller than $n$.
Yet column $i$ contributes either $d_i$ or $n-d_i$, hence at
least $n/s$, a contradiction. The odd rows give exactly the
degree match by the computation in Theorem~\ref{sy13:proj}.
\end{proof}

\subsection{A separation from the whole ordinary-crossing graded spectrum}
\label{sx13:sec}

There is an example in which one can keep the arrays, all degree
labels and all single-site morphisms fixed. We change only the
crossing rule used in composing systems. The term
\emph{ordinary crossing} here still requires degree-preserving
maps, but the crossing contributes the scalar one on all pairs
of degrees. We use finite exact return in both models.

\begin{thm}[An unbounded cost of changing the crossing law]
\label{sx13:main}
Let $s\ge2$ be even and $\operatorname{char}K\ne2$. There are
two explicit degree-zero states $X,Y$ on the same $4s$ sites
graded by $\Z/2$, with the following properties.
\begin{enumerate}
\item With ordinary crossing there is a finite nonzero graded
state $C_0$ for which $X\bp C_0$ and $Y\bp C_0$ are locally
isomorphic. Hence every ordinary-crossing graded spectral point
takes the same value on $X$ and $Y$.
\item With Koszul crossing the least neutral diagonal size in
a conversion of $n$ copies of $X$ to $m$ copies of $Y$, with any
nonzero finite returned catalyst, is exactly $2^{sm}$ whenever
$n\ge m\ge1$. One fixed catalyst suffices for every such pair.
Even for arbitrary $n,m\ge1$ the same lower bound holds.
\end{enumerate}
In particular, for $n=m$ the two minimal sizes are $1$ and
$2^{sn}$ on exactly the same data. On eight sites they are $1$
and $4^n$.
\end{thm}
\begin{proof}
Use the binary vector space $\mathbf F_2^s$ solely as a finite
index set with its usual addition and dot product. At each site
use a basis $|x\rangle$, $x\in\mathbf F_2^s$, of parity $x_1$.
Write $P_j$ for the permutation interchanging coordinates $1,j$,
including $P_1=1$. Order the sites in $s$ successive quartets
$ABAB$, using $A,B$ to distinguish two wires. Define the
\emph{physical} arrays by
\[
 X=\sum_{x,y}\bigotimes_{j=1}^s |x,y,x,y\rangle,\qquad
 Y=\sum_{x,y}\bigotimes_{j=1}^s |P_j x,P_j y,P_j x,P_j y\rangle .
\]
All coefficients shown are $+1$ for either crossing rule.
Each wire has total parity zero on every word.

For each wire take an auxiliary state with two slots at each
quartet, in their order along the wire,
\[
 C_A=C_B=\sum_{a:\,a_1=0}\bigotimes_{j=1}^s|a_j,a_j\rangle ,
 \qquad a\in\mathbf F_2^s ,
\]
with each bit having its own parity and just the unit line at
the first pair. The physical catalyst is the image of
$C_A\otimes C_B$ under the respective crossing rule from wire
order to physical order. It is nonzero and finite. Its two
physical versions need not agree, since the minimizations allow
the choice of catalyst.

With ordinary crossing, at either occurrence of $A$ in quartet
$j$ apply
\[
 |x,a_j\rangle\longmapsto
 |P_jx,a'_j\rangle,\qquad a'_j=a_j+x_1+x_j.
\]
This is an invertible basis permutation preserving parity since
$x_j+a'_j=x_1+a_j$. At $j=1$ the auxiliary bit stays zero.
Apply the same rule independently at occurrences of $B$, with
$y$ and its own auxiliary bits. For fixed $x$ the entire
auxiliary word $a$ is permuted bijectively, and similarly on
the other wire. Thus these local maps carry $X\bp C_0$ to
$Y\bp C_0$ exactly. Every spectral point is positive on $C_0$
by projection to one nonzero homogeneous coordinate, whose pure
line has a product inverse up to a nonzero scalar. Cancelling
its value proves the first assertion.

For Koszul crossing, regroup to wire order for analysis.
Moving a whole pair past another pair has sign one. Inside a
quartet the middle two slots cross once. The sign on $X$ is
$(-1)^{s x_1 y_1}=1$, and that on $Y$ is $(-1)^{x\cdot y}$.
The grouped cut ranks across $A|B$ are therefore one and $2^s$.
Indeed the first quartet makes the word vectors on each wire
linearly independent, and the binary sign matrix times its
transpose is $2^s I$, by cancellation in each nontrivial
character sum. These cut ranks multiply on categorical products,
since regrouping commutes with the product up to invertible
maps internal to the two sides, and the main states have only
even whole-wire labels. This last observation applies also when
the catalyst has odd labels on a whole wire. The cut rank of
any nonzero returned catalyst cancels. A neutral diagonal of
size $d$ thus requires $d\ge 2^{sm}$.

For the matching upper bound first treat $n=m=1$. Use the
physical catalyst obtained from wire order by Koszul crossing.
Naturality allows the calculation in wire order using precisely
the same maps at the individual sites. The two main wires and
the two auxiliary wires are each even, so reordering complete
wires contributes no sign. Within wire $A$, interleaving the
auxiliary slots with the main slots in the source gives sign
$(-1)^{\sum_j a_jx_1}$, since only the first auxiliary bit of
each pair crossing the second main slot of that pair contributes
after cancelling whole pairs. In the target the corresponding
sign is $(-1)^{\sum_j a'_j x_j}$. Use the preceding basis
permutations, now multiplying at the first occurrence of $A$
in quartet $j$ by
\[
 (-1)^{a_jx_1+a'_jx_j}.
\]
This corrects the interleaving signs using only that site's
data. Apply the same correction on wire $B$. After freeing the
auxiliary sums by their bijective reindexings, only the desired
factor $(-1)^{x\cdot y}$ between main wires remains to be supplied.

Use one neutral shared label $z\in\mathbf F_2^s$ and the expansion
\[
 (-1)^{x\cdot y}=\sum_z {\bf1}_{x=z}(-1)^{z\cdot y}.
\]
The multiplier on the left wire is imposed at its first site
and that on the right wire at its first site, using the input
basis indices before the permutations. Fold the diagonal labels
at all sites. All maps preserve parity. The resulting vector in
wire order, including the corrected interleaving signs, is exactly
the regrouping of the desired physical output with its catalyst.
Inverting the regrouping proves the one-copy restriction.

Repeat this restriction $m$ times with the same returned catalyst.
At each step tensor the local maps with identities on the other
systems and use the categorical permutations at each site to
arrange the factors. These permutations and their inverses
preserve total degree. The product of the neutral labels is a
neutral diagonal of size $2^{sm}$. If $n>m$, project each surplus
copy of $X$ at every site onto the zero word by an even covector,
giving scalar one. This proves the claimed upper bound.
\end{proof}

Thus even knowing the entire ordinary-crossing graded spectrum
does not determine the signed comparison. The pairs $X\to X$
and $X\to Y$ give identical lists of those values. Moreover,
over $\Q$ the ordinary isomorphism with auxiliary state is a
permutation of bases at each site, hence an integral isometry in
the indicated bases with standard metrics. On forgetting degrees
entirely, the local permutations $P_j$ already interchange the
main arrays without assistance. The conclusion concerns tests
factoring through these specified invariants. If one first
inserts the Koszul signs and then calls an ordinary rank
calculation, the information has changed. Indeed the proof uses
exactly such a rank calculation after the signed permutation.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Changes of symmetry and of grading}}
{\centering\small\scshape Changes of symmetry and of grading\par}\nopagebreak
\section{Changing the symmetry of an internally graded category}\label{r18:internal}
The construction of Theorem~\ref{A} also compares two symmetry
laws on the \emph{same} category. The distinction matters for a
central involution. Its eigenspaces are intrinsic to the object,
and an odd invertible object need not exist.

Suppose that each object of $\cC$ has a functorial finite direct
sum decomposition indexed by an abelian group $\Gamma$. Require
that the unit be neutral, that all structural maps respect the
grading, that tensor products add degrees and that a crossing
of homogeneous factors exchanges their degrees. For a bicharacter
$b$ as in Theorem~\ref{A}, let $\cC^b$ have the original product
and the symmetry multiplied by $b$ on homogeneous factors.
The bicharacter identities give the hexagons, and the condition on
$b(g,h)b(h,g)$ gives symmetry. A state will be called homogeneous
here when each leg is homogeneous, possibly of a different degree.

\begin{thm}[Comparison by homogeneous tests]\label{r18:twist}
There is a unique homeomorphism from $\Delta_k(\cC)$ to
$\Delta_k(\cC^b)$ preserving values on every homogeneous state.
Writing this map as $D_b$, one has
\[
 (D_b f)(T)=\lim_{n\to\infty}
 \left(\max_{a\in L} f((T^{\boxtimes_b n})_a)\right)^{1/n}.
\]
Here the power uses the modified symmetry and the subscript
retains the total degree at each site. The multiplicative error
bound of Theorem~\ref{A} holds. Successive changes by $b$ and
$c$ compose to the change by $bc$.
\end{thm}
\begin{proof}
Give each intrinsic summand its own degree as an \emph{external}
label. This is an additive symmetric strong monoidal functor from
$\cC^b$ into the externally graded category of Theorem~\ref{A}
built from $\cC$ with crossing factor $b$. Indeed the tensor
comparison regroups the summands by their total degree, and on
each pair the two symmetries have the same scalar. Pull back the
character of Theorem~\ref{A} with weight zero. This proves
existence, continuity and the formula. For a homogeneous state
the two powers differ only by a nonzero scalar, absorbed at one
leg, so the proposed values agree.

In either category a degree projection is a restriction.
Conversely the direct sum of all the projected states restricts
to the original state by adding the inclusions at each leg.
After $n$ copies of a state with $r$ blocks there are at most
$(n+1)^r$ possible total degree tuples. Consequently the maximum
of the values of the homogeneous pieces and $(n+1)^r$ times that
maximum bound the value of the power from below and above.
Taking roots proves uniqueness, also for a zero value. Composition
preserves the same homogeneous tests. Uniqueness therefore gives
the composition law, and $D_{b^{-1}}$ is a continuous inverse.
\end{proof}

A central involution gives a concrete source of signs that the allowed maps can detect.

\begin{cor}[Central parity]\label{r18:central}
Let $G$ be an affine group scheme over a field of characteristic
different from two and let $z\in G(K)$ be a central involution.
For representations with the symmetry defined by the parity of
$z$, every character is uniquely matched to an ordinary character
of $\operatorname{Rep}(G)$ by agreement on homogeneous states.
In the formula of Theorem~\ref{r18:twist} the error factor can
be replaced by $2^{(k-1)/n}$.
\end{cor}
\begin{proof}
The two idempotents $(1\pm z)/2$ are natural equivariant
projections. Tensor product multiplies their eigenvalues and
the sign is $b(i,j)=(-1)^{ij}$. Only $2^{k-1}$ degree tuples
have total parity zero, independently of the power.
\end{proof}

This matches characters without asserting that the identity
functor preserves crossings or that mixed states retain their
values. Example~\ref{ex:sign} illustrates the distinction. For
a representation of a general supergroup the parity projections
need not be intertwiners. The argument then lacks the projections
used in both inequalities.

\section{Comparison after a finite group permutes the degrees}\label{r19:parity}
The projections used in Theorem~\ref{r18:twist} can cease to be
morphisms after a symmetry is imposed. A common finite label lets
us compare before imposing that symmetry. We also test a different
obstruction, when the proposed crossing itself is unavailable.

\subsection{Descent using a shared label}
Let a finite group $H$ act on $\cC$ by additive $K$-linear
symmetric monoidal autoequivalences, with coherent composition
isomorphisms suppressed. An object of $\cC^H$ is an object $X$
with isomorphisms $hX\to X$ compatible with composition.
Morphisms commute with these isomorphisms. Tensor products and
direct sums carry the diagonal structure. Let $F$ forget it.
For a state $T$ in $\cC$ define $I(T)$ by taking the external sum
$\bigoplus_{h\in H}hT$ with translation on the indices at each
leg. This is a state in $\cC^H$. Write $C=I(\one)$ for the
regular diagonal and $N=|H|$.

\begin{thm}[Descent on the positive part]\label{r19:descent}
Pullback along $F$ induces a homeomorphism
\[
 \Delta_k(\cC)/H \ \simeq\
 \{\chi\in\Delta_k(\cC^H):\chi(C)>0\}.
\]
The right side is open and closed. It is the whole spectrum if
$N$ is invertible in $K$.
\end{thm}
\begin{proof}
On the semiring of states $I$ is additive and monotone, since
the translates of any local map give compatible direct sums.
For a state $U$ of $\cC^H$ and states $T,V$ of $\cC$,
\[
 I(FU)\simeq C\bp U,\qquad
 I(T)\bp I(V)\simeq\bigoplus_{a\in H}I(T\bp aV).
\]
In the first identity use the structure maps from the translates
of each leg of $U$. In the second the pairs $(h,ha)$ form
one orbit for each $a$ and give precisely the indicated summands.
Taking both states to be units shows that $\chi(C)$ is zero
or $N$. If $N$ is invertible, folding at every site and rescaling
one output gives the unit from $C$, excluding zero.

Put $S=\Sp_k(\cC)$. Given $\chi(C)=N$, the formula
$\beta(x)=\chi(I(x))/N$ on $S^H$ defines an additive normalized
monotone function. The second identity and invariance in $S$
show that $\beta(x)\beta(y)=\beta(xy)$ there. The invariant semiring lemma
\cite[Lemma~8.2]{companion2} identifies $\beta$ continuously with
a unique orbit of characters of $S$. For any representative $f$
one has $f(FU)=\beta(FU)=\chi(U)$ by the first identity. Conversely
$F I(x)$ is the orbit sum, so starting with $f$ recovers its
restriction to $S^H$. Both formulas are continuous on evaluations.
\end{proof}

We can also permute the homogeneous pieces provided we transport the local maps with them.

\begin{cor}[Permuted homogeneous pieces]\label{r19:permuted}
Under the hypotheses of Theorem~\ref{r18:twist}, suppose $H$
permutes degrees through automorphisms of $\Gamma$ preserving
the bicharacter. The spectra of $\cC^H$ and $(\cC^b)^H$ on
the positive parts of Theorem~\ref{r19:descent} are canonically
homeomorphic. Agreement on inductions of homogeneous states
specifies this correspondence uniquely.
\end{cor}
\begin{proof}
The same action preserves both symmetries. The map $D_b$
commutes with $H$ by uniqueness on homogeneous states, so it
descends and preserves the indicated tests. For uniqueness,
take finitely many homogeneous states $T_i$. Their products are
homogeneous and changing the crossing multiplies each product
by a nonzero scalar, removable at one site. Hence inductions
give sums over the orbit, with multiplicities, of all monomials
in the evaluations on the $T_i$. These determine the finite
multiset of evaluation vectors. For each vector in the union of
two candidate supports take a polynomial equal to one there and
zero at the remaining vectors by multiplying affine linear factors.
Thus representatives agree up to an element of $H$ on each finite
test set. Finiteness of $H$ gives one element working on all
tests. Theorem~\ref{r18:twist} now identifies the two orbits.
\end{proof}

For example, grade vector spaces by $(\Z/2)^d$ with sign
$(-1)^{a\cdot c}$ for degrees $a,c$ and let the symmetric group
permute the coordinates. In the permutation object consisting
of one line at each standard coordinate, projection to a single
line fails equivariance for $d>1$. In characteristic zero the
corollary still compares the full spectra. In positive characteristic
the excluded part can be nonempty, as in Section~\ref{s:real}.

\subsection{A parity test on one square}
There is a more basic obstruction for a representation of an
affine supergroup. We use finite dimensional super vector spaces
with even morphisms and a field of characteristic different from
two. By an ordinary flip we mean the linear map on the underlying
tensor square without a sign, extended from the ground field.

\begin{prop}[Square test]\label{r19:paritytest}
For a superrepresentation $X$, its ordinary flip on $X\otimes X$
is equivariant if and only if its two parity projections are
equivariant. Thus on any full tensor subcategory closed under
direct summands, the ordinary flips give a second symmetry
precisely when the parity pieces are subrepresentations on every
object. In that case Theorem~\ref{r18:twist} applies.
\end{prop}
\begin{proof}
Let $P$ denote the odd projection. Composing the ordinary flip
with the equivariant super flip gives $1-2P\otimes P$. Thus if
the ordinary flip intertwines, so does $P\otimes P$.
Take any supercommutative test algebra $R$ and group element
over it. Write its even action on $X_R$ as
$\left(\begin{smallmatrix} A&B\\ C&D\end{smallmatrix}\right)$
in a parity basis. The diagonal blocks are invertible. Indeed
the finitely many odd entries in this matrix and its inverse
generate a nilpotent ideal by anticommutativity. Modulo that
ideal the assertion follows from the inverse identities and
inverses lift across nilpotent ideals.

If the odd space is zero there is nothing to prove. Otherwise
the component from odd--odd to even--odd in the tensor square
has entries $\pm B_{ij}D_{ab}$. The component from even--odd
to odd--odd has entries $\pm C_{ij}D_{ab}$. Equivariance of
the projection kills both components, and multiplication by
the inverse of $D$ gives $B=C=0$. This works over every $R$,
including the universal point. Conversely an equivariant parity
splitting makes the ordinary flip the super flip times an
equivariant sign on each pair of summands. This also works for
distinct objects, and the ordinary hexagons hold on underlying
spaces.
\end{proof}

For the odd additive group take an even basis vector $e$ and
an odd one $u$, with action $e\mapsto e+\theta u$, $u\mapsto u$
for an odd parameter $\theta$. The projection fails to commute
with this action at the universal parameter. Therefore removing
signs on these same objects and maps cannot define a symmetric
comparison. The argument does not exclude comparisons through
a different tensor category.

\section{Comparison after all changes of degree of bounded rank}\label{r20:probe}
At any fixed length one integer linear form can separate a finite set
of degrees. This is useful for reconstruction. Compare the problem
of recovering a measure from projections in \cite[Theorem~3.1]{cw20}.
Here we compare exponential moments in given directions and allow
a different starting length for each observer.

\subsection{A criterion for an arbitrary collection of changes}
For a homomorphism $P:\Gamma\to\Lambda$, let $P_*$ sum the local
components with the same image degree. Require the source bicharacter
to be the pullback of the target bicharacter along $P\times P$.
This makes $P_*$ strong symmetric monoidal. Denote the induced map on
balanced tuples by $P_L$. For a nonempty collection $\mathcal P$ of
such homomorphisms put
\[
 \Omega=\bigcup_{P\in\mathcal P}
       P_L^*\operatorname{Hom}(L_\Lambda,\R)\subset L^*.
\]
Spectral comparison $T\le_{\rm sp}U$ means $F(T)\le F(U)$
for every character. In graded vector spaces write $m_n(T,U)$
for the minimum number of copies of $U^{\boxtimes n}$ in a shared
direct sum from which $T^{\boxtimes n}$ can be obtained, with
infinity if infeasible. The variant with return permits a nonzero
state tensored on both sides, chosen anew at each $n$.

\begin{thm}[Comparison criterion]\label{r20:criterion}
If $\Omega$ is pointwise dense in $L^*$, then for every base
category of Theorem~\ref{A} and all states,
\[
 T\le_{\rm sp}U\quad\Longleftrightarrow\quad
 P_*T\le_{\rm sp}P_*U\quad(P\in\mathcal P).
\]
If density fails, for each integer $N\ge2$ there are diagonals
over every field with $m_n(T,U)=N^n$ with or without return, but
$m_n(P_*T,P_*U)=1$ eventually for each $P$.
\end{thm}
\begin{proof}
Pullback of a target character fixes the character on degree zero.
It evaluates $E_a$ at the weight of $P_La$. Uniqueness and continuity
in Theorem~\ref{A} identify the tested characters with precisely the
pairs $(f,\ell)$ with $\ell\in\Omega$ and give the first assertion.

If density fails, restrict to a finitely generated subgroup of $L$
on which the restrictions already miss a nonempty open set. This is
possible by the definition of the pointwise topology. Modulo torsion
the subgroup is a lattice. In its real dual the closure of the
restrictions is a cone invariant under real scalings and containing
zero. In the open complement choose a rational vector $v$.
There are finitely many lattice vectors $a$ for which the simultaneous
inequalities $u(a)<0$ define an open cone containing $v$ and missing
the closed set. Indeed use rational coordinates with $v$ the first
basis vector and impose $u_1>0$ and $|u_j|<\eta u_1$ for all other
coordinates with rational $\eta>0$ small. Clear denominators
and lift to obtain a list $A\subset L$. Extend $v$ to $L$ by linear
extension after tensoring with $\Q$. Take
\[
 T=NE_0,\qquad U=E_0\oplus\bigoplus_{a\in A}N^2 E_a.
\]
The neutral letter supplies the upper bound $N^n$. For the lower
bound use the character of Theorem~\ref{A} over an ordinary cut
with weight $t v$. Its values on $T,U$ are $N$ and
$1+N^2\sum_a e^{tv(a)}$. The value on any nonzero catalyst is
positive by projection to a nonzero coordinate. Cancel it and let
$t\to\infty$ at fixed $n$.

For a fixed $P$, zero lies in the convex hull of the images
of $A$ in $L_\Lambda\otimes\R$. Otherwise strict separation in
their finite span and extension of a linear functional would give
a tested direction negative on the entire list. Take rational
convex coefficients at a vertex of the rational constraint polytope.
Clear denominators and repeat to remove torsion of the sum. This
gives a word of positive length $h$ in the nonneutral letters
whose image degree is zero. At length $n\ge h$ repeat it
$\lfloor n/h\rfloor$ times and fill remaining positions with the
neutral letter. Its multiplicity is at least
$N^{2h\lfloor n/h\rfloor}\ge N^n$. The labels occupy disjoint
basis positions at every site. Projection followed by rescaling
at one site to remove shuffle scalars gives the exact conversion.
This eventually exact comparison implies all regraded spectral
inequalities by taking $n$th roots.
\end{proof}

The criterion only asks for density on every finite set of degrees.
The following application explains the number of sites.

\begin{cor}[Common rank]\label{r20:rank}
For ordinary symmetry, all homomorphisms $\Z^d\to\Z^r$ give the
equivalence of Theorem~\ref{r20:criterion} for all base categories
precisely when $r\ge\min(d,k-1)$. Allowing all maps from an abelian
group $\Gamma$ to $\Q^r$, the same threshold holds with
$d=\dim_\Q(\Gamma\otimes\Q)$, possibly infinite.
\end{cor}
\begin{proof}
Identify $L$ with $\Gamma^{k-1}$ via the first $k-1$ coordinates.
In finite free coordinates a tested weight matrix factors through
a common $r$-row matrix. Its rank is at most $r$, a closed condition
by the minors. Conversely rational matrices of rank at most $r$
factor through integer rows by clearing denominators in a basis
for their row space. They are dense in the real matrices of rank
at most $r$, by approximating both factors of a rank factorization.
For arbitrary $\Gamma$ work on each finite-dimensional rational
span and extend the rational rows by zero on a complement. Below
the threshold take $r+1$ independent elements and a nonzero minor.
Theorem~\ref{r20:criterion} now proves Theorem~\ref{CP}.
\end{proof}

\subsection{How long a common observation remains accurate}
Put $k=d+1$ with $d\ge2$. Use $d$ columns in $\Z^d$ for
the first $d$ degrees and append the negative of their sum.
For the unit columns $e_i$ put
\[
 \mathcal A=\{u e_i^{\mathsf t}:u_i=1,\ u_j\in\{-1,0,1\}
                  \ (j\ne i),\ 1\le i\le d\}.
\]
Every member has trace one. Use the preceding pair $T,U$
with $A=\mathcal A$ and $v$ the negative trace.

\begin{thm}[Exact waiting time]\label{r20:wait}
For an integer $r\times d$ matrix $P$ let
$h(P)=\min_{0\ne u\in\ker P\cap\Z^d}\|u\|_\infty$,
with minimum of the empty set equal to infinity.
Without a catalyst one has
\[
 m_n(P_*T,P_*U)=
 \begin{cases}N^n& n<h(P),\\1& n\ge h(P).\end{cases}
\]
For $1\le r<d$ and $B\to\infty$,
\[
 \max_{|P_{ij}|\le B}h(P)\asymp_{d,r} B^{r/(d-r)} .
\]
\end{thm}
\begin{proof}
A sum of $j>0$ letters from $\mathcal A$ has trace $j$
and entries bounded in absolute value by $j$. If its image
vanishes, some nonzero column is a kernel vector. Conversely
a shortest kernel vector can be signed to have $u_i=h(P)$.
Write $u e_i^{\mathsf t}$ as the sum of $h(P)$ letters by
putting the sign of $u_j$ in the first $|u_j|$ slots of row $j$
of column $i$ and zero in the rest. This gives the first possible
zero word. Before that length only the neutral word contributes,
of rank one per copy on any cut. At and after it repeat the word
as in Theorem~\ref{r20:criterion}.

The upper bound is the elementary box argument for Siegel's lemma.
For $s=d-r$ and $L$ a sufficiently large constant times $B^{r/s}$
rounded up, $(L+1)^d>(2dBL+1)^r$. Two points of the integer box
$[0,L]^d$ have the same image. For the reverse bound choose $r$
distinct primes $p_i\le B$ each at least $c_r B$, by Bertrand's
postulate in successive dyadic intervals. Use rows encoding
\[
        p_i y_i= a_i\cdot x,\quad x\in\Z^s,\quad y\in\Z^r,
\]
where the rows $a_i$ are independent and uniform modulo $p_i$,
using representatives in $[0,p_i-1]$. For fixed $x\ne0$ write
$D$ for the product of those $p_i$ dividing all its coordinates.
Solvability in integers has probability $D/\prod_i p_i$.
There are at most $(3L/D)^s$ such $x$ of norm at most $L$ if
$D\le L$, and none otherwise. Summing over the at most $2^r$
products bounds the expected number by
$2^r(3L)^s/(c_r B)^r$, since $D^{1-s}\le1$.
Choosing $L$ a sufficiently small positive multiple of $B^{r/s}$
gives expectation less than one. A nonzero solution must have
$x\ne0$. This proves the matching bound.
\end{proof}

In particular the supremum over all rank-at-most-$r$ regradings of
the limiting $n$th root is one, while taking the supremum first
gives $N$ at every length. A height budget $o(n^{(d-r)/r})$
eventually gives only cost one, whereas a sufficiently large
constant times $n^{(d-r)/r}$ allows a test showing the entire cost.

\subsection{Descent and a Hodge realization}
The weight lines may be visible only over a splitting field.
A descent retaining an exposed weight will suffice.

\begin{thm}[Rational states of a torus]\label{r20:torus}
Let $G$ be a torus of dimension $d\ge2$ over a field $K$ of
characteristic zero. For every $N\ge2$ there exist two
$(d+1)$-site states in $\mathsf{Rep}_K(G)$ of exact neutral
multiplicity $N^n$ at every length, also with arbitrary exact return.
After extending scalars to a splitting field, restriction to any
fixed proper subtorus permits unassisted conversion at every
sufficiently large length.
\end{thm}
\begin{proof}
Fix a finite Galois splitting field and denote by $D$ the image of
its Galois group on the character lattice. On the space of matrices
use a rational positive definite inner product invariant under left
multiplication by $D$, obtained by averaging. Take an integral matrix
$z$ representing a positive multiple of $\ell(X)=-\operatorname{tr}X$
under this inner product. Then $z$ has trivial stabilizer in $D$,
since $\operatorname{tr}(gX)=\operatorname{tr}X$ for all $X$ forces
$g=1$. By Cauchy--Schwarz $\ell(gz)<\ell(z)$ for $g\ne1$.
Multiply $z$ by a large positive integer to ensure
$\ell(g(z+a))<\ell(z)$ for all $g\ne1$ and $a\in\mathcal A$.
For $g=1$ this follows from the trace.

Over the splitting field take the direct sums indexed by $g\in D$
of the pairs
\[
 NE_{gz},\qquad
 E_{gz}\oplus\bigoplus_{a\in\mathcal A}
                     N^{2|D|}E_{g(z+a)} .
\]
The semilinear action permutes the indices by left multiplication,
preserving labels within each summand. The local spaces and the
diagonal tensors therefore descend by Galois descent. The upper
bound follows by retaining just the $E_{gz}$ terms and copying
the resulting state $N^n$ times, equivariantly. For the lower
bound extend the maps to the splitting field and apply the
character with weight $t\ell$ as in Theorem~\ref{r20:criterion}.
The ratio tends to $N$ since $z$ is the unique highest label in
both lists before multiplicities.

Restriction to a proper split subtorus induces a matrix $P$ with
nonzero kernel. Write $h=\max_g h(Pg)$. For any output word of
orbit indices at length $n\ge |D|h$, one index $g$ occurs
$j\ge n/|D|$ times. In those positions use repeated zero words
for $Pg$ of length $h(Pg)$, leaving all other letters unaltered.
At least $j/2$ positions now have multiplicity $N^{2|D|}$, giving
at least $N^n$ choices over the same projected degree tuple.
The input labels remember the orbit word, so allocations for
different output words are disjoint at each site. Matching labels
gives the asserted local maps.
\end{proof}

Elliptic realizations let us compare the two gradings on a single class of geometric objects.

\begin{cor}[Elliptic motives and the Hodge bigrading]\label{r20:cm}
Let $s\ge2$ pairwise nonisogenous complex elliptic curves with
complex multiplication generate a rational category of pure
Andr\'e motives via their first motives, with modified symmetry.
At $s+2$ sites there are rational states with the preceding exact
cost $N^n$ whose complex Hodge bigradings allow unassisted
conversion at every sufficiently large length. This remains true
for restriction to each fixed proper subtorus of the split
Mumford--Tate torus.
\end{cor}
\begin{proof}
Imai's product theorem \cite[p.~367]{imai20} gives one independent
norm-one factor per curve. With the common weight the dimension
is $s+1$. The identification of this category with representations
of the Mumford--Tate group is recalled in the proof of
\mbox{Theorem~16.8~\cite{companion2}} and uses the motivated nature
of Hodge tensors for abelian varieties. The complexified Deligne
torus has dimension two, hence its image is a proper subtorus.
Apply Theorem~\ref{r20:torus}. Equivariance for that image is
exactly preservation of the two Hodge degrees over $\C$.
\end{proof}

The projected maps need only preserve the indicated complex
bigrading. Requiring rational Hodge morphisms would restore the
Mumford--Tate constraint. The example quantifies that difference
even when algebraicity of the relevant Hodge classes is known.

\section{Small supports and subtori over the ground field}\label{pro21:sec}
There are two ways to narrow the preceding tests. One can specify
in advance how few degrees occur, or one can require every testing
group and every local map to be defined over the original field.
The second restriction affects even two-site comparisons for
Hodge structures.

\subsection{An exact minimum for the number of degrees}
Assume ordinary symmetry and $\Gamma=\Z^d$. Identify the real space
of balanced degrees and its dual with $d\times(k-1)$ matrices by
omitting the last degree and using the entrywise pairing.
Fix $0\le r<\min(d,k-1)$ and put
\[
             s=r+1,\qquad q=\binom{r+2}{2}.
\]
For comparison on a finite support, the restriction of a weight to
the differences of the degrees suffices. This permits the following
application of the affine lower-rank theorem of Meshulam
\cite{pro21:Mesh}. See also \cite[Theorem~1]{pro21:Paz} for its
extension to arbitrary fields and the independent work of Quinlan
and de Seguins Pazzis. We include the real argument.

\begin{lem}[Matching a weight on a small subspace]\label{pro21:match}
On every real subspace $W$ of dimension less than $q$, each weight
agrees with a matrix of rank at most $r$. In particular it is a
limit on $W$ of weights pulled back from common changes to $\Z^r$.
\end{lem}
\begin{proof}
Consider the affine space of extensions of the required functional
on $W$. It has codimension $\dim W$. Take an element of least rank $h$.
By invertible row and column operations put it in the form with a
leading $I_h$ block and zeros elsewhere. If $h\ge s$, the direction
space intersects the symmetric matrices supported on that block
nontrivially, by dimension. A nonzero symmetric direction has a
nonzero real eigenvalue. Subtracting the direction divided by that
eigenvalue lowers rank, a contradiction. The approximation follows
by approximating the two factors of a rank factorization by rational
matrices, as in Corollary~\ref{r20:rank}.
\end{proof}

The affine span controls how many positions a separating projection must see at once.

\begin{thm}[Minimum joint support]\label{pro21:support}
If the affine span of $\supp T\cup\supp U$ has dimension less
than $q$, all common changes to $\Z^r$ detect spectral comparison
for this pair, over any base category of Theorem~\ref{A}.
The smallest possible size of the union for a failure is $q+1$.
This size suffices over every field for the exponential separation
of Theorem~\ref{CP}.
\end{thm}
\begin{proof}
For a nonempty union choose a degree $a_0$ in it. Take $W$ to be
the span of the differences from $a_0$. A weight change by $\ell'$
vanishing on $W$ multiplies both values in Theorem~\ref{A} by the
same number $\exp(\ell'(a_0))$, since each degree at length $n$
lies in $na_0+W$. Apply Lemma~\ref{pro21:match}, continuity and
pullback as in Theorem~\ref{r20:criterion}. The empty case is automatic.

For sharpness work in the leading $s$ by $s$ block. Let
$C_1,\ldots,C_{q-1}$ be an integral basis of the real space of
traceless symmetric matrices, in the sense of a real basis consisting
of integral matrices. Put $C_q=-\sum_{j<q}C_j$ and
$a_j=I_s+tC_j$ with $t$ a positive integer. Complete the degree
tuples by the balancing rule. The negative trace is strictly
negative on all $a_j$. For every matrix $Y$ of rank at most $r$
in this block, we claim that
\[
                        \max_j\langle Y,a_j\rangle\ge0
\]
once $t$ is large enough, uniformly in $Y$. For $s=1$ this is
immediate. Otherwise take $Y$ of norm one. If all
$\langle Y,C_j\rangle$ were nonpositive, their sum would force
all to vanish. The symmetric part of $Y$ would be scalar.
A nonzero scalar part would make $Y$ invertible, since the
remaining real skew-symmetric part has no nonzero real eigenvalue.
The scalar part can also be zero, in which case the trace vanishes.
To obtain uniformity, write $Y=Z+cI_s+A$ with $Z$ symmetric
traceless and $A$ skew-symmetric. Evaluating the quadratic form
on a unit kernel vector gives $|c|\le\|Z\|_{\rm F}$.
On the unit sphere of the traceless symmetric space, the positive
function $\max_j\langle Z,C_j\rangle$ has a positive minimum.
Thus $t$ times that maximum dominates $|\operatorname{tr}Y|$
by homogeneity. This proves the claim also for arbitrary norms.

Use the list of these $q$ degrees in the construction of
Theorem~\ref{r20:criterion}. The claim gives a zero word for each
projection and the trace gives the full lower bound. Together with
degree zero the list has exactly $q+1$ members.
\end{proof}

\subsection{Which rational subtori are large enough?}
Return to the notation of Theorem~\ref{pro21:CX}, with a finite
Galois splitting field $F/K$. Write $V=X_*(G)_\Q$, and let $M$ be
the character lattice over $F$. The equivalence for tori
\cite[\S1.1]{pro21:Moon} identifies the $K$-subtori with
$D$-stable rational subspaces of $V$, by intersecting with the
cocharacter lattice. In split coordinates an additive real weight is
a tuple of $k-1$ vectors in $V_\R$. Restriction to a subtorus tests
the tuples in its cocharacter space. For a disconnected subgroup,
a finite component group adds torsion to the character group and
does not enlarge the real weight space.

\begin{lem}[The two spanning dimensions]\label{pro21:span}
The greatest dimension of a $\Q[D]$-submodule generated by $k-1$
vectors of $V$ is $b$. For any finite list of nonzero rational
linear forms on $V$ there is a $D$-stable subspace of dimension $a$
on which none of them vanishes identically.
\end{lem}
\begin{proof}
By semisimplicity, a module is generated by $k-1$ vectors exactly
when it is a quotient of $\Q[D]^{k-1}$. The multiplicity of $V_i$
in the regular module is $e_i$, since an equivariant map to $V_i$
is determined freely by the image of $1$ and each copy contributes
$\dim_\Q\operatorname{End}_{\Q[D]}(V_i)$ parameters. Taking the
largest available multiplicity in each part gives $b$.

For each $i$ use a copy of $V_i$ embedded as
$x\mapsto(c_1 x,\ldots,c_{m_i}x)$ with rational coefficients.
For each listed form nonzero on that isotypic part, the condition
of vanishing on the copy defines a proper linear subspace of
coefficient tuples. Avoid this finite union and the zero tuple.
Taking the direct sum over $i$ proves the second assertion.
\end{proof}

For the positive direction of spectral detection we need to descend
an inequality, even when the individual split maps do not descend.
The following argument uses only the auxiliary tensor in
Theorem~\ref{B}.

\begin{lem}[Descent of comparison]\label{pro21:desc}
For states of $G$ over $K$, spectral comparison is equivalent to
spectral comparison over $F$ after extension of scalars.
\end{lem}
\begin{proof}
The forward implication is pullback. For the reverse we can
suppose both states nonzero, since a split cut detects every
nonzero state. Use a finite $D$-stable symmetric generating set
for $M^{k-1}$. The auxiliary state of Theorem~\ref{B} descends to
a state $u$ over $K$ by permutation of its labels.
For any $\delta>0$ the split comparison gives, for large $n$,
a conversion from
$\pow u{\lfloor\delta n\rfloor}\bp\pow Un$ to $\pow Tn$ over $F$.
Take the direct sum of the conjugate maps indexed by $D$ and
descend by the permutation action on this index. The maps over
$K$ give the same conversion after multiplying both sides by the
state $C$ obtained by descending the diagonal on $D$ with that
permutation action. This follows because both original endpoints
are already defined over $K$. The legs of $C$ have trivial $G$-action,
and $C\ne0$ by scalar extension. Projection to a nonzero coordinate
over $K$ shows $\one\ord C$. Cancel the positive value of $C$ in any
character, take $n$th roots and then let $\delta$ decrease to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pro21:CX}]
For any fixed power, use the second assertion of
Lemma~\ref{pro21:span} on the nonzero differences of all split
weights appearing on either side at each site of that power.
A map intertwining this subtorus preserves each full weight,
so it intertwines $G$ over $F$ and hence over $K$ when defined
there. This also detects the minimum number of neutral copies,
since introducing copies does not change the list of weights.

For spectral comparison every rational $(k-1)$-tuple belongs to
the cocharacter space of a subtorus of dimension at most $b$ by
Lemma~\ref{pro21:span}. Any spectral comparison after these
restrictions over $K$ also holds after extension to $F$.
Rational tuples are dense. Theorem~\ref{A} and
Lemma~\ref{pro21:desc} prove sufficiency.

We give a common construction for the converse statements when
$V\ne0$. For each family of subgroups to be tested we seek a
rational weight $v$ and a finite list $A\subset M^{k-1}$ with
$v(x)<0$ for $x\in A$, such that for every subgroup in the family
some nonempty word in $A$ has restricted sum zero.
For the spectral threshold take a tuple $v$ generating a submodule
of dimension $b$. The real tuples whose $D$-translates of their
entries span a space of dimension less than $b$ form a closed cone
by the minors of the matrix of these vectors. The tuple $v$ is
outside it. The cone construction of Theorem~\ref{r20:criterion}
gives $A$ and a zero word for each closed $K$-subgroup of dimension
less than $b$. This uses the final repetition to remove torsion
in the restricted sum.

For the fixed-power threshold choose one nonzero integral character
in the dual of each isotypic part, zero on the others, placed at the
first entry of the tuple. A single rational $v$ can be chosen
strictly negative on this independent list. Every subtorus of
dimension less than $a$ misses a whole isotypic part, so one letter
already restricts to zero.

For either list take a $D$-invariant rational inner product on
$M_\Q^{k-1}$ and choose a sufficiently large positive integral
multiple $z\in M^{k-1}$ of the vector representing $v$. Then
\[
 v(gz)\le v(z),\qquad v(g(z+x))<v(z)
              \quad(g\in D,\ x\in A).
\]
Indeed equality in the first inequality means that $g$ fixes $v$,
so $v(gx)=v(x)<0$. For all other $g$ the strict gap in the first
inequality grows linearly with the multiple.
Over $F$ form the pair of diagonals
\[
 T=\bigoplus_{g\in D}N E_{gz},\qquad
 U=\bigoplus_{g\in D}
 \left(E_{gz}\oplus\bigoplus_{x\in A}N^{2|D|}E_{g(z+x)}\right).
\]
Use distinct labels even for equal degrees. The free permutation
of the $g$ indices gives descent over $K$. Discarding the extra
letters proves the upper bound $N^n$ by equivariant matching.
For the lower bound pass to $F$ and evaluate a cut at weight $t v$.
In the ratio of the values of $T$ and $U$, the common number of
maximizing indices cancels, leaving $N$ as $t\to\infty$.
The character is positive on every nonzero auxiliary state.

Fix a $K$-subgroup and a zero word of length $h$. All its
$g$-translates are zero words for the same subgroup. In any orbit
index string of length $n\ge |D|h$, some index $g$ occurs at least
$n/|D|$ times. Repeat the translated word in those positions, leaving
the unused positions unchanged. At least $n/(2|D|)$ positions now
have multiplicity $N^{2|D|}$. Thus at least $N^n$ input labels
have the required restricted degree tuple. When $h=1$, the same
conclusion holds for every $n\ge1$ by replacing all occurrences
of the chosen index. Strings with distinct orbit indices have
disjoint input allocations. Make the choices on one representative
per $D$-orbit of strings and translate them. The action on strings
is free for $n\ge1$, so the resulting label matchings give local
maps over $K$. This proves both strict lower thresholds. For the
trivial torus the two bounds are zero and the lower-bound examples
have vacuous restriction conditions, satisfied by $N\one,\one$.
\end{proof}

The distinction between connected and disconnected tests in the
first threshold is necessary. A finite torsion subgroup $G[m]$
with $m$ sufficiently large separates any fixed finite set of
characters by reduction modulo $m$. Its dimension is zero. A
single such subgroup need not suffice for arbitrarily large powers.

\subsection{An application to rational Hodge structures}
For Hodge structures there is a reason that even two sites can
require the full dimension. The Hodge cocharacter and its conjugates
must generate the entire torus.

\begin{cor}[All Mumford--Tate tori]\label{pro21:MT}
For any nontrivial Mumford--Tate torus $G$ of a polarizable
rational Hodge structure, the spectral threshold is $\dim G$ for
all $k\ge2$. At two sites a single rational pair has exact cost
$N^n$ with or without return, but every proper closed rational
subgroup allows unassisted conversion over $\Q$ eventually.
If $X_*(G)_\Q$ is multiplicity free, one can choose the pair to
allow conversion already at length one on every proper rational
subtorus. This last assertion applies to the first Hodge structures
of any finite nonempty product of pairwise nonisogenous CM elliptic
curves.
\end{cor}
\begin{proof}
The Galois translates of the Hodge cocharacter span $V$ by the
generation criterion \cite[Proposition~4.2]{pro21:Milne}. Otherwise
the corresponding proper rational subtorus would contain both
complex cocharacters of the Hodge homomorphism. Hence one generator
suffices in Lemma~\ref{pro21:span}. For a multiplicity-free module
one also has $a=\dim G$. Apply Theorem~\ref{pro21:CX} in the
tensor category generated by the Hodge structure and its dual,
identified with $\mathsf{Rep}_\Q(G)$ by the Mumford--Tate
description. In the elliptic case the cocharacter module consists
of the common weight line and the distinct quadratic lines of the
norm-one tori by \cite[p.~367]{imai20}. Curves with the same
imaginary quadratic field are isogenous over $\C$, by commensurability
of their lattices up to homothety. Thus these lines are inequivalent.
\end{proof}

For the elliptic product, restriction to proper rational subtori
relaxes the equivariance required of a rational Hodge morphism.
In contrast, after splitting the torus, testing all one-dimensional
subtori is sufficient at two sites by Corollary~\ref{r20:rank}.
This difference concerns the field of definition of the subgroups,
and is independent of the algebraicity of Hodge classes.

For a concrete two-site example, take one CM elliptic curve with
imaginary quadratic field $E$. The torus is
$\operatorname{Res}_{E/\Q}\mathbb G_m$. On the two split character
coordinates conjugation interchanges the entries. Use the first
coordinate as exposing form, take $z=(2,0)$, and take the two
increments $(-1,-1)$ and $(-1,1)$. Each weight here stands for
the pair consisting of that weight and its negative. The orbit
construction in the proof of Theorem~\ref{pro21:CX} works with
multiplicity $N$ on the extra letters. The increments vanish
respectively on the norm-one torus and the scalar torus. These
are the only one-dimensional rational subtori because they
correspond to the two eigenspaces of conjugation. Either single
increment and its conjugate therefore give the matching for the
corresponding subtorus. In the full torus the largest first
coordinate is two, attained only at the unshifted $z$, which
forces cost $N^n$.

The same obstruction survives nonabelian factors. Indeed let
$\pi:J\to G$ be a surjection from a connected reductive group onto
one of the tori in Theorem~\ref{pro21:CX}. Pull the constructed
states back along $\pi$. A maximal torus of $J$ over an algebraic
closure maps onto $G$, since the quotient kills the derived group
and the connected center maps onto the abelianization. Hence the
map on split character lattices is injective. Extend the exposing
real functional from its image by linear extension. Restriction to
this maximal torus and the same cut computation give the lower
bound $N^n$ even with an arbitrary nonzero auxiliary $J$-state.
The upper bound pulls back directly. For a closed $K$-subgroup
of $J$, the unassisted upper bounds now apply according to the
dimension and connectedness of its image in $G$.

In particular, the abelianization of any Mumford--Tate group
is generated by the conjugates of the projected Hodge
cocharacter. The inverse image of a proper rational subtorus
containing those conjugates would contradict the defining
minimality of the Mumford--Tate group. Thus whenever the
abelianization is nontrivial, all rational subgroups with proper
image in it can simultaneously miss a two-site comparison.
When its cocharacter module is a sum of one trivial line and
mutually distinct nontrivial quadratic lines, the length-one
example works on all connected subgroups with proper image.
This conclusion leaves open what is detected by subgroups
surjecting onto the abelianization.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Reconstruction and rigidity}}
{\centering\small\scshape Reconstruction and rigidity\par}\nopagebreak
\section{What one ordered cut detects about the symmetry}\label{cut24:sec}
The earlier separation used one particular ordering and two
choices of symmetry. We now fix an arbitrary cut and optimize
the rank ratio over pairs which the entire first spectrum
fails to distinguish. The number of sites in a run plays
no role. Only the order in which the two sides alternate
matters. This yields a four-site test even when neither
crossing is the ordinary flip.

\subsection{From sites to runs}
Keep the notation of Theorem~\ref{cut24:main}. Group the
sites on side $A$ before those on side $B$, preserving the
orders within the two sides. Write $a_i$ and $b_j$ for
the degrees on the individual sites of $A$ and $B$,
respectively, indexed by physical position. The ratio of
the two regrouping scalars on a basis word is
\[
                      \prod_{j<i}\rho(b_j,a_i).
\]
Both radicals of $\rho$ agree because
$\rho(x,y)\rho(y,x)=1$. Hence each term depends only on
the classes in $H$. The same formula applies to runs with
their summed degrees. Indeed all sites of a run have the
same relative order with respect to every site of the
other side.

The two matrices are block diagonal after grouping rows
of total degree $g$ with columns of degree $-g$. On one
block the factor matrix has at most $d^{w_A-1}$ distinct
rows and $d^{w_B-1}$ distinct columns, where $w_A,w_B$
count runs on their respective sides. One run degree on
each side is determined in $H$ by the others. Since
$\min(w_A,w_B)-1=r$, the factor matrix has rank at most
$d^r$. Entrywise multiplication by a matrix of rank $u$
increases rank by at most a factor $u$, by expanding into
$u$ products of row and column multipliers. Apply this
to every block and sum, then interchange $b,c$. This gives
both inequalities. By Theorem~\ref{C} with zero weights,
$R_b$ is itself a spectral point, so equality of all
$b$-spectral values implies
\[
                    R_c(Y)\le d^{2r}R_c(X).
\]

\subsection{Two independent labels on each side}
The binary character matrix used in graph-state cut
calculations is classical \cite[Proposition~3]{cut24:graph}.
Here we need a perfect pairing on the constrained run
degrees, and two independent copies of it. We make the
pairing explicit to keep track of the actual local maps.

We may name the first side $A$, since reversing the order
of the two groups transposes the matrix and rescales each
total-degree block. Use the first $2r+2$ runs, with one
representative site in each. They alternate as
$A_1,B_1,\ldots,A_{r+1},B_{r+1}$. All other sites will have
degree zero. Set $U=H^r$. Choose a section of $\Gamma\to H$
taking zero to zero and denote its values by hats. For
$x,y\in U$ set $x_0=x_{r+1}=y_0=y_{r+1}=0$. The degrees
at $A_i,B_i$ are respectively
\[
              \widehat x_i-\widehat x_{i-1},\qquad
              \widehat y_i-\widehat y_{i-1}.
\]
Each side has total degree zero in $\Gamma$. The ratio of
the regrouping scalars is
\[
           P(x,y)=\prod_{i=1}^r
                    \rho(y_i,x_{i+1}-x_i),
\]
where $\rho$ now denotes its induced bicharacter on $H$.
This pairing on $U$ is nondegenerate because the difference
map in the second argument of $\rho$ is invertible and the
induced radical is zero. Its matrix has rank $D=d^r$.
Indeed its rows are distinct multiplicative characters.
Multiplying by the transpose of the entrywise inverse
gives $D I$ by translation of each nontrivial character sum.
If the field has positive characteristic, that prime cannot
divide $|H|$, since an element of that prime order would
pair trivially with all elements.

Give each site on side $A$ a basis indexed by $(x,u)\in U^2$
of degree determined by $x$ as above. On side $B$ use
$(y,v)$ with degrees determined by $y$. Each word used
below repeats the entire corresponding label at every site
on its side. Write $L_b(x,y)$ for the regrouping scalar of
such a word under $b$. Define the two arrays in physical
order by the following coefficients, zero off those words:
\[
 X_{x,u;y,v}=L_b(x,y)^{-1}P(x,y)^{-1},\qquad
 Y_{x,u;y,v}=L_b(x,y)^{-1}P(u,v)^{-1}.
\]
In $b$-grouped order both matrices have rank $D$. In
$c$-grouped order their entries become $1$ and
$P(x,y)P(u,v)^{-1}$, so the ranks are $1$ and $D^2$.
The degree assignment is the same on both arrays.

\subsection{Local implementation and exact return}
We must still show that all the spectral points agree in
the first model and that the second rank bound is attained
without allowing joint maps on either side of the cut.

\begin{proof}[Completion of the proof of Theorem~\ref{cut24:main}]
For each side $J$ let $V_J$ be the finite group of all
tuples of degrees in $\Gamma$ on that side with sum zero.
In $b$-grouped order form the product of the following two
states, one on each side. At all sites of $J$ repeat a
label $z\in V_J$, with degree $z_i$ at site $i$, and sum
over $z$ with coefficient one. Take the inverse $b$-regrouping
of this product as the auxiliary state $C$. It is nonzero
and has the all-zero word with coefficient one.

On side $A$, let $p(x)$ be the full tuple of assigned degrees.
At each site use the same permutation
\[
              (x,u,z)\longmapsto (u,x,z+p(x)-p(u)).
\]
It preserves the total degree at that site. Apply the
corresponding permutation on side $B$. The auxiliary sums
are preserved because the shifts are translations. In
grouped order the swap changes the coefficient $P(x,y)^{-1}$
to $P(u,v)^{-1}$ in the output variables.

For precision, the interleaving of the auxiliary labels
with the main ones on side $A$ supplies the scalar
\[
                J_A(x,z)=\prod_{i<j,\ i,j\in A}
                                      b(p(x)_j,z_i).
\]
Multiply the permutation at the first site on that side by
$J_A(u,z+p(x)-p(u))/J_A(x,z)$, and proceed in the same way
on $B$. These factors can be computed at one site because
each label is repeated in full. Crossings of complete sides
give scalar one. Naturality of regrouping now gives a local
isomorphism between $X\bp C$ and $Y\bp C$ under $b$.
Every spectral point takes a positive value on $C$ by
projection onto the all-zero word. Thus all the required
values agree. Iterating the maps with the same returned
state proves cost one at every power.

Under $c$, cut rank is multiplicative and positive on
nonzero auxiliary states. A neutral diagonal of size $m$
has rank $m$, so cancellation gives $m\ge D^{2n}$. For the
opposite inequality take the unit auxiliary state. In
$c$-grouped order the source has all coefficients one on
the repeated words. Use the neutral diagonal with labels
$(a,e)\in U^2$ and the identity
\[
 P(x,y)P(u,v)^{-1}=
 \sum_{a,e\in U}{\bf1}_{(x,u)=(a,e)}P(a,y)P(e,v)^{-1}.
\]
One site on $A$ applies the indicator and one on $B$ applies
the other factor. All sites discard the neutral label. The
maps preserve the degrees, so they work in physical order by
naturality. Repetition attains the bound for every $n$.
\end{proof}

For finite grading groups, agreement of the observed comparisons also carries metric information.

\begin{cor}[Recovery from indistinguishability]\label{cut24:metric}
For finite $\Gamma$, the relation of agreement on the whole
graded spectrum on four ordered sites determines the crossing
bicharacter. On the set of such bicharacters
\[
            \mathrm{dist}(b,c)=\log|\Gamma/\operatorname{rad}(c/b)|
\]
is a metric. At any fixed cut with $r>0$ it equals
$1/(2r)$ times the logarithm of the maximum ratio in
Theorem~\ref{cut24:main}.
\end{cor}
\begin{proof}
If $b\ne c$, the cut $13|24$ gives a pair agreeing for $b$
and distinguished for $c$. The quotient by the radical has size one exactly when the two laws agree. Inversion preserves
the radical. The intersection of the radicals for two ratios
is contained in the radical of their product. The index of
this intersection is at most the product of the indices by
the diagonal map into the two quotients. Taking logarithms
gives the triangle inequality.
\end{proof}

The same detection assertion holds for a torsion abelian
grading group. Two different laws differ on a finite subgroup
generated by two elements. The construction on that subgroup
provides the same local maps and the same rank obstruction
in the larger group. If the radical quotient is infinite,
the ratios for $r>0$ are unbounded. Indeed, take arbitrarily
many distinct cosets and for each pair choose an element
distinguishing their characters. All representatives and
witnesses lie in a single finite subgroup. Its restricted
radical quotient has at least the requested size.

For the ordinary and Koszul laws on $\Z/2$ in characteristic
different from two, four alternating sites give costs $1$
and $4^n$. With at most three sites every single cut has
$r=0$. This last statement concerns cut ranks only. The
maximum is a maximum of the ratios detected by the specified
cut, with no assertion that a cut computes arbitrary conversion
costs. The comparison fixes the arrays. A monoidal equivalence
which also changes their coefficients need not preserve this
question.

\section{Exact return when degrees need not be torsion}\label{catg25:sec}
Catalysis for ordinary multipartite tensors is already
present in stochastic local conversion \cite{catg25:chen}.
Here we ask how large a change of cut rank a returned
state can enable when the product is taken with a
different crossing law. We keep the physical grading,
including any infinite-order degrees. This distinction
matters even for the sign rule on integer degrees.

\subsection{A lower bound on the support of the returned state}
Write $\pi:\Gamma\to H$ for the quotient in
Theorem~\ref{catg25:main}. Form cyclic runs by joining the
first and last runs if they have the same side. There are
$r+1$ runs on each side in this convention. Omit one cyclic
run of each side, in any manner. For each degree tuple
in the support of $C$, record in $H$ the sum on each
of the $2r$ remaining runs. Denote by $s$ the number
of distinct records, counting the empty record once.

\begin{lem}\label{catg25:records}
If $Y\bp_b C\ord X\bp_b C$ with $C\ne0$, then
$R_c(Y)\le s R_c(X)$ for every choice of omitted runs.
\end{lem}
\begin{proof}
Write $C_\lambda$ for the part of $C$ with record $\lambda$.
For every main state $T$ we have
\begin{equation}\label{catg25:factor}
 R_c(T\bp_b C_\lambda)=R_c(T)R_c(C_\lambda).
\end{equation}
Indeed, compare the left side with the same product taken
under $c$, keeping the $c$-regrouping in both. On main and
auxiliary words of degrees $t,z$, the ratio of coefficients
from \eqref{eq:shuffle} is
\[
                    \prod_{i>j}(b/c)(t_i,z_j).
\]
Factors within one side depend only on its row or column
index. In the cross terms, auxiliary degrees enter through
their run sums in $H$. If the two end runs were joined, the
final one has no cross term. The initial one pairs with
the entire opposite main side, whose sum is minus the
main sum on its own side. Thus both end contributions
are again functions on just one side.

For a recorded run, the cross term uses a fixed auxiliary
sum and depends only on the opposite main side. For an
omitted run on $A$, replace its auxiliary sum by minus
the recorded sums on $A$ minus the entire auxiliary sum
on $B$. Its cross term now depends only on the $B$ index.
The same argument applies on interchanging $A,B$.
Consequently the two grouped matrices differ by invertible
row and column scalings. Multiplicativity for the $c$ product
gives \eqref{catg25:factor}.

Selecting a record amounts to projecting rows and columns
of the grouped matrix, since its conditions split between
the two sides. This rank estimate requires no joint local
operation. With $M=\max_\lambda R_c(C_\lambda)>0$, we get
\[
 \begin{aligned}
 M R_c(Y)&\le R_c(Y\bp_b C)\le R_c(X\bp_b C)\\
         &\le R_c(X)\sum_\lambda R_c(C_\lambda)
           \le s M R_c(X).
 \end{aligned}
\]
The middle comparison uses the same degree-preserving
local maps for either symmetry.
\end{proof}

Changing the weight of a label alters its contribution to the cut while leaving the set of records unchanged.

\begin{cor}\label{catg25:weights}
The same record bound holds for every weighted $c$-cut
in Theorem~\ref{C}. When $d$ is finite, spectral dominance
under $b$ bounds the ratio at every such weighted $c$-cut
by $d^{2r}$.
\end{cor}
\begin{proof}
For decreasing positive row and column weights
$a_i=e^{\alpha_i}$ and $q_j=e^{\gamma_j}$, append a zero
to each list. Twice summing by parts in Theorem~\ref{C}
expresses the value as
\[
          \sum_{i,j}(a_i-a_{i+1})(q_j-q_{j+1})r_{ij}.
\]
All coefficients are nonnegative. In homogeneous product
bases the scalings and projections above are diagonal,
so the rank equalities for scalings, the inequalities for
projections and subadditivity for the sum over records
apply to every prefix. The weighted cut is multiplicative
in its own model, monotone under local maps and strictly
positive on each nonzero state. This proves the first
claim by the same cancellation. For the second claim,
the block estimate of Section~\ref{cut24:sec} applies to
each prefix in the common order of the two models. Thus
each change of symmetry costs at most $d^r$, with the
weighted $b$-cut inequality between the two changes.
\end{proof}

A nonzero auxiliary state restricts to some $E_a$, which
is invertible. Exact return therefore implies the spectral
inequalities in Theorem~\ref{catg25:main}. For these weaker
inequalities we still have $R_b(Y)\le R_b(X)$. The block
argument at the start of Section~\ref{cut24:sec} uses only
finiteness of $H$. It gives the upper bound $d^{2r}$ for
finite $d$. When $r=0$ one side consists of a single run,
so every total-degree block has a factor matrix of rank
one, even for infinite $H$. The unit pair suffices if
$r=0$ or $d=1$. For finite $d$ equality forces every
possible record to occur, for each choice of omitted runs,
by Lemma~\ref{catg25:records}.

\subsection{Correcting the lifts at the source}
Suppose now that $1<d<\infty$ and $r>0$. Use the alternating
sites, the group $U=H^r$, the pairing matrix $P$ and
$D=d^r$ from Section~\ref{cut24:sec}. Write $p_A(x)$ for
the tuple with entries $\widehat x_i-\widehat x_{i-1}$ on
the chosen sites of $A$ and zero elsewhere on that side.
Use $p_B(y)$ on $B$. The pairing argument there applies
unchanged since the induced pairing on $H$ is nondegenerate.
The tuples $p_J$ need only be additive after projection
to $H$. We will account for the discrepancy in $\Gamma$.

Define, on either side $J$, the finite set of tuples
\[
 \mathcal E_J(x,u)=
 \{p_J(u)+p_J(z+x-u)-p_J(x)-p_J(z):z\in U\}.
\]
Each tuple sums to zero and has all entries in $\ker\pi$.
The set contains zero by taking $z=u$. We include each
distinct tuple once, regardless of its number of witnesses.

Describe the three states after $b$-regrouping, using the
inverse regrouping to define their physical coefficients.
Each label is repeated in full at every site of its side.
Only such repeated words occur. On $A$ the labels and
their tuples of actual degrees are
\[
 \begin{array}{ccl}
 C & z\in U & p_A(z)\\
 X & (x,u,e),\quad x,u\in U,\quad e\in\mathcal E_A(x,u)
     & p_A(x)+e\\
 Y & (x,u),\quad x,u\in U & p_A(x).
 \end{array}
\]
On $B$ use $w,y,v,f$ in place of $z,x,u,e$. The coefficients
of $C,X,Y$ in grouped order are respectively
$1,P(x,y)^{-1},P(u,v)^{-1}$. Under $c$-regrouping the
entries of $X$ become one since the corrections are in
the radical. Those of $Y$ become $P(x,y)P(u,v)^{-1}$.
The ranks are therefore $1$ and $D^2$. The support of $C$
has exactly $D^2$ tuples since the partial sums of the
projected degrees recover $z,w$.

On $A$, put $z'=z+x-u$. Retain precisely the labels with
$e=p_A(u)+p_A(z')-p_A(x)-p_A(z)$ and send
\[
                    (x,u,e,z)\longmapsto(u,x,z').
\]
Every site has the data for this filter. The displayed
condition gives equality of the input and output degrees
at each site in $\Gamma$. Each output label has exactly
one surviving preimage. For a main tuple $a$ define
\[
       J_A(a,z)=\prod_{\substack{i>j\\i,j\in A}}
                            b(a_i,p_A(z)_j).
\]
Multiply the map at the first site of $A$ by
$J_A(p_A(u),z')/J_A(p_A(x)+e,z)$. Use the same construction
on $B$. These factors account for the interleavings in
grouped order, since crossing two whole sides contributes
one. The surviving coefficient is $P(x,y)^{-1}$, precisely
the target coefficient in the swapped variables. This
proves $Y\bp_b C\ord X\bp_b C$ and allows reuse of $C$.

Under $c$, restrict $X$ to $e=f=0$. The resulting source
has all entries one on the repeated words. The indicator
expansion in Section~\ref{cut24:sec} gives $Y$ with neutral
diagonal size $D^2$. At power $n$ the lower bound $D^{2n}$
follows by cancellation of the nonzero auxiliary cut rank,
and the repeated construction attains it. Each power here
uses the product of its own model. The filters may discard
terms, so the argument proves directed comparison. The
mutual comparison in Theorem~\ref{cut24:main} retains its
separate finite-group proof.

\subsection{Unbounded distortion}
Suppose $H$ is infinite and $r>0$. First assume every
value of $\rho$ has finite order. Choose $N$ distinct
cosets and representatives in $\Gamma$. For each pair
choose a witness on which the two characters differ.
On the subgroup generated by these finitely many elements,
the restricted radical has finite index at least $N$.
Indeed, a common multiple of the orders of all pairings
of generators sends the subgroup into its restricted
radical. The witnesses preserve all the distinctions.
The finite-index construction on this subgroup gives a
ratio at least $N^{2r}$, and all its maps still preserve
the original degrees.

Otherwise choose $g,h\in\Gamma$ with
$\xi=\rho(h,g)$ of infinite order. Work on four alternating
sites with unit states elsewhere. Use $U=\Z/N\Z$ for
$N\ge2$ and representatives $\tilde x\in\{0,\ldots,N-1\}$.
In the preceding construction take
\[
 \begin{aligned}
 p_A(x)&=(\tilde xg,-\tilde xg),&
 p_B(y)&=(\tilde yh,-\tilde yh),&
 P(x,y)&=\xi^{-\tilde x\tilde y}.
 \end{aligned}
\]
The filtering and the exact return used only the defining
identity for the corrections, so they still work. The
$c$-rank of $Y$ is $N^2$, by the Vandermonde determinants
for the nodes $\xi^i$ and $\xi^{-i}$, $0\le i<N$.
The corrections now need not be in the radical. Their
first entries are $\alpha g$ and $\beta h$ with
$\alpha,\beta\in\{-N,0,N\}$, since the difference of two sums of
two representatives is a multiple of $N$ of magnitude
less than $2N$. For fixed $\alpha,\beta$ the $c$-grouped source
block has entries
\[
           \xi^{-(\tilde x+\alpha)(\tilde y+\beta)+\tilde x\tilde y}
            =\xi^{-\beta\tilde x}\xi^{-\alpha\tilde y}\xi^{-\alpha\beta}.
\]
Each of the nine blocks has rank at most one. Thus the
ratio is at least $N^2/9$. This completes the proof of
Theorem~\ref{catg25:main}.

\subsection{Four sites suffice}
A nontrivial quotient gives a ratio greater than one
at the cut $13|24$. The attaining or separating pair
admits exact return under $b$, whereas $R_c$ rules out
even spectral dominance under $c$. Thus either directed
relation on four sites determines the crossing law for
arbitrary abelian gradings.

For finite $d$ at this cut, each site of any maximizing
auxiliary state must support at least $d$ degrees, by taking
that site as one of the two recorded runs. The construction
uses exactly $d$ basis elements at each site. Moreover, if
the full degree support has its minimum size $d^2$, then
each choice of one site from each side determines the
entire auxiliary degree tuple from the two projected
degrees. In particular the flattening $12|34$ has at least
$d^2$ nonzero blocks in distinct block rows and columns,
so its rank is at least $d^2$ under either symmetry.
The constructed auxiliary state attains this bound as well.

For example, take $\Gamma=\Z$, $\operatorname{char}K\ne2$,
$b=1$ and $c(i,j)=(-1)^{ij}$. With lifts $0,1$ the
source has six labels per site and the target has four.
The auxiliary state uses two per site. Its four degree
tuples suffice for all powers under the ordinary symmetry,
while the sign symmetry requires neutral diagonal size
$4^n$. The local maps preserve integer degree throughout.

\section{Three sites and twisted multiplication}\label{tri26:sec}
Each cut now isolates a single site. Multiplication supplies a
different invariant. After taking a power, its centre counts the
independent simple blocks. The size of each block controls a
spectral value. Only the second detection argument needs an
exponent bound.

\subsection{Exact return and scalar extension}
Write $X\leq_b^* Y$ if $X\bp_b C\ord Y\bp_b C$ for some nonzero
graded state $C$, and $X\sim_b^* Y$ for the two directions.
Compositions use the product of the auxiliary states, with the
symmetry used to reorder them. Write $X^{[m]}$ for the $m$-th
product in the current crossing. Let $D_r$ be the neutral diagonal
of size $r$ and $M_s$ the neutral multiplication tensor of $s$ by
$s$ matrices, with the first two legs dualized.

\begin{lem}[Two descent operations]\label{tri26:return}
For nonzero three-site states, $X^{[m]}\leq_b^* Y^{[m]}$ for any
$m\ge1$ implies $X\leq_b^* Y$. Moreover an exact-return comparison
over an algebraic extension descends to the original field.
\end{lem}
\begin{proof}
Multiply the auxiliary tensor for the powers by
$\bigoplus_{i=0}^{m-1}X^{[i]}\bp_b Y^{[m-1-i]}$.
On multiplying by $Y$ the block $Y^{[m]}$ converts to $X^{[m]}$.
The remaining blocks agree up to permutation with those in the
product by $X$. This is the block construction for catalysis
\cite{catg25:chen}.

For descent take a finite extension $B/K$ defining all data and
a nonzero $K$-linear form $\lambda$ on $B$. Replace each coefficient
$z$ of the auxiliary tensor by the three-linear form
$(u,v,w)\mapsto\lambda(zuvw)$ on three extra neutral legs.
This auxiliary tensor remains nonzero. Replace each entry $a$ of
each combined local matrix by the transpose of multiplication by
$a$ on $B$. This inserts the product of the three entries under
$\lambda$. Summing the original contraction identities gives
precisely the required target with the new auxiliary tensor, since
all crossing scalars belong to $K$.
\end{proof}

\subsection{An exact power calculation}
Let $G$ be a finite subgroup of the grading group of order $N$
invertible in $K$. For a bicharacter $\alpha:G^2\to K^\times$ use
the state, with subscripts giving degrees,
\[
 T_\alpha=\sum_{x,y\in G}\alpha(x,y)
     e_x\otimes e_y\otimes e_{-x-y},\qquad
 L_b(x,y)=b(x,y)\alpha(x,y)/\alpha(y,x).
\]
Set $d=[G:\operatorname{rad} L_b]$, where the radical pairs
trivially with every element. The diagonal of $L_b$ may contain
minus signs. In multiplication coordinates the two input indices
are dual and the output index is negated.

\begin{prop}[Block formula]\label{tri26:block}
For every even $m>0$ divisible by the exponent of $G$,
\[
             T_\alpha^{[m]}\sim_b^*
             D_{(N/d)^m}\bp M_{d^{m/2}} .
\]
Over an algebraically closed field an isomorphism after adjoining
one $T_\alpha$ suffices.
\end{prop}
\begin{proof}
Use $n=m+1$ and extend scalars to an algebraic closure. The
interleaving multiplier of two words is
$b(-x,x')b(-x-y,y')$. Removing the two factors on individual
sites leaves $b(x,y')^{-1}$. Thus the power, up to local
isomorphism, is the multiplication tensor on $G^n$ with cocycle
\[
 \theta(x,y)=\prod_i\alpha(x_i,y_i)
              \prod_{i<j} b(x_i,y_j)^{-1}.
\]
The basis elements $u_x$ multiply by $u_xu_y=\theta(x,y)u_{x+y}$.
Bilinearity gives associativity and the commutator is
\[
  \theta(x,y)/\theta(y,x)=
  \prod_i L_b(x_i,y_i)\big/ b\Big(\sum x_i,\sum y_i\Big).
\]
The kernel $U$ of the sum map and the diagonal copy of $G$ are
complementary since $n$ acts as one on $G$. They commute in the
twisted algebra by the displayed formula. The first factor is
neutral. The diagonal has its original degrees and commutator
$\alpha/\alpha^{\rm op}$. Its cocycle differs from $\alpha$ by
a symmetric bicharacter. The associated commutative extension by
the multiplicative group splits by lifting each cyclic generator
and rescaling its lift to have the prescribed order. This gives a
degree-preserving basis change.

On $U$ a radical element has all coordinates equal modulo
$\operatorname{rad} L_b$, by testing opposite elements in any two
places. Their sum is zero and $n$ acts as one, so each lies in this
radical. The converse is immediate. The centre consequently has
dimension $(N/d)^m$, by comparing coefficients under conjugation
by each $u_x$. The twisted algebra is semisimple since averaging
a vector-space projection over conjugation by the basis units
splits every submodule. Over the algebraic closure the centre
therefore splits as a product of copies of the field. The coset
representatives of the radical give a free basis over the centre
of cardinality $d^m$. Each simple block is a full matrix algebra
of size $d^{m/2}$. Multiplication of the two commuting factors
identifies their tensor product with the entire algebra by the
basis decomposition. Returning the diagonal factor and applying
Lemma~\ref{tri26:return} proves the claim.
\end{proof}

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\node (a) at (0,0) {$T_\alpha^{[m+1]}$};
\node (b) at (6,0) {$T_\alpha\bp_b D_{(N/d)^m}\bp_b M_{d^{m/2}}$};
\node (c) at (0,-1.15) {$T_\alpha^{[m]}$};
\node (d) at (6,-1.15) {$D_{(N/d)^m}\bp M_{d^{m/2}}$};
\draw[<->] (a)--node[above]{split over $\overline K$}(b);
\draw[->] (a)--(c);\draw[->] (b)--(d);
\draw[<->] (c)--node[above]{exact return over $K$}(d);
\end{tikzpicture}
\end{center}
The vertical step retains the diagonal factor as an auxiliary state.
No cancellation law for restrictions is being assumed.

\subsection{An exact classification at equal local ranks}
Allow a neutral multiplier $D_a$, replacing $N$ by the local rank
$P=aN$ and keeping $d$ unchanged. This includes every $D_a$ via
the trivial subgroup. We show that at fixed $P$ the only
comparable pairs are equivalent ones.

\begin{thm}[Classification by one index]\label{tri26:class}
Two such states of equal local rank admit a directed exact-return
comparison if and only if their indices $d$ coincide. In this case
both directions hold. The same test applies to their equal positive
powers.
\end{thm}
\begin{proof}
Use a common even multiple $m$ of the two group exponents.
Equality of indices gives identical neutral forms by
Proposition~\ref{tri26:block}. Apply Lemma~\ref{tri26:return}.

In the other direction the proposed comparison of the powers would
give a comparison of the neutral forms with a common nonzero
auxiliary tensor $C$. There are no crossing factors against these
neutral tensors. As ordinary tensors the two products have equal
local ranks at every site. Passing to the images of the three
flattenings, a restriction is then an isomorphism, since each
local map surjects onto the corresponding image.

Following the centre formalism of \cite{tri26:center}, for an ordinary tensor $Z$ in these minimal spaces let $z(Z)$
be the dimension of the intersection of the three subspaces
obtained by applying an arbitrary endomorphism on just one of
the respective legs. This positive integer is invariant under
isomorphism and multiplicative. Indeed the three spaces for a
product are products of the corresponding subspaces, and
$\bigcap_i(A_i\otimes B_i)=(\bigcap_i A_i)\otimes(\bigcap_i B_i)$
by taking intersections separately against the two ambient spaces.
For a unital algebra the common elements are the bilinear maps
$A(x)y=xB(y)=C'(xy)$. Substitution of the unit on each side
identifies them with multiplication by a central element. Thus
$z(D_r)=r$ and $z(M_s)=1$. Cancelling $z(C)$ gives equality
of the two integers $(P/d)^m$, as claimed.
\end{proof}

\subsection{Recovering the crossing}
To turn this classification into a test for $b$ we need only
subgroups on at most two generators. We compare arrays using the
same coordinates in both products.

\begin{proof}[Proof of Theorem~\ref{tri26:main}]
For two sites the entire multiplier in \eqref{eq:shuffle} is
$b(-x,x')$, removable on the first site. The restricted semiring
and exact-return comparisons are therefore the same for every
crossing.

Suppose $b\ne c$. Pick a finite subgroup $G$ generated by a
witnessing pair. In positive characteristic remove the primary
part at the characteristic, on which both bicharacters are
trivial. Write $b(x,x)=(-1)^{\chi(x)}$ for the parity character,
using $\chi=0$ in characteristic two. Put
$s(x,y)=(-1)^{\chi(x)\chi(y)}$. Since $s/b$ is alternating we
can choose $\alpha$ with $\alpha/\alpha^{\rm op}=s/b$ by assigning
the corresponding values above the diagonal in a cyclic
decomposition and ones elsewhere. Hence $L_b=s$.

If the parities differ, interchange the crossings if necessary and
take just a cyclic witness with trivial $b$ and nontrivial $c$.
Then $T_1$ and $D_N$ have equal indices for $b$ and distinct
indices for $c$. If both parities vanish, compare $T_\alpha$ with
$D_N$ on the witnessing group. Their $b$-indices are one whereas
$L_c=c/b$ is nontrivial for the first tensor.
If both parities are the same nonzero character, take a cyclic
subgroup $H$ generated by an odd element and compare $T_\alpha$
with $D_{N/|H|}\bp T_{\alpha|_{H^2}}$. Both $b$-indices are two.
The second $c$-index is two since alternating forms vanish on
$H$. The first is larger. Indeed a pairing of radical index two
with this diagonal must be $s$, by passage to the two-element
quotient, whereas $L_c=sc/b\ne s$. This proves exact detection.

For the spectral assertion, let $f$ be the neutral restriction of
a spectral point $F_b$. Every nonzero graded tensor here has
positive value by projection onto a single homogeneous word and
then onto a nonzero coefficient. Thus auxiliary factors cancel.
Since $M_i\bp M_j\simeq M_{ij}$ and $M_i\ord M_j$ for $i\le j$,
comparison of $i^u$ with consecutive powers of two gives
$f(M_i)=i^{w_f}$ where $w_f=\log_2 f(M_2)$. Consequently
\[
       F_b(D_a\bp T_\alpha)=P\,d^{\,w_f/2-1}.
\]
By Strassen duality \cite[Theorem~3.8]{Strassen} there is an
ordinary $f$ with $w_f=\omega_K$, the matrix multiplication
exponent, and Theorem~\ref{A} extends it. When $\omega_K>2$
this separates exactly the unequal indices needed above. The
value $9/4$ reported in \cite{tri26:open} would give exponent
$1/8$ on $d$. The exact comparison result uses no such input.
\end{proof}

\section{Relative costs for three-site multiplication tensors}\label{cost26:sec}
A strict inequality of local ranks can leave unused capacity for
conversion. At equality the centre of the multiplication algebra
can instead prevent a restriction altogether. We compute the price
of this difference while retaining arbitrary auxiliary states and
all ground fields.

\subsection{The family and its neutral representatives}
For a finite subgroup $G$ of an abelian grading group, with $|G|$
invertible in $K$, take a bicharacter $\alpha$ and a crossing $b$
as in Theorem~\ref{tri26:main}. Let $D_a$ denote the neutral
three-site diagonal and $M_s$ the neutral tensor of square matrix
multiplication of side $s$. The state and its two parameters are
\[
 X=D_a\bp\sum_{x,y\in G}\alpha(x,y)e_x\otimes e_y\otimes e_{-x-y},
 \quad P=a|G|,\qquad
 d=[G:\operatorname{rad}(b\alpha/\alpha^{\rm op})].
\]
Basis subscripts are degrees. Use independently chosen data
for $Y$ with parameters $Q,e$ in the same graded category.
Write $X^{[n]}$ for the graded product of $n$ copies.
We seek the least $h$ such that $D_h\bp X^{[n]}$ gives $Y^{[t]}$
with an arbitrary nonzero auxiliary state returned exactly.

By the block formula and descent in Section~\ref{tri26:sec}
we can test any common positive power divisible by twice both
group exponents, and replace the two states there by neutral
representatives. Indeed a comparison of powers descends by the
direct-sum construction of Section~\ref{tri26:sec}, also valid
with a returned factor on both powers. Neutral comparisons with
exact return are equivalent to ordinary ones. Forget degrees on
the auxiliary state in one direction, since the neutral main
factors incur no signs, and give it degree zero in the other.

\subsection{The lower endpoint of matrix multiplication}
We include the subrank argument to make the field independence
explicit. For any ordinary spectral point $f$, monotonicity and
multiplicativity on the $M_s$ give $f(M_s)=s^{w_f}$ by comparison
with powers of two. The largest exponent is $\omega_K$ by
\cite[Theorem~3.8]{Strassen}. The smallest is two, attained
by a flattening. For the lower bound write the support of $M_s$
as triples of labels $(i,j),(j,k),(k,i)$ for $0\le i,j,k<s$.
Choose a set $A\subset[1,\lfloor s/4\rfloor]$ with no nonconstant
three-term arithmetic progression and cardinality $s^{1-o(1)}$.
For completeness take $r=\lfloor\sqrt{\log s}\rfloor$ digits
in base $2u$ with $u=\lfloor(s/4)^{1/r}/2\rfloor$. Use digits
from $0$ to $u-1$, choose the largest set of equal squared
Euclidean norm, and translate by one. Its size is at least
$u^r/(1+ru^2)$, addition has no carry before translation, and
strict convexity excludes nonconstant progressions. This is
Behrend's construction \cite{cost26:behrend}.

Keep the labels satisfying $j-i\in A$, $k-j\in A$ and
$k-i\in2A$, respectively, where $2A=\{2a:a\in A\}$.
The two steps must agree. Any one surviving label determines
the other two, and there are at least $\lfloor s/2\rfloor|A|$
triples. This is a diagonal restriction. Applying $f$ and
letting $s$ grow gives $w_f\ge2$.

\subsection{Passing from a strict rate to an exact comparison}
We now keep the copy counts fixed. The common power used in the
proof is absorbed into the auxiliary state.
\begin{proof}[Proof of Theorem~\ref{cost26:main}]
At a common power $m$ as above the two neutral representatives
before adjoining $D_{h^m}$ are
\[
 U=D_{(P/d)^{nm}}\bp M_{d^{nm/2}},\qquad
 V=D_{(Q/e)^{tm}}\bp M_{e^{tm/2}} .
\]
For each ordinary spectral point the values on the diagonal and
matrix multiplication factors give
\[
 \frac{f(V)}{f(U)}
  =\left(\frac{Q^t}{P^n}\right)^m
    \left(\frac{e^t}{d^n}\right)^{m(w_f/2-1)} .
\]
The maximum is $B^m$. Indeed the logarithm is affine in $w_f$,
whose two endpoints $2$ and $\omega_K$ are attained as above.
Each nonzero ordinary tensor restricts to a scalar unit by extracting
one nonzero coefficient and rescaling. Hence the returned tensor
has positive value. Cancelling that value in the spectral inequality
for $D_{h^m}\bp U$ and $V$ yields $h^m\ge B^m$.

For any integer $h>B$ take $l$ with $2B^{ml}<h^{ml}$.
Apply ordinary Strassen duality \cite[Theorem~3.8]{Strassen}
to $D_2\bp V^{\bp l}$ and $D_{h^{ml}}\bp U^{\bp l}$.
At a sufficiently large further power $k$ the subexponential
diagonal on the source has size $r_k\le 2^k$. Restrict the
output diagonal to $D_{r_k}$. This returns the extra source
diagonal exactly. The block construction now descends the
resulting comparison to the original copy counts.

If $e^t=d^n$ the matrix factors coincide, so the diagonal
comparison alone suffices at $\lceil B\rceil$. If $e^t<d^n$ and
$B$ is an integer, $h=B$ gives equal local ranks. The two centre
dimensions would then have to agree after cancelling the auxiliary
centre invariant as in Section~\ref{tri26:sec}. They are
$(h(P/d)^n)^m$ and $(Q/e)^{tm}$, which are distinct.
\end{proof}

The smallest nontrivial grading already displays the distinction between the radical index and the local ranks.

\begin{cor}[Parity at every length]\label{cost26:parity}
Suppose $\operatorname{char}K\ne2$. Give $G=\Z/2$ the sign
symmetry and write $T$ for its untwisted group tensor. With
$\omega_K=9/4$ as in \cite{tri26:open}, conversion from
$D_{2^n}$ to $T^{[n]}$ has extra diagonal cost
$\lceil2^{n/8}\rceil$ if $8\nmid n$, and either $2^{n/8}$ or
$2^{n/8}+1$ otherwise. In the reverse direction the extra cost
is exactly two, independently of the exponent input. For the
ordinary flip both costs are one.
\end{cor}
\begin{proof}
Use $P=Q=2$, with indices $1,2$ in the forward direction and
the reversed indices in the other. Under ordinary interchange
both indices are one.

The forward activation needs all four parity tuples in the
auxiliary support. Indeed the support of the target power
is the full group of even-sum parity triples. Adding this
group to any nonempty auxiliary support gives the whole group,
whereas the neutral source preserves the support. Local maps
cannot enlarge it. Thus the cost is unattainable with fewer
tuples, even with unlimited neutral diagonal size. Over this
grading every auxiliary has at most four tuples.
\end{proof}

In particular no positive number of copies gives the
forward conversion without an auxiliary, at any neutral cost.
This distinction uses the grading in an essential way.
The boundary for increasing index and integral $B$ remains open.
\section{Minimum degree support for exact return at finite neutral cost}
\label{r30fi:sec}

A neutral diagonal can pay for arbitrarily many terms but
cannot move a degree. We compute exactly which degree
constraints remain when the size of that diagonal is free.
The calculation uses arbitrary abelian gradings, any crossing
as in Theorem~\ref{A}, and graded vector spaces over any
field. Let $X,Y$ be nonzero states with supports $A,B\subset L$.
For a set $A$, write $mA$ for its $m$-fold sumset, and
$D_h$ for the neutral $k$-site diagonal of size $h$.
Consider
\begin{equation}\label{r30fi:comparison}
        Y\bp C\ord D_h\bp X\bp C,\qquad C\ne0,\quad h\ge1 .
\end{equation}
We minimize $|\supp C|$ allowing any finite $h$.

\begin{thm}[Exact support criterion]\label{r30fi:support}
A finite nonempty $S\subset L$ occurs as $\supp C$ in
\eqref{r30fi:comparison} if and only if
\[
                         B+S\subseteq A+S.
\]
When this holds one may take $C=\bigoplus_{s\in S}E_s$ and
$h=|S|\sum_{b\in B}\operatorname{R}(Y_b)$, using ordinary
tensor rank. A finite cost exists precisely when every
$\bar b$ lies in $\conv(\bar A)$ in
$\langle A\cup B\rangle_\Z\otimes_\Z\R$.
Equivalently, all numbers
\[
               m_b=\min\{m\ge1:mb\in mA\}
\]
are finite, with empty minimum infinite. The minimum support
size $s_*$ then satisfies
\[
                \max_b m_b\le s_*\le\prod_b m_b .
\]
In particular $s_*=m_b$ for a one-block target.
\end{thm}
\begin{proof}
A product has the sumset of the two supports since each pair
of input blocks occupies its own subspaces and all crossing
scalars are nonzero. Restriction can only shrink support.
Conversely expand each $Y_b$ in a minimum sum of simple tensors.
For every term and every $s\in S$ choose $a\in A$, $s'\in S$
with $a+s'=b+s$. Dedicate a separate diagonal label to this
choice. Project its source to $X_a$ and the $s'$ summand, take
a nonzero coefficient, then send that coordinate to the
desired simple tensor and the $s$ summand. The combined local
degrees agree at every site. A scalar at one site corrects
the coefficient and all shuffle factors. Summing the maps
on the disjoint labels gives the exact output.

For fixed $b$ choose for every $s\in S$ one successor
$s'=s+b-a\in S$, $a\in A$. A directed cycle has length
$m\le |S|$, and summing along it gives $mb\in mA$. Conversely
write $m_b b=\sum_{i=1}^{m_b}a_i$. The partial sums of
$b-a_i$ starting at zero, omitting the final return, form
a set $S_b$ with $b+S_b\subseteq A+S_b$. Taking the sumset
of all $S_b$ works simultaneously, since for each $b$ one
can advance its own summand. This proves both bounds.
Finally a convex combination solving the degree equation
can be chosen rational by linear elimination on a minimal
affinely independent supporting subset. Clear denominators
and multiply by the order of any residual torsion element.
This gives the required sumset membership. The converse
follows by division in the real space.
\end{proof}

A single source degree forces differences of target degrees to act on the support of the returned state.

\begin{cor}[A homogeneous source at every length]\label{r30fi:power}
Suppose $A=\{a\}$ and choose $b_0\in B$. For conversion of
$n$ copies of $X$ into $n$ copies of $Y$ let
\[
  D=\langle b-b_0:b\in B\rangle,\qquad
  J_n=D+\Z n(b_0-a).
\]
Finite neutral cost is possible exactly when $J_n$ is finite,
and then the minimum support is $|J_n|$. Every minimizing
support is one coset of $J_n$. If $D$ is finite and $b_0-a$
has order $e$ modulo $D$, this minimum is
$|D|e/\gcd(e,n)$.
\end{cor}
\begin{proof}
Translation of a finite set into itself is a permutation.
Thus a support must be invariant under the group generated
by $nB-na$. This is $J_n$, by using the word consisting only
of $b_0$ and changing one letter at a time. Nonempty finite
unions of cosets give exactly the possibilities. The order
formula follows in the quotient.
\end{proof}

For example on three sites take $a=0$ and
$B=\{(x,y,-x-y):x,y\in G\}$ for any finite subgroup $G$.
The minimum is $|G|^2$ at every length irrespective of the
nonzero coefficient blocks. This extends the support conclusion
of Corollary~\ref{cost26:parity} without an exponent hypothesis.
For $B=\{(1,-1)\}$ in the integer grading the cost from the
unit is infinite even though both underlying ordinary tensors
can be unit states. These comparisons isolate the effect of
preserving local degrees. The optimizing diagonal size at a
fixed auxiliary support is a separate question.

\subsection{One auxiliary support for a semigroup of conversion requests}
The auxiliary support can be chosen before the numbers of
copies are specified. The cost in neutral diagonals is allowed
to depend on that choice of numbers. This distinction is
essential for the uniform assertion.

\begin{thm}[Uniform return and the minimum-support function]
\label{unif30}
Fix finite lists of nonzero graded vector-space states of one
arity, with respective source and target supports $A_i,B_j$.
For nonnegative integral multiplicities $r_i,t_j$ put
$A(r)=\sum_i r_i A_i$, $B(t)=\sum_j t_j B_j$, using $\{0\}$
for a zero sum. Then the following hold.
\begin{enumerate}
\item The feasible requests with finite neutral overhead and
exact auxiliary return are the integral points of a rational
polyhedral cone. One fixed finite auxiliary state suffices for
all of them.
\item On this semigroup the least possible support cardinality
takes finitely many values. Each level set is semilinear.
Along any integral affine ray of nonnegative requests the minimum,
with value infinity in case of infeasibility, is eventually
periodic.
\end{enumerate}
These assertions are effective given coordinates in a finitely
generated abelian group containing the listed supports.
\end{thm}
\begin{proof}
Work first in the group generated by the finitely many supports,
and pass to its real vector space. By Theorem~\ref{r30fi:support}
feasibility is containment of the target polytope in the source
polytope. Taking maxima of linear forms gives the inequalities
\[
 \sum_j t_j h_{B_j}(v)\le\sum_i r_i h_{A_i}(v),
 \qquad h_D(v)=\max_{d\in D}v(d).
\]
Refine the finitely many normal fans simultaneously, subdividing
also by coordinate orthants. On each cone the displayed functions
are linear, so testing the finite list of rational generating
rays suffices. This works for vanishing multiplicities and
lower-dimensional supports.

The request cone has a finite set of integral monoid generators.
Indeed triangulate it into rational simplicial cones, scale the
rays to integer vectors, and subtract the integer parts of the
coefficients along the rays. The remaining integral vectors lie
in finitely many bounded parallelepipeds. For each generator $g$
choose a feasible support $S_g$ by Theorem~\ref{r30fi:support}.
The Minkowski sum $S$ of these supports works for each generator
by adding all remaining sets on the two sides. If it works for
two requests, substitute the first inclusion and then the second
in $B(t)+B(t')+S$. It works for their sum with the very same $S$.
In particular the auxiliary $\bigoplus_{s\in S} E_s$ is fixed.
If there are no nonzero generators, take $S=\{0\}$.

For minimality, even if a support in a larger group is allowed,
one may retain a single occupied coset of the generated subgroup
and translate it back. Successors in the support criterion must
stay in that coset. For a fixed positive integer $q$ introduce
$q$ possible support points $s_l$, allowing repetitions. Write
$A_i=\{a_{iu}\}$ and $B_j=\{b_{jv}\}$. Require, for each $l$
and every nonnegative integer array $m$ of row sums $t_j$, that
there exist $l'$ and a nonnegative integer array $n$ of row
sums $r_i$ such that
\[
               s_l+\sum_{j,v}m_{jv}b_{jv}
               =s_{l'}+\sum_{i,u}n_{iu}a_{iu}.
\]
This is a Presburger formula, with torsion coordinates given
by fixed congruences and signed variables represented as
differences. It tests minimum at most $q$ exactly. Take
successive differences for $q\le |S|$ and use the equivalence
with semilinear sets \cite{GS30}. On a ray, substitution gives
a one-variable Presburger formula. Each linear set in one
variable is finite or eventually a residue class modulo the
greatest common divisor of its nonzero periods, proving the
assertion.
\end{proof}

For example, a homogeneous source and target differing by a
degree of order $e$ require $e/\gcd(e,n)$ degrees at equal
length $n$. Thus even when a common auxiliary exists, the
minimum need not stabilize. The finite range in the
argument refer to the number of possible values. A given value
may occur at infinitely many lengths.

\section{A bounded test for a specified crossing scalar}\label{probe31sec}
Section~\ref{catg25:sec} separates two known rules. Here we
test a proposed value without knowing the actual rule, its
radical, or the orders of the degrees. We then ask what survives
if changes of tensor coordinates are permitted.

\subsection{The comparison and the observed data}
Fix $g,h\in\Gamma$ and $t\in K^\times$. At sites 1 and 3 repeat
a row label with degrees $ig,-ig$. At sites 2 and 4 repeat a
column label $j=0,1,2$ with degrees $jh,-jh$. Only words with
matching labels on each indicated pair have nonzero coefficient.
Distinct labels give separate copies of the unit even when the
degrees agree. Retain the repetitions in the following lists:
\[
 \begin{array}{c|c|c}
 &\text{row indices in order}&\text{coefficient in physical order}\\ \hline
 X_t &0,0,2,2&t^{ij}\\
 Y_t &0,1,2&t^{ij}.
 \end{array}
\]
Write $a_b(g,h;t)$ for the least positive $a$ such that some
nonzero four-site auxiliary $C$ gives
$Y_t\bp_b C\ord D_a\bp_b X_t\bp_b C$, using the neutral diagonal
$D_a$. Set the cost to infinity if no such $a$ exists.

\begin{thm}[Testing a scalar]\label{probe31}
For graded vector spaces over any field and every abelian group,
\[
 a_b(g,h;t)=
 \begin{cases}1&t=b(h,g),\\2&t\ne b(h,g).\end{cases}
\]
The first case is equivalent to $F(Y_t)\le F(X_t)$ at every
graded spectral point $F$. The cost formula holds also over
any rigid base category with finite-dimensional morphism spaces
satisfying the assumptions of Theorem~\ref{A}.
\end{thm}
\begin{proof}
Grouping the sites as $13|24$ multiplies the coefficient by
$b(jh,-ig)=b(h,g)^{-ij}$. Put $v=t/b(h,g)$, so the grouped
coefficients are $v^{ij}$. When $v=1$, take an auxiliary repeated
label $z=0,1$ on sites 1 and 3 with degrees $zg,-zg$, unit
coefficients and trivial sites 2 and 4. The following table
gives a distinct input for each required output row label.
Superscripts distinguish the two copies of each endpoint.
\[
\begin{array}{c|cccccc}
(i,z)&(0,0)&(0,1)&(1,0)&(1,1)&(2,0)&(2,1)\\ \hline
\text{input}&(0^1,0)&(0^1,1)&(0^2,1)&(2^2,0)&(2^1,0)&(2^1,1)
\end{array}
\]
It preserves $i+z$ over the integers. Use this map at both row
sites, killing unused inputs, and keep the column labels. Within
the grouped row side, interleaving contributes $b(-ig,zg)$
on a row $(i,z)$. At the first site multiply by the output factor
divided by the input factor. Each whole side has total degree
zero. Naturality of the regrouping gives the required restriction
in physical order.

For every $v$ two diagonal labels suffice. Now repeat $z$ also
at the column sites in degree zero. The auxiliary has coefficient
one on each of its two words. On the first diagonal label retain
only the two endpoint rows $i=0,2$ of the output, leaving $z$
unchanged. On the second label retain just $i=1$, which flips the
bit at both row sites. Use the same factor correction as before.
The column sites know the input bit $z'$ and the diagonal label.
On the second label they flip that bit as well. The input row
index there is $2(1-z')$, so multiply at site 2 by
$v^{(1-2(1-z'))j}$ to obtain $v^j$. For the first label keep
the coefficient unchanged. Each desired word occurs once.

If $v\ne1$, the target matrix is Vandermonde with nodes $1,v,v^2$.
The source has the two endpoint rows, each twice. For $v^2\ne1$
the ranks are three and two respectively. For $v^2=1$ they
are two and one. The second case cannot occur in characteristic
two. Cut rank is multiplicative, monotone and positive on nonzero
states in graded vector spaces, so an arbitrary returned state
cannot compensate for the increase. This rank is a spectral point
by Theorem~\ref{C}. Conversely every spectral point is positive on
the first auxiliary by projection to its zero word.

For the categorical lower bound, group the auxiliary into objects
$U,V$ and use rigidity to express it as a nonzero map $f:U^\vee\to V$.
Forget degrees after forming the grouped map. The products with a
probe give matrices of copies of $f$ with scalar matrix the grouped
array. Indeed one groups each factor, then interleaves the two
sides, moving the column object of the probe across $U$. On every
used column its total degree is zero and its summand is the unit.
Unused rows and columns give zero blocks. Invertible scalar row
and column operations thus give a direct sum of as many copies of
$f$ as the scalar rank, and zero blocks. Applying
$\ch_{\cC}(U^\vee,-)$ gives a finite linear rank equal to that
number times the rank of $\ch_{\cC}(U^\vee,f)$, positive by
evaluation at the identity. A local restriction factors the grouped
map by pre- and postcomposition and cannot increase this rank.
\end{proof}

The equality case uses two auxiliary degrees. Their necessity can be decided at one site.

\begin{cor}[Minimum support at cost one]\label{probe31small}
For $t=b(h,g)$ in graded vector spaces the minimum auxiliary
degree support is two if $g\ne0$ and one otherwise.
\end{cor}
\begin{proof}
With a single auxiliary degree tuple, projection to site 1
requires $\{0,g,2g\}\subseteq\{0,2g\}$ after cancelling a common
translate. This forces $g=0$. Then three labels may be selected
directly. Otherwise the first construction attains two.
\end{proof}

\subsection{Reconstruction and the choice of coordinates}
Retain the scalar alphabet with zero and one, the degree alphabet
with its neutral element, the admissibility of homogeneous words
and the directed comparisons with exact return. Relabellings act
separately on both alphabets, entry by entry, preserving the
marked elements and the order of sites.

\begin{thm}[Reconstruction from labelled arrays]\label{alphabet31}
For graded vector spaces two bijections of alphabets preserve
admissibility and all comparisons in both directions precisely
when they are a field isomorphism $\sigma$ and a group isomorphism
$\tau$ with $b'(\tau h,\tau g)=\sigma(b(h,g))$. For necessity
it suffices to test four sites of dimension at most four on the
compared arrays. The same holds for spectral dominance.
\end{thm}
\begin{proof}
The admissible words $(x,y,0,0)$ recover negatives, and
$(x,y,-z,0)$ recover addition. On neutral matrices with two unit
sites, comparison to the identity of size $r$ tests rank at most
$r$. Sufficiency follows by matrix factorization and necessity
from singleton cut rank even with arbitrary return. Rank at most
one and rank at most two, respectively, on
\[
 \begin{pmatrix}1&x\\y&z\end{pmatrix},
 \qquad
 \begin{pmatrix}1&0&x\\0&1&y\\1&1&z\end{pmatrix}
\]
test $z=xy$ and $z=x+y$. Apply Theorem~\ref{probe31} with
$t=b(h,g)$. Its arrays now transform entry by entry to their
primed counterparts. Conversely the two isomorphisms transport
all local matrices, shuffles and auxiliaries. The resulting
ordered semiring isomorphism transports spectral points as well.
\end{proof}

The size bound concerns the compared arrays. Identifying a
completely unknown value over an infinite field can require
infinitely many binary questions. There is also a distinction
when the tensor coordinates themselves are allowed to vary.

\begin{prop}[Coherent coordinate changes]\label{gauge31}
With field and degrees fixed, the identity functor between the
graded vector-space models admits a symmetric monoidal structure
with scalar tensor constraints on degree pairs exactly when
$b(x,x)=c(x,x)$ for all $x$.
\end{prop}
\begin{proof}
This is the strict-associator case of the classification by
quadratic forms of Eilenberg--Mac Lane and Joyal--Street, as
discussed in \cite{braun31}. A normalized constraint $J$ satisfies
\[
 J(x,y)J(x+y,z)=J(y,z)J(x,y+z),\qquad
 J(x,y)b(x,y)=c(x,y)J(y,x).
\]
The diagonal condition follows. Conversely set $\beta=c/b$,
an alternating bicharacter. Choose a free abelian group $F$
mapping onto $\Gamma$ with kernel $R$. On an ordered basis take
an upper triangular bicharacter $\alpha$ whose commutator is
the pullback of $\beta$, with diagonal and lower entries one.
Give $K^\times\times F$ the multiplication
$(u,x)(v,y)=(uv\alpha(x,y),x+y)$. The inverse image of $R$
is central by the commutator formula. The subgroup $R$ of a
free abelian group is free. Lifting its basis gives a homomorphic
section on $R$. Factoring out its image leaves $K^\times$
unchanged and gives a central extension of $\Gamma$ with
commutator $\beta$. A set section $s$ taking zero to the identity
gives $J(x,y)=s(x)s(y)s(x+y)^{-1}$. Associativity and the
commutator identity give the two equations.
\end{proof}

On $\Z^2$ over $\Q$ the ordinary crossing and
$c((i,j),(m,n))=2^{in-jm}$ have the same diagonal. They give
equivalent symmetric monoidal models by Proposition~\ref{gauge31},
yet $h=(1,0)$, $g=(0,1)$ and $t=1$ distinguish their fixed arrays.
An abstract ordered semiring alone need not remember the entries
of a chosen crossing law.

\section{Reconstruction from the abstract ordered semiring}\label{abs32sec}
The arrays of Section~\ref{probe31sec} retained a choice of coordinates.
Now even the sets of degrees and scalars are absent from the input.
We use the restriction order itself, including its direction, and
the two binary operations. We need neither chosen representatives of
tensor classes nor designated maps between different arities.

Throughout this section put
$\mathcal S=\Sp_k(\mathsf{Gr}^{b}_{\Gamma}\V)$, with $k\ge4$ and
$\Gamma\ne0$. Use primed symbols for a second model of arity
$k'\ge2$ over $K'$ with grading group $\Gamma'$ and crossing
$b'$. An isomorphism of ordered semirings is required to preserve
and reflect the order. The input here is the order of exact local
restriction, without a specified identification of entries or sites.
Write $q_b(g)=b(g,g)$. Symmetry gives $q_b(g)^2=1$ and
$q_b(g+h)=q_b(g)q_b(h)$. Thus a test for $q_b(g)=1$ determines this
diagonal once the field is known.

\begin{thm}[Intrinsic reconstruction]\label{abs32}
Let $k\ge4$ and suppose that the grading group is nonzero.
An ordered semiring isomorphism between the two models recovers the
number of sites, the grading group up to isomorphism, its subgroup $\ker q_b$, and the
cardinality of the field. For $k=k'$ the following are equivalent.
\begin{enumerate}
\item The ordered semirings are isomorphic.
\item There are isomorphisms of fields $\sigma:K\to K'$ and of groups
$\tau:\Gamma\to\Gamma'$ with
$q_{b'}(\tau g)=\sigma(q_b(g))$ for all $g$.
\item The additive symmetric monoidal categories of graded vector
spaces are equivalent.
\end{enumerate}
In (iii) the equivalence is allowed to transport scalars. This is a
classification of the models. It makes no claim that every given
isomorphism of semirings is induced by such a functor.
\end{thm}

For the comparison with (iii), the order remembers the existence of
local morphisms, not the morphisms themselves. An additive symmetric
monoidal equivalence preserves the tensor unit, finite biproducts and
the map that regroups a product of states. Its quasi-inverse shows
that it reflects restriction as well.

We prove the assertion in stages. First the order supplies a metric
on the units. Next a compatibility test detects the diagonal of the
crossing. Finally the order on states below small sums of units
contains the incidence of points on a projective line.

\subsection{The group and its sites}
A class is a unit if it has a multiplicative inverse. The ordinary
ranks of the single-site flattenings are multiplicative for the graded
product. Indeed one can move the chosen site to the front by symmetry.
This move preserves the single-site rank, since its scalar depends
only on the complementary degrees, which determine the chosen
degree. Interleaving the two factors in this cut then moves the chosen leg of
the second factor across the complementary legs of the first. Its
scalar depends only on the two chosen degrees, since the total degree
of a word is zero. It is absorbed in a diagonal change of basis on
the chosen side. All other shuffles are within a side. Each rank of
a unit must therefore be one. A nonzero tensor with these ranks is
simple, by taking the one-dimensional images at the sites. Each image
is graded, by decomposing the complementary inputs into degrees.
The units are exactly the $E_a$ with $a\in L$, with inverse $E_{-a}$.
We identify their group with $L$ and write its law additively.
Direct sums in $\mathcal S$ will be denoted by $\oplus$.

We record why changes of representatives do not affect the local
configurations used below. For a state $T$ take at site $i$ the
image $U_i(T)$ of the flattening from the dual of the tensor product
of the other sites. This is a graded subspace. In homogeneous bases
adapted to all these images, a coefficient outside any $U_i(T)$
vanishes by contraction, so $T$ belongs to $\bigotimes_i U_i(T)$.
The inclusions and any graded projections give mutual restrictions
between the original and reduced states. If local maps $f_i$ take
$T$ to $T'$, contracting the other factors after pullback gives
$U_i(T')\subseteq f_i(U_i(T))$. For mutual restriction the dimensions
are equal in both directions. Each restricted $f_i$ is therefore an
isomorphism of the reduced spaces. This justifies using local linear
isomorphisms to distinguish the classes that follow.

For an element $x$ its support is recovered as
$\{a:E_a\ord x\}$. A nonzero coefficient in a block can be selected
by coordinate functionals, and local degree-preserving maps cannot
create a missing block. For a finite subset $W$ of the units put
\[
 D(W)=\bigoplus_{a\in W} E_a,\qquad
 \mathcal P(W)=\{x:\supp x=W,\ x\ord D(W)\}.
\]
These are precisely the states having one nonzero simple tensor
at each word of $W$. Indeed each summand can be mapped independently
to any chosen simple tensor of that word.

For $x\in\mathcal P(W)$ and $V\subset W$ the class $x|_V$ retaining
only the terms indexed by $V$ has an intrinsic description. It is
the least $y\in\mathcal P(V)$ with
\[
                        x\ord y\oplus D(W\setminus V).
\]
The direct sum can produce $x$ by the original local inclusions and
the independent choices at the remaining words. Conversely, the
maps on the $y$ summand alone must produce exactly the retained
terms. This proves both that the least element exists and that its
class is independent of a representative. This argument is important because deleting terms in a
coordinate expression need not itself be a local restriction.

\begin{lem}[Distances on units]\label{units32}
For two different units $a,c$, the poset $\mathcal P(\{a,c\})$
is Boolean of rank $\#\{i:a_i=c_i\}$. An isomorphism of
the ordered semirings induces on $L$ a permutation of the sites
followed by one and the same group isomorphism in each coordinate.
\end{lem}
\begin{proof}
At each common degree mark whether the two local lines are
independent. Any marked subset occurs. A restriction retaining both
words can lose independence at any subset of marked sites, while
proportional lines must remain proportional. This is the complete
order since two independent vectors can be mapped arbitrarily,
and at any site with distinct degrees we can rescale the two terms
independently. Two distinct balanced words cannot differ at a single
coordinate. The maximum Boolean rank is $k-2$, attained by changing
two coordinates by opposite nonzero elements. This recovers $k$
itself, since a zero grading group would have only one unit.
Subtracting the Boolean rank from $k$ recovers the
Hamming distance. In particular the weight of $a$ is its distance
from the identity.

For $g\in\Gamma$ write $d_{ij}(g)$ for the tuple with entries
$g,-g$ in distinct positions $i,j$ and zero elsewhere. The weight-two
elements have precisely this form for $g\ne0$. Two weight-two
elements have disjoint pairs of positions exactly when their sum
has weight four. The set of disjoint partners of a weight-two
element determines its underlying pair, since the union of their
positions is the complement of the pair. This works also when
$k=4$. Thus we recover the pairs and their incidence.

For clarity we give the short complete-graph argument related to
Whitney's line-graph reconstruction \cite{whit32}. Any intersecting
family of distinct pairs lies in a star or in a triangle. Indeed
after choosing $ij,ik$, a pair missing $i$ can only be $jk$, and
then all pairs lie in this triangle. The triangles are distinguished
among the maximal families by the existence of nonzero elements
on their three edges summing to zero. Take
$d_{ij}(g),d_{jr}(g),d_{ri}(g)$ on a triangle. In a star a leaf
prevents cancellation. The remaining maximal families are exactly
the stars, hence give the sites, including in the four-site case.

After permuting sites the isomorphism on each edge group takes
$d_{ij}(g)$ to $d_{ij}(\tau_{ij}g)$ for an isomorphism $\tau_{ij}$.
The identity $d_{ij}(g)+d_{jr}(g)=d_{ir}(g)$ gives equality
of all three maps by reading coordinates $i$ and $r$.
Reversing an edge changes both signs and preserves the map.
All edge maps agree, and the edges to a fixed site generate $L$.
\end{proof}

\subsection{A compatibility test for the crossing}
The group calculation alone does not specify the diagonal
character. The next test concerns a chosen $g$ in the recovered
group, so its conclusion is invariant under transporting that
choice by the group isomorphism in Lemma~\ref{units32}.
A product of two two-word states with disjoint active pairs makes
a rectangle. The three pairings of four positions impose compatible
rectangles only for a specified value of the diagonal.

For a nonzero weight-two tuple $a$ let $M(a)$ be the minimum
of $\mathcal P(\{0,a\})$. It has the same local line at every
unchanged site. Choose four sites and name them $1,2,3,4$.
One may use this order for the calculation because the categorical
permutation of the sites intertwines both products by symmetric
coherence and permutes the degree tuples. Write $e_i(g)$ for the
tuple supported at $i$ with entry $g$. Fix $g\ne0$, set
$c=-2e_4(g)$ and take the six distinct units
\[
 a_{ij}=c+e_i(g)+e_j(g)\quad(1\le i<j\le4),\qquad
 W=\{a_{ij}:i<j\}.
\]
Use $a_{ji}=a_{ij}$. For each partition $ij|rs$ into two pairs
let $V_{ij|rs}=\{a_{ir},a_{is},a_{jr},a_{js}\}$. Put
\[
 P_{ij|rs}= E_{a_{ir}}\bp M(d_{ji}(g))\bp M(d_{sr}(g)).
\]
Use the partitions $12|34,13|24,14|23$ with the displayed ordering.

\begin{lem}[Three rectangles]\label{rect32}
One has $q_b(g)=1$ if and only if there is $x\in\mathcal P(W)$
satisfying, for all three partitions,
\[
                  x\ord P_{ij|rs}\oplus D(W\setminus V_{ij|rs}).
\]
\end{lem}
\begin{proof}
For each rectangle the four corresponding terms of $x$ must come
from the product. At any site they therefore share one line per
degree. Any two of the six words occur together in a rectangle,
since each word is omitted from just one rectangle. Thus the same
line condition holds on the entire support. Fix vectors on these
lines and write $u_{ij}\in K^\times$ for the six coefficients.

In a rectangle the ratio $u_{ir}u_{js}/(u_{is}u_{jr})$ is unchanged
by local rescalings. Conversely equality of the ratio suffices to
pass from one nonzero coefficient table to another on these lines.
Rescale the two rows at one site of the first pair and the two
columns at one site of the second. Three entries can be matched
freely, after which the fourth is forced. The two omitted terms
are supplied independently by their own summands.

For degree tuples $a,d$ the interleaving contributes
$\prod_{p>q} b(a_p,d_q)$. Translation by a unit contributes only
row and column factors, by multiplicativity of $b$. The mixed
ratio is therefore the interleaving factor on
$d_{ji}(g),d_{sr}(g)$. For $12|34$ there is no interchange between
their nonzero positions. For $13|24$ only positions 3 and 2
contribute, giving $b(g,-g)=q_b(g)$. For $14|23$ the two
contributions cancel. In this order the three required equations
are
\[
 \frac{u_{13}u_{24}}{u_{14}u_{23}}=1,\qquad
 \frac{u_{12}u_{34}}{u_{14}u_{23}}=q_b(g),\qquad
 \frac{u_{12}u_{34}}{u_{13}u_{24}}=1.
\]
The middle left side is the product of the other two. Conversely
when the diagonal is one the coefficient table with all entries
one on the six words satisfies the three tests.
\end{proof}

\subsection{Recovering the projective line from small supports}
It remains to recover the field without scalar labels. The classical
role of cross-ratios in projective coordinatization is discussed
by Kock \cite{kock32} and Halevi and Kaplan \cite{hk32}.
Here the data at the outset contain neither points nor cross-ratios.
We first construct the required configuration spaces using the
order below sums of units.

For $x\in\mathcal P(W)$ impose the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every two-element subset $V$, the point $x|_V$ has
Boolean rank one in $\mathcal P(V)$.
\item For every three-element subset $U$, there is
$y\in\mathcal P(U)$ strictly above $x|_U$ with the same
two-word restrictions on all pairs in $U$.
\end{enumerate}
Write $\mathcal A(W)$ for this set of states. The rank in (i)
counts the common sites at which the lines differ. In (ii) we
keep the actual elements of the pair posets fixed, including
which sites contribute in concrete coordinates.

\begin{lem}[A single varying projective line]\label{points32}
For $|W|\ge3$, the elements of $\mathcal A(W)$ are precisely those
with one common site and degree on which the words give pairwise
distinct lines spanning a plane, while at each other site there
is just one line per occurring degree. Here the plane has vector
dimension two. When $|W|=4$ and at one site a degree
occurs only once, a fixed realizable pattern of two-word
restrictions gives exactly the ordered quadruples of distinct
points of the projective line up to projectivity.
\end{lem}
\begin{proof}
Here the Boolean rank of an element is the length of a maximal chain
from the minimum to that element. In particular it counts independent
line pairs by Lemma~\ref{units32}. First consider a triple of distinct
words. Its three coefficients
can be adjusted independently by local scalings. If some coordinate
takes three distinct values this is immediate. Otherwise every
nonconstant coordinate isolates one word. At least two different
words must be isolated this way, since otherwise the other two
would coincide. Use a common scaling and two individual ones.

With pair data fixed, each degree occurring at a given site on at most two
words has a unique local configuration up to linear isomorphism
of its span and rescaling of the vectors. The same holds for three
occurrences with at most two distinct lines. For three distinct
lines there are precisely two possibilities. They span a plane
or a three-dimensional space. The first is a strict restriction
of the second since three independent vectors can be sent to
the three chosen representatives, and dimension cannot increase.
The uniqueness of the planar configuration follows by using the
first two vectors as basis and scaling so that the third is their
sum. Coefficient freedom makes these local descriptions simultaneous.
Thus (ii) requires three distinct lines in a common vector plane
of one degree at one site. By (i) this site is the unique varying one for
each of the three pairs.

Triples sharing a pair must now use the same site. The triples
are connected under replacement of one word, so the site and
degree are common to the whole set. Any two of its distinct lines
span the plane that contains all the others. The converse follows
from the same three-word description. On four words with one
degree unique at some site, first adjust the other three coefficients
as above and finally adjust the private one. Hence only the
projective configuration remains. Any restriction between such
configurations preserving distinctness is invertible on the plane.
\end{proof}

We can now use four-word restrictions of one five-word state to compare two projective coordinates. Their ratios will recover both field operations.

\begin{prop}[Five words determine the field]\label{five32}
Suppose $k\ge4$ and five different words have a common coordinate value
at some site, and one distinguished word has a degree that occurs only once at another site.
Then the ordered semiring determines the isomorphism type of $K$.
\end{prop}
\begin{proof}
Lemma~\ref{units32} ensures that these coordinate conditions hold
for the transported words as well. Denote the distinguished word by $*$ and the remaining labels
by $1,2,3,4$. These are units selected inside the semiring.
Consider the quadruples containing $*$. Their configuration sets
are empty exactly for the two-element field, by Lemma~\ref{points32}.
Otherwise the size of the fiber over any realizable pair pattern
on one quadruple is $|K\setminus\{0,1\}|$. In particular the
three-element field is also detected. We may suppose $|K|\ge4$.

Take one five-word configuration with five distinct lines at a
common site, which exists since $|\mathbb P^1(K)|\ge5$. Fix its
pair data, and in the second semiring fix the transported pair
data. By Lemma~\ref{points32} there is again a common varying
site. For each ordered quadruple $(*,i,j,r)$ the corresponding
fibers are identified with $K\setminus\{0,1\}$ and
$K'\setminus\{0,1\}$ by normalizing the first three points to
$\infty,0,1$ and reading the fourth. This normalization is unique
because a projectivity fixing three distinct points is the identity.
The isomorphism gives a bijection $\phi_{ijr}$ between these
parameter sets. No assertion that the five coefficients themselves
can be normalized simultaneously is required.

For distinct $t,u$ in the parameter set, assign the five points
$\infty,0,1,t,u$ to $(*,i,j,r,s)$. Choose arbitrary nonzero
coefficients. The two retained quadruples of the transported
state give $\phi_{ijr}(t)\ne\phi_{ijs}(u)$. Surjectivity of
$\phi_{ijs}$ forces $\phi_{ijr}(t)=\phi_{ijs}(t)$ for every
$t$. Thus the map is unchanged on replacing the last label.
Permuting $i,j,r$ conjugates both maps by the same rational
change of parameter in their respective fields. Specifically
interchanging $i,j$ gives $t\mapsto1-t$ and interchanging $j,r$
gives $t\mapsto1/t$. Hence replacement at any position preserves
the map. Ordered triples drawn from four labels are connected by
these replacements, since a spare label permits swapping two
occupied positions in three moves. There is one common bijection
$\phi$, commuting with both displayed changes of parameter.

On the ordered quadruple $(*,i,r,s)$ belonging to the five points
above the parameter is $u/t$. We obtain
$\phi(u/t)=\phi(u)/\phi(t)$. Extend $\phi$ by fixing zero and
one. The ratio formula now holds for every $t\ne0$ and every
$u$, using inversion when $u=1$ and the immediate values when
$u=0$, $u=t$ or $t=1$. This gives multiplicativity. For $x+y\ne0$
apply preservation of $1-t$ to $t=x/(x+y)$ and multiply by
$\phi(x+y)$. This proves additivity. For $x+y=0$ it follows
from $\phi(-1)=-1$, since the multiplicative group either has
a unique element of order two or has none, the latter precisely
in characteristic two. Thus the bijection is a field isomorphism.
\end{proof}

\subsection{Four sites with two degrees}
The binary grading leaves only four words with a common coordinate
at four sites. We replace a fifth word by a second independent tensor
in the zero word. The two summands there provide the two coordinate
points of a projective line. We will use a restriction that preserves
their independence, followed by one that retains just one coordinate
point.

Write $g$ for the nonzero degree and use the support
$W=\{a,b_1,b_2,b_3\}$ with $a=0$ and $b_i$ equal to $g$ at
the two sites in $\{1,2,3\}\setminus\{i\}$ and zero elsewhere.
For $I\subseteq\{1,2,3\}$ let $\mathcal R(I)$ consist of classes
with support $\{a\}\cup\{b_i:i\in I\}$ between $2E_a$ and
$2E_a\oplus\bigoplus_{i\in I} E_{b_i}$ in the restriction order.
Here $2E_a=E_a\oplus E_a$. In the lower comparison only the
zero word contributes. The zero block thus has local rank two
at every site, and can be written as
\[
              \bigotimes_{j=1}^4 v_{j0}
              +\bigotimes_{j=1}^4 v_{j1}
\]
with the two vectors at each site independent. Each remaining
word has a single simple term. Deleting words is still intrinsic
by the least-element formula defining $x|_V$ above, using
$2E_a$ as the omitted summand if the zero word is deleted.

In more detail, when retaining $a$ and a subset of the simple terms,
minimize over the corresponding $\mathcal R$ with the omitted simple
units adjoined on the right of the comparison. The double block is
unchanged in this restriction, and it alone still restricts to
$2E_a$. When omitting $a$ minimize over $\mathcal P$ instead and
put a copy of $2E_a$ on the right in addition to the omitted simple
terms. Since morphisms preserve each degree tuple, the retained terms
must in either case come from the candidate minimum.

The two coordinate lines at each site in the zero block are
determined up to a simultaneous swap. Indeed the image on the
first two sites obtained by contracting the last two is the
span of the two matched basis tensors. Its only simple lines
are the two displayed ones, by the rank of a diagonal matrix.
Reading the coefficients on the other side recovers the matched
lines there too. Every map preserving the double block is
invertible on these spans and respects this description. With
the basis fixed, diagonal rescalings preserve the block precisely
when the four multipliers have product one separately on each
of the two summands.

\begin{lem}[Distinguishing the two shared sites]\label{frame32}
Suppose $K$ is infinite. The order and the indicated units
recognize in each $\mathcal R(\{i\})$ the class in which the
line for $b_i$ at site four is in the coordinate plane and
different from its two axes, while the line at site $i$ is
one of the axes. The axis is taken up to the simultaneous swap.
\end{lem}
\begin{proof}
The shared sites are precisely $4$ and $i$. At each, distinguish
three types of line, outside the plane, on an axis, and in the
plane off both axes. Denote these by $O,E,G$, respectively.
With two sites considered, the pair of types specifies the class,
except that $(E,E)$ gives two classes according as the axes have
equal or unequal indices. In fact the two other sites can
compensate the independent diagonal rescalings at the shared
sites and independently adjust the coefficient at $b_i$. A line
outside the plane can be sent arbitrarily while preserving the
two axes. A line inside must keep its type.

Consequently the poset has top $(O,O)$, four immediate predecessors
$(E,O)$, $(O,E)$, $(G,O)$, $(O,G)$, and five minimal elements. The two
predecessors with an $E$ are the unique pair having two common
minimal elements. Each has exactly one further minimal element,
of mixed type $E,G$. These two mixed choices are thus recognized
without naming a site.

Choose one mixed class for each $i$. For every distinct $i,j$
consider states in $\mathcal R(\{i,j\})$ with the chosen
restrictions to $a,b_i$ and $a,b_j$, and the maximum
two-word class on $b_i,b_j$. The latter condition demands
independence at site four and at the remaining site among
$1,2,3$. The set of states in question is infinite exactly
when both mixed choices use type $G$ at site four. To verify
this, the two lines for $b_i,b_j$ at site four are taken
modulo a common diagonal transformation and possibly a swap.
Two distinct off-axis lines have a free nonzero ratio different
from one, up to at most a swap. If at most one is off-axis
there are only finitely many possibilities. At sites $i,j$
the other shared lines can be normalized independently, since
the zero block at the remaining site has both its coordinate
lines free of constraints in degree zero. The two simple
coefficients can be adjusted independently in degree $g$ there.
Thus there are no additional parameters. Requiring infinitude
for all three pairs picks exactly the stated choices.
\end{proof}

We keep these mixed choices and require the maximum class on
every pair of simple words. Use coordinates with axes $0,\infty$
on the projective line of site four. Write $\epsilon_i=0$ or
$\infty$ according to the axis used at site $i$ by $b_i$, and
$t_i\in K^\times$ for its point at site four. The $t_i$ are
distinct. For two or three simple words these data classify the
states up to a common multiplication of the $t_i$ by a unit and
the simultaneous exchange of the axes, which inverts every $t_i$.
Indeed the rescaling at site four can be compensated at site one since it preserves its two axes. At each of the first three
sites the vectors in degree $g$ are independent whenever two are
present. They can therefore absorb all simple coefficients.

Whether $\epsilon_i=\epsilon_j$ is intrinsic. On the three words
$a,b_i,b_j$ ask for a restriction to one simple term at each word
with maximum class on every pair. The map on the common fourth
plane must be injective because the two off-axis lines remain
independent. For the output at $a$ to be simple, either one
summand must die or the complementary three-site tensors of
the two summands must become proportional. The latter would
force coincidence with the line of $b_i$ at site $i$, contradicting
maximality. Thus one axis must survive and it must differ from
both chosen indices. Conversely if the indices agree, kill
their common axis in degree zero at the site in $\{1,2,3\}\setminus\{i,j\}$.
The other axis gives the desired simple term.

\begin{prop}[The field in the infinite binary case]\label{binaryfield32}
For a two-element grading group at four sites, if both fields
are infinite, an ordered semiring isomorphism forces the fields
to be isomorphic.
\end{prop}
\begin{proof}
Relabel the sites using Lemma~\ref{units32}. The mixed choices
are preserved by Lemma~\ref{frame32}. Require
$\epsilon_1=\epsilon_2\ne\epsilon_3$ and orient the axes by
$\epsilon_1=\epsilon_2=0$. The orientation is already specified
on each pair by declaring the first of its two indices in
increasing order to have axis zero. Normalize $t_1=1$ and write
$t_2=t$, $t_3=u$. All distinct $t,u\in K^\times\setminus\{1\}$
occur. The three restrictions retaining the double word and
two simple words have parameters $t,u,u/t$ in the order
$12,13,23$. The induced bijections on the three parameter sets,
say $f_{12},f_{13},f_{23}$, satisfy
\[
 f_{12}(t)\ne f_{13}(u),\qquad
 f_{23}(u/t)=f_{13}(u)/f_{12}(t).
\]
By bijectivity the first relation gives $f_{12}=f_{13}=f$.
Extend $f$ by $f(1)=1$. For $v\ne1$ in $K^\times$ one has
$f(vt)=f_{23}(v)f(t)$ whenever $t,vt\ne1$. For any
$v,w,vw\ne1$ choose $t$ avoiding the finitely many exclusions
for $t,wt,vwt$ and apply this identity twice. This proves
$f_{23}(vw)=f_{23}(v)f_{23}(w)$. Taking $w=v^{-1}$ and undoing
the two moves also gives the inverse identity. Thus $f_{23}$,
extended by one, is multiplicative. The ratio $f(t)/f_{23}(t)$
is constant on $K^\times\setminus\{1\}$. This constant is one
because each bijection omits exactly one from its nonzero image
before extension. Hence $f$ is a multiplicative isomorphism.

There is a second intrinsic observation on the same state.
Ask for a restriction in $\mathcal P(W)$ that preserves the
maximum classes on the three simple pairs and on $a,b_1$ and
$a,b_2$. The same injectivity argument forces the surviving
point of $a$ at site four to be $\infty$. Such a restriction
exists by killing the zero axis in degree zero at site three.
The resulting class is unique. Its four points at site four
are $\infty,1,t,u$. At sites one and two the vectors of each
degree are independent, and at site three the vectors of degree
zero coincide projectively while the other pair is independent.
These local patterns are forced, and all coefficients can be
adjusted at site one. Consequently two such restrictions give
the same class exactly when $(u-1)/(t-1)$ agrees, by normalizing
the first three distinct points. The order isomorphism preserves
this observation. It therefore induces a function $F$ with
\[
 F\left(\frac{u-1}{t-1}\right)=\frac{f(u)-1}{f(t)-1}.
\]

For any distinct $z,z'\in K^\times\setminus\{1\}$ put
$u=(1-z)/(1-z')$ and $t=z'u/z$. These are distinct, nonzero
and different from one. Their ratio of differences is $z$,
and replacing both by their inverses gives $z'$. Multiplicativity
yields $F(z')=F(z)f(z'/z)$, so $F(z)=c f(z)$ for a constant $c$.
Ratios of differences compose, by taking three distinct parameters
$u,t,v$ different from zero and one and multiplying the expressions
for $(u,t)$ and $(t,v)$. Hence $c^2=c$, giving $c=1$.
It follows that $(f(u)-1)/f(u-1)$ is constant, say $d$, for
$u\ne0,1$. For $x\ne0,-1$ we obtain
$f(1+x)=1+d f(x)$. Applying the same identity to $1/x$
and multiplying by $f(x)$ gives $f(1+x)=f(x)+d$.
Choosing $x\ne1$ shows $d=1$. Since $f(-1)=-1$ by the
order-two criterion, the extension $f(0)=0$ is additive by
scaling the identity for $1+x$. This is the required field
isomorphism.
\end{proof}

\subsection{Completion of the reconstruction}
We finish the classification by giving the supports and treating
the small binary case. The five-word argument handles every grading from five sites onward.

\begin{proof}[Proof of Theorem~\ref{abs32}]
Lemma~\ref{units32} recovers the grading group, and
Lemma~\ref{rect32} recovers the kernel of its diagonal character.
For $k\ge5$ and $g\ne0$ take
\[
       0,\quad d_{12}(g),\quad d_{23}(g),\quad
       d_{13}(g),\quad d_{14}(g).
\]
Site five is common and site four isolates the last word.
For $k=4$ with distinct nonzero $g,h$ take
$0,d_{13}(g),d_{13}(h),d_{23}(g),d_{23}(h)$.
Site four is common and site three isolates the zero word.
Proposition~\ref{five32} applies in both cases.

Suppose $k=4$ and $|\Gamma|=2$. Use the first four words of
the first list above. There is exactly one common site. Consider
first the classes in $\mathcal P(W)$ whose pair restrictions all
have Boolean rank zero. They have one line per degree at each site.
Their coefficients are classified by the orbits of
$(K^\times)^4$ under scaling one degree at one site at a time.
Let $m$ be the number of these orbits, an intrinsic cardinal
because Boolean rank zero is intrinsic. Explicitly, divide by the
coefficient of the zero word and index the other three coefficients
by the one site among $1,2,3$ at which that word has degree zero.
Scaling the nonzero degree at the three sites by $r_1,r_2,r_3$
then multiplies the triple by
$(r_2r_3,r_1r_3,r_1r_2)$. The other scalings give no new ratios.
A triple $(u,v,w)$ occurs as such a multiplier exactly when $uvw$
is a square. Necessity follows by multiplying. For sufficiency take
$d^2=uvw$ and use $(r_1,r_2,r_3)=(d/u,d/v,d/w)$.
Thus $m$ is the number of square classes of $K^\times$.

For each ordered
projective configuration on the fourth site the same orbits
classify its coefficients, after fixing representatives. Indeed
a linear change on the plane preserving the four distinct lines
is scalar, already included among the scalings. Thus
\[
                |\mathcal A(W)|=m\,|K\setminus\{0,1\}|.
\]
For a finite field both counts are finite and $m\ge1$, so they
determine the size of the field. For an infinite field the
second count equals $|K|$ since $1\le m\le |K|$. This also
distinguishes finite and infinite fields. Finite fields of the
same size are isomorphic.

For infinite fields in this remaining case use
Proposition~\ref{binaryfield32}. In all cases equality
of the kernels gives equality of diagonal characters after
transport, since the only possible other sign is $-1$.
This proves (i) implies (ii) within the asserted range. For
(ii) implies (iii) first transport the field and the degrees.
Proposition~\ref{gauge31} then gives a symmetric monoidal equivalence.
Such an equivalence transports states, local maps, sums and
interleavings, and a quasi-inverse supplies the inverse map on
classes. This proves (iii) implies (i).
\end{proof}

The proof also bounds the part of the ordered semiring needed for
reconstruction. For $h\ge1$ let $\mathcal S_{\le h}$ consist of
all elements below a direct sum of at most $h$ units, allowing
repetition. Keep the order, zero and one. Retain addition and
multiplication as partial operations, defined when their value
belongs to this subset.

\begin{cor}[Six summands suffice]\label{six32}
Under the hypotheses of Theorem~\ref{abs32} the partial ordered
structures $\mathcal S_{\le6}$ and $\mathcal S'_{\le6}$ are
isomorphic if and only if the full ordered semirings are isomorphic.
\end{cor}
\begin{proof}
All units and their inverses belong to the subset. They are
recognized there by the same equation for an inverse. Every
$\mathcal P(W)$ used above involves at most six words. In term
deletion the two bounds can be concatenated to the original
sum of units. In Lemma~\ref{rect32} each product of the two
two-word elements is below the sum of the four pairwise products
of their units. Translation retains this bound, and adjoining
the other two words raises it to six. For the double zero block
and its three additional words the corresponding bound is five.
Thus every test in the proof is preserved by the partial
isomorphism. The reconstruction gives an isomorphism of the
full models, which need not extend the specified partial map.
Conversely a full isomorphism restricts to the stated subsets
and preserves the domains of both operations.
\end{proof}
The bound concerns the number of summands in each observation.
An infinite field can still give an infinite configuration space.

At two sites the semiring is the group semiring of $\Gamma$ with
nonnegative integer coefficients ordered coefficientwise. Indeed
the ranks of the homogeneous matrix blocks classify a state,
restriction compares ranks componentwise, and product convolves
them because the summands for each pair of input degrees have
disjoint row and column spaces. A crossing contributes only a
nonzero scalar to each summand. Thus two-site data lose even the
field. The higher-arity argument uses actual restrictions to
distinguish configurations below finite sums. Replacing this
order by asymptotic comparisons would require a separate argument.

\section{Limitations and open problems}\label{s:open}

The proof of Theorem~\ref{abs32} uses exact restrictions to recover
incidence. The three-site statement of Theorem~\ref{tri26:main}
retains coordinate arrays and has a torsion hypothesis. These
distinctions lead to the following questions.
\begin{enumerate}
\item At three sites and with a nontrivial abelian grading, does
the abstract ordered semiring determine the field and the graded
symmetric monoidal category up to equivalence?
\item For trivial grading and at least three sites, can the field
be recovered from the exact restriction order and the semiring
operations?
\item In the range of Theorem~\ref{abs32}, which of its invariants
are still determined if one keeps only the inequalities valid for
every spectral character?
\item For what other additive symmetric monoidal categories does
the ordered state semiring determine the category up to equivalence?
\end{enumerate}

The comparison theorem uses an auxiliary tensor under the stated hypotheses. It does not give finite exact conversion at every threshold. In particular one must specify the local operations and the crossing convention before interpreting a diagram as a rate.

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The rank and sign checks use \path{origin/checks/verify_examples.py}. The remaining tests are in \path{calculos} and its subdirectories.

The structural proofs do not rely on a search. In
\path{calculos/intrinsic_catg32.py} we check the rectangle
identities, the finite binary orbits and the compatibility
equations for the two field constructions. These checks test the
formulas on small examples. The argument for arbitrary infinite
fields uses the order on the complete configuration spaces.

For
Theorem~\ref{probe31}, \path{calculos/probe31.py} checks the
grouped coefficients and cut ranks over the prime fields of orders
$2,3,5,7,11,13$. It varies the proposed and actual scalars over all
nonzero values and tests the two row signs when they are distinct.
The $10\,818$ coefficient identities are a finite check on the phase
correction in the two-label construction.

 The accompanying
Python script \texttt{verify\_examples.py} uses integer elimination
and rational arithmetic. On all $512$ binary $3$ by $3$ matrices over
$\Q$ it compares prefix differences with a separate elimination
algorithm. The counts in ranks $0,1,2,3$ are $1,49,288,174$.
For matrix index $i=0,\ldots,511$ in lexicographic row order the
partner index is $(149i+91)\bmod512$. Three weight schedules give
$1536$ tests of sums, products and reversed tie orders. These pairs
are a sample of all ordered pairs. For Example~\ref{ex:sign} the
four ranks are $1,1,2,1$. For Example~\ref{ex:four} over $\Q$ the recorded
values are as follows.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$&Nonzero blocks&$M_n$&$4^n$&$Z_n$\\\midrule
1&3&2&4&5\\
2&6&8&16&21\\
3&10&24&64&89\\
4&15&96&256&365\\
5&21&320&1024&1505\\
6&28&1280&4096&6117\\\bottomrule
\end{tabular}
\end{center}
The archive records the commands and exact outputs. These first
checks used the standard library on Python 3.12.16 on a CPU, with no
random sampling or rounding tolerance.

The binary specialization of Theorem~\ref{cut24:main}
is tested by \path{calculos/crossing24/cuts.py}. The CUDA
path computes the binary rank on the two even subspaces
for all $33\,554\,382$ ordered cuts on two through twenty-four
sites. It finds no discrepancy with the run formula.
With \texttt{--cpu} the program counts cuts by runs using
binomial coefficients and separately eliminates every
matrix through thirteen sites. The finite tests concern the
exponent $r$. The conversion argument works over every field
admitting the specified bicharacters.

For Proposition~\ref{tri26:block} the program
\texttt{check26.py} in \texttt{calculos/extension26}
uses the CUDA driver and NVRTC to test the three-copy
commutator on binary spaces of dimensions one through five.
It enumerates all symmetric crossing exponents $B$ and alternating
commutator exponents $A$ once. Binary elimination on the three
by three block matrix with $A$ on the diagonal and $B$ elsewhere
gave $\operatorname{rank} A+2\operatorname{rank}(A+B)$ in all
$33\,620\,498$ cases. The saved file \texttt{check26.json} records
the distributions. The argument for arbitrary finite groups is
independent of this check.

\section*{Acknowledgments}
I thank Alexander Quintero V\'elez for suggesting the use of
Penrose diagrams to organize arithmetic tensor operations.
That suggestion motivated the distinction between local maps,
the placement of the tensor legs and the symmetry used in regrouping.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}